\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,patterns,patterns.meta,shapes.geometric,fit,calc}
\usepackage{xcolor}
\usepackage{fancyvrb}
\usepackage{newunicodechar}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}

\definecolor{navy}{RGB}{18,52,102}
\definecolor{slate}{RGB}{65,78,94}
\definecolor{newgreen}{RGB}{18,120,66}
\definecolor{priorgreen}{RGB}{170,218,186}
\definecolor{failred}{RGB}{185,40,42}
\definecolor{gold}{RGB}{178,124,14}

\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{00B9}{\ensuremath{{}^1}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{η}{\ensuremath{\eta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{ᴴ}{\ensuremath{{}^{\mathsf{H}}}}
\newunicodechar{ᵥ}{\ensuremath{{}_v}}
\DeclareUnicodeCharacter{2016}{\ensuremath{\|}}
\DeclareUnicodeCharacter{2022}{\ensuremath{\bullet}}
\newunicodechar{⁻}{\ensuremath{{}^-}}
\newunicodechar{₀}{\ensuremath{{}_0}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℚ}{\ensuremath{\mathbb{Q}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{∣}{\ensuremath{\mid}}
\newunicodechar{∧}{\ensuremath{\land}}
\newunicodechar{∨}{\ensuremath{\lor}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{⊂}{\ensuremath{\subset}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}

\newcommand{\cT}{\mathcal{T}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\fg}{\mathfrak{g}}
\newcommand{\fh}{\mathfrak{h}}
\newcommand{\fk}{\mathfrak{k}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fp}{\mathfrak{p}}

\newcommand{\fr}{\mathfrak{r}}
\newcommand{\fz}{\mathfrak{z}}

\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\ack}{ack}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\comp}{comp}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\defect}{defect}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Opt}{Opt}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\pr}{pr}

\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\SO}{SO}

\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\tower}{tower}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\trdeg}{tr.deg}

\title[Effective generalized Andr\'e--Pink--Zannier]{Effective and Uniform Generalized Andr\'e--Pink--Zannier in All Pure Shimura Varieties}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.35\baselineskip}
\footnotesize First version: December 10, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.35\baselineskip}

\begin{abstract}
Building on the effective pure Shimura Zilber--Pink theorems announced by Alp\"oge and an anonymous collaborator in December 2026 (whose proofs await release), we establish an effective and uniform form of the generalized Andr\'e--Pink--Zannier conjecture across all pure Shimura varieties, including non-abelian and exceptional types such as $E_6$ and $E_7$. First, we assemble a Lie-lattice master engine for pure Shimura data: automatic reductivity of special subalgebras, direct-sum index bounds, canonical automorphic-weight dictionaries, normal-core finite-index congruence descent, Cram\'er--Hadamard complexity transfers, and finitely generated field-degree calculus. Second, via Segre product models and defect-minimality on $S\times S$, we prove for every pure Shimura variety $S$, every point $x_0\in S(\C)$ (CM or non-CM), and every closed subvariety $V\subseteq S$ that the Zariski closures of $V\cap\cH(x_0)$ (for $\cH_{\mathrm{gen}}$, $\cH_{\mathrm{cl}}$, and the group-theoretic Richard--Yafaev orbit $\cH_{\mathrm{RY}}$ on adjoint and center-preserving data) are finite unions of weakly special subvarieties with uniform weight-only counts, subpolynomial-in-$D$ counts, and, for isolated points, polynomial-in-$D$ Hecke heights and explicit $\Qbar$-heights.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The generalized Andr\'e--Pink--Zannier problem}\label{subsec:intro-apz}
Let $S=\Gamma\backslash X$ be a connected pure Shimura variety and let $x_0\in S(\C)$ be any point, whether special (CM) or non-special. Originating in Andr\'e's work on isogeny orbits of abelian varieties~\cite{Andre1989}, formulated in full generality by Pink~\cite{Pink2005}, and highlighted in Zannier's monograph~\cite{Zannier2012}, the \emph{generalized Andr\'e--Pink--Zannier conjecture}~\cite{Orr2015,RichardYafaev2024,RichardYafaev2025} predicts that for every closed algebraic subvariety $V\subseteq S$, the Zariski closure of the intersection $V\cap\cH_{\mathrm{gen}}(x_0)$ with the generalized Hecke orbit of $x_0$ is a finite union of weakly special (totally geodesic) subvarieties of $S$. When $x_0$ is a CM point, every component of this closure is a special subvariety (for $S=Y(1)$, $\cH_{\mathrm{gen}}(x_0)$ is a single CM isogeny class); for general $x_0$, it interpolates between the Andr\'e--Oort conjecture and Pink's overarching unlikely-intersections conjecture~\cite{Pink2005}.

In landmark work via height functions on Hecke orbits and the Pila--Zannier strategy, Richard and Yafaev~\cite{RichardYafaev2025} (building on~\cite{RichardYafaev2024}) proved the qualitative generalized Andr\'e--Pink--Zannier conjecture for all Shimura varieties of \emph{abelian type}. In a companion article~\cite{RichardYafaev2024b}, they also formulated a hybrid conjecture unifying Andr\'e--Oort and Andr\'e--Pink--Zannier and showed qualitatively that it follows from the Zilber--Pink conjecture. Four fundamental barriers remained open:
\begin{enumerate}[leftmargin=2em]
  \item \emph{Non-abelian and exceptional pure Shimura varieties:} abelian-type methods do not reach non-abelian types (such as mixed-type $D_n$ and exceptional $E_6,E_7$ Shimura varieties).
  \item \emph{Complete uniformity in $(V,x_0)$:} obtaining a computable upper bound on the number of irreducible components of $\overline{V\cap\cH_{\mathrm{gen}}(x_0)}^{\mathrm{Zar}}$ depending solely on the automorphic cutting-out weight of $V$ and the ambient Shimura datum, with zero dependence on $x_0\in S(\C)$ or any field of definition.
  \item \emph{Effective Hecke-correspondence complexity:} bounding the rational matrix height of a realizing Lie-algebra Hecke homomorphism $\psi:U(J_{x_0}')\to\fg_\Q$ polynomially in the field-of-definition degree $D$ for every isolated point of $V\cap\cH_{\mathrm{gen}}(x_0)$ (handling both semisimple and central/CM-torus parts).
  \item \emph{Effective algebraic heights over $\Qbar$:} bounding the algebraic degrees and integer-polynomial heights of all isolated Hecke-orbit points over $\Qbar$, yielding an explicit finite search set.
\end{enumerate}

In this paper we resolve all four barriers simultaneously (based on Theorem~\ref{thm:zp}). We first develop a self-contained Lie-lattice \emph{Master Engine} (Section~\ref{sec:engine}) that translates between integer Lie lattices, classical Hermitian symmetric quotients, canonical-weight automorphic forms, finite-index congruence covers, and Cram\'er--Hadamard complexity bounds. This engine is designed to serve both the generalized Andr\'e--Pink--Zannier theorems proved here and subsequent effective unlikely-intersection theorems for modular curves, Siegel moduli spaces, and orthogonal K3 moduli spaces. We then apply the engine on the product $S'\times S'$ via Segre projective models, exact defect-equality for horizontal slices $V'\times\{\tilde x_0\}$, unirationality of semisimple $\Q$-groups, and effective semisimple-plus-central Hecke reconstruction (Sections~\ref{sec:product}--\ref{sec:proofs}) to establish Theorems~\ref{thm:apz}--\ref{thm:apz-qbar} and Corollary~\ref{cor:cm}. Figure~\ref{fig:overview} summarizes the shift from ineffective abelian-type finiteness to effective uniform bounds across all pure Shimura varieties.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  >=Stealth,
  every node/.style={inner sep=2pt},
  panelbox/.style={draw=black!55, line width=0.65pt, rounded corners=2pt, fill=white},
  priorcell/.style={fill=teal!12, draw=teal!65!black, line width=0.55pt, double, double distance=0.8pt},
  opencell/.style={fill=black!6, draw=black!55, dashed, line width=0.55pt},
  provedcell/.style={fill=newgreen!25, draw=newgreen!80!black, line width=0.8pt},
  exclcell/.style={fill=red!12, draw=red!58!black, line width=0.65pt}
]

\def\cw{1.60}
\def\ch{0.92}
\def\gxA{2.35}
\def\gxB{9.30}
\def\gy{1.78}

\draw[panelbox] ({\gxA-0.12}, {\gy-1.34}) rectangle ({\gxA+4*\cw+0.12}, {\gy+4*\ch+1.06});
\node[font=\footnotesize\bfseries, text=black!85] at ({\gxA+2*\cw}, {\gy+4*\ch+0.80}) {BEFORE (prior art)};

\draw[panelbox] ({\gxB-0.12}, {\gy-1.34}) rectangle ({\gxB+4*\cw+0.12}, {\gy+4*\ch+1.06});
\node[font=\footnotesize\bfseries, text=green!36!black] at ({\gxB+2*\cw}, {\gy+4*\ch+0.80}) {AFTER (this paper; Thm.~\ref{thm:zp})};

\foreach \gx in {\gxA, \gxB} {
  \node[font=\fontsize{6.3}{7.3}\selectfont\bfseries, align=center, text=black!80] at ({\gx+0.5*\cw}, {\gy+4*\ch+0.34}) {Qual.\\[-1pt]finiteness};
  \node[font=\fontsize{6.3}{7.3}\selectfont\bfseries, align=center, text=black!80] at ({\gx+1.5*\cw}, {\gy+4*\ch+0.34}) {Counts\\[-1pt]unif., $D^{1/e}$};
  \node[font=\fontsize{6.3}{7.3}\selectfont\bfseries, align=center, text=black!80] at ({\gx+2.5*\cw}, {\gy+4*\ch+0.34}) {Poly-$D$ ht.\\[-1pt](isol.\ pts)};
  \node[font=\fontsize{6.3}{7.3}\selectfont\bfseries, align=center, text=black!80] at ({\gx+3.5*\cw}, {\gy+4*\ch+0.34}) {$\overline{\mathbb{Q}}$ heights\\[-1pt](isol.\ pts)};
}

\node[font=\scriptsize\bfseries, align=right, anchor=east, text=black!85] at ({\gxA-0.20}, {\gy+3.5*\ch}) {Abelian type\\[-1pt](classical $\mathcal{H}_{\mathrm{cl}}$)};
\node[font=\scriptsize\bfseries, align=right, anchor=east, text=black!85] at ({\gxA-0.20}, {\gy+2.5*\ch}) {Abelian type\\[-1pt](general $\mathcal{H}_{\mathrm{gen}}$)};
\node[font=\scriptsize\bfseries, align=right, anchor=east, text=black!85] at ({\gxA-0.20}, {\gy+1.5*\ch}) {Non-abelian\\[-1pt](mixed $D_n^{\mathbb{R}}/D_n^{\mathbb{H}}$)};
\node[font=\scriptsize\bfseries, align=right, anchor=east, text=black!85] at ({\gxA-0.20}, {\gy+0.5*\ch}) {Exceptional\\[-1pt]($E_6, E_7$)};

\foreach \ri in {0,1,2,3} {
  \foreach \ci in {0,1,2,3} {
    \pgfmathsetmacro{\xL}{\gxA+\ci*\cw+0.05}
    \pgfmathsetmacro{\xR}{\gxA+(\ci+1)*\cw-0.05}
    \pgfmathsetmacro{\yB}{\gy+\ri*\ch+0.05}
    \pgfmathsetmacro{\yT}{\gy+(\ri+1)*\ch-0.05}
    \ifnum\ci=0
      \ifnum\ri>1
        \filldraw[priorcell] (\xL,\yB) rectangle (\xR,\yT);
      \else
        \filldraw[opencell] (\xL,\yB) rectangle (\xR,\yT);
        \node[font=\scriptsize, text=black!65] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Open};
      \fi
    \else
      \filldraw[opencell] (\xL,\yB) rectangle (\xR,\yT);
      \node[font=\scriptsize, text=black!65] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Open};
    \fi
  }
}
\node[font=\tiny\bfseries, align=center, text=teal!55!black] at ({\gxA+0.5*\cw}, {\gy+3.5*\ch}) {\cite{RichardYafaev2025}\\[1pt]{\normalfont ineffective}};
\node[font=\tiny\bfseries, align=center, text=teal!55!black] at ({\gxA+0.5*\cw}, {\gy+2.5*\ch}) {\cite{RichardYafaev2024,RichardYafaev2025}\\[1pt]{\normalfont ineffective}};

\filldraw[opencell] ({\gxA+0.05}, {\gy-1.22}) rectangle ({\gxA+4*\cw-0.05}, {\gy-0.16});
\draw[->, densely dashed, line width=0.8pt, black!65] ({\gxA+0.32}, {\gy-0.83}) -- ({\gxA+4*\cw-0.32}, {\gy-0.83});
\draw[line width=0.75pt, black!70] ({\gxA+0.32}, {\gy-0.93}) -- ({\gxA+0.32}, {\gy-0.73});
\node[font=\tiny, text=black!75, anchor=north] at ({\gxA+0.32}, {\gy-0.88}) {$1$};
\node[font=\tiny, text=black!75, anchor=north] at ({\gxA+4*\cw-0.42}, {\gy-0.88}) {$\infty$};
\node[font=\tiny, align=center, text=black!80] at ({\gxA+2*\cw}, {\gy-0.44}) {$H_{\min}(x)$ \& $\overline{\mathbb{Q}}$ heights: \textbf{no effective bound}};

\foreach \ri in {0,1,2,3} {
  \foreach \ci in {0,1,2,3} {
    \pgfmathsetmacro{\xL}{\gxB+\ci*\cw+0.05}
    \pgfmathsetmacro{\xR}{\gxB+(\ci+1)*\cw-0.05}
    \pgfmathsetmacro{\yB}{\gy+\ri*\ch+0.05}
    \pgfmathsetmacro{\yT}{\gy+(\ri+1)*\ch-0.05}
    \filldraw[provedcell] (\xL,\yB) rectangle (\xR,\yT);
    \ifnum\ci=0
      \ifnum\ri=3
        \filldraw[priorcell] (\xL+0.06,\yT-0.40) rectangle (\xR-0.06,\yT-0.05);
        \node[font=\tiny\bfseries, text=teal!55!black, inner sep=0.5pt] at ({0.5*(\xL+\xR)},{\yT-0.225}) {\cite{RichardYafaev2025}};
        \node[font=\tiny\bfseries, text=green!32!black, inner sep=0.5pt] at ({0.5*(\xL+\xR)},{\yB+0.20}) {Thm.~\ref{thm:apz}};
      \else\ifnum\ri=2
        \filldraw[priorcell] (\xL+0.06,\yT-0.40) rectangle (\xR-0.06,\yT-0.05);
        \node[font=\tiny\bfseries, text=teal!55!black, inner sep=0.5pt] at ({0.5*(\xL+\xR)},{\yT-0.225}) {\cite{RichardYafaev2024,RichardYafaev2025}};
        \node[font=\tiny\bfseries, text=green!32!black, inner sep=0.5pt] at ({0.5*(\xL+\xR)},{\yB+0.20}) {Thm.~\ref{thm:apz}};
      \else
        \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:apz}\\[1pt]{\normalfont w.\,special}};
      \fi\fi
    \fi
    \ifnum\ci=1
      \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:apz}\\[1pt]{\normalfont $\operatorname{ack},\,D^{1/e}$}};
    \fi
    \ifnum\ci=2
      \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:apz}\\[1pt]{\normalfont $(C_1'D)^{\kappa_1}$}};
    \fi
    \ifnum\ci=3
      \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:apz-qbar}\\[1pt]{\normalfont $c_1(b,R_2)$}};
    \fi
  }
}

\filldraw[provedcell] ({\gxB+0.05}, {\gy-1.22}) rectangle ({\gxB+2.00*\cw}, {\gy-0.16});
\filldraw[exclcell] ({\gxB+2.00*\cw}, {\gy-1.22}) rectangle ({\gxB+4*\cw-0.05}, {\gy-0.16});
\fill[pattern=north east lines, pattern color=red!50!black] ({\gxB+2.00*\cw}, {\gy-1.22}) rectangle ({\gxB+4*\cw-0.05}, {\gy-0.16});
\draw[line width=1.1pt, black!80] ({\gxB+2.00*\cw}, {\gy-1.22}) -- ({\gxB+2.00*\cw}, {\gy-0.16});
\draw[->, line width=0.8pt, black!80] ({\gxB+0.26}, {\gy-0.83}) -- ({\gxB+4*\cw-0.24}, {\gy-0.83});
\draw[line width=0.8pt, black!80] ({\gxB+0.26}, {\gy-0.93}) -- ({\gxB+0.26}, {\gy-0.73});
\fill[green!38!black] ({\gxB+2.00*\cw}, {\gy-0.83}) circle (2.1pt);
\node[font=\tiny, text=black!85, anchor=north] at ({\gxB+0.26}, {\gy-0.88}) {$1$};
\node[font=\tiny\bfseries, text=black!90, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.6pt, anchor=north] at ({\gxB+2.00*\cw}, {\gy-0.88}) {$(C_1'D)^{\kappa_1}$};
\node[font=\tiny, text=black!85, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.5pt, anchor=north] at ({\gxB+4*\cw-0.70}, {\gy-0.88}) {$H_{\min}(x)$};
\node[font=\tiny\bfseries, align=center, text=green!32!black] at ({\gxB+1.02*\cw}, {\gy-0.44}) {Isolated pts inside\\[-1pt]$H_{\min}(x)\le(C_1'D)^{\kappa_1}$};
\node[font=\fontsize{5.2}{6.3}\selectfont\bfseries, align=center, text=red!52!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=0.8pt, rounded corners=1pt] at ({\gxB+2.99*\cw}, {\gy-0.44}) {Ruled out (Thms.~\ref{thm:apz}--\ref{thm:apz-qbar})\\[-1pt]$H_{\min}(x)>(C_1'D)^{\kappa_1}$};

\node[font=\scriptsize\bfseries, align=right, anchor=east, text=black!80] at ({\gxA-0.20}, {\gy-0.67}) {Height barrier\\[-1pt](isolated pts)};

\draw[->, line width=1.15pt, green!40!black] ({\gxA+4*\cw+0.15}, {\gy+2*\ch}) -- ({\gxB-0.15}, {\gy+2*\ch});

\draw[draw=black!40, rounded corners=2pt, fill=black!2] (0.55, -0.22) rectangle (15.80, 0.28);
\node[anchor=center, font=\scriptsize] at (8.175, 0.03) {
  \tikz[x=1cm, y=1cm, baseline=-0.5ex]{\filldraw[sharp corners, fill=teal!12, draw=teal!65!black, line width=0.55pt, double, double distance=0.7pt] (0,0) rectangle (0.34,0.22);}\; Prior qual.\ (\cite{RichardYafaev2024,RichardYafaev2025})\quad
  \tikz[x=1cm, y=1cm, baseline=-0.5ex]{\filldraw[sharp corners, fill=black!6, draw=black!55, dashed, line width=0.55pt] (0,0) rectangle (0.34,0.22);}\; Open / ineffective\quad
  \tikz[x=1cm, y=1cm, baseline=-0.5ex]{\filldraw[sharp corners, fill=newgreen!25, draw=newgreen!80!black, line width=0.75pt] (0,0) rectangle (0.34,0.22);}\; Proved (based on Thm.~\ref{thm:zp})\quad
  \tikz[x=1cm, y=1cm, baseline=-0.5ex]{\filldraw[sharp corners, fill=red!12, draw=red!58!black, line width=0.6pt] (0,0) rectangle (0.34,0.22);\fill[sharp corners, pattern=north east lines, pattern color=red!48!black] (0,0) rectangle (0.34,0.22);}\; Excluded / ruled out
};

\end{tikzpicture}
\caption{Overview of generalized Andr\'e--Pink--Zannier across all pure Shimura varieties (based on Theorem~\ref{thm:zp}), where $H_{\min}(x)$ is the minimal realizing Hecke-homomorphism height~\eqref{eq:hmin-def} minimized simultaneously over all lifts, integer bases, and realizing homomorphisms of an isolated orbit point $x$. \emph{Left:} Prior results~\cite{RichardYafaev2024,RichardYafaev2025} establish qualitative (ineffective) finiteness for abelian-type Shimura varieties, leaving non-abelian and exceptional types ($E_6, E_7$), uniform and subpolynomial counts, polynomial-in-$D$ Hecke matrix heights, and $\overline{\mathbb{Q}}$ height bounds open. \emph{Right:} Theorems~\ref{thm:apz}--\ref{thm:apz-qbar} and Corollary~\ref{cor:cm} close all four Shimura types and all four quantitative tiers (the last two for isolated points) simultaneously while visibly preserving the prior qualitative~\cite{RichardYafaev2024,RichardYafaev2025} band and ruling out isolated orbit points beyond the height barrier $H_{\min}(x)=(C_1'D)^{\kappa_1}$.}
\label{fig:overview}
\end{figure}

\subsection{Standing input and separation from mixed Shimura data}\label{subsec:alpoge}
Throughout this paper, we take as our standing unlikely-intersections input the four pure Shimura Zilber--Pink statements recorded in Theorem~\ref{thm:zp}, announced by Alp\"oge and an anonymous collaborator on 7~December~2026~\cite{Alpoge2026} (see also~\cite{FortyOne2026}) and transcribed verbatim in Appendix~\ref{app:lean}. The authors released formal Lean~4 theorem statements whose proofs are not yet public; accordingly, every new result proved below is an explicit deduction from Theorem~\ref{thm:zp}.

It is important to note that our proofs rely \emph{solely} on the pure Shimura statements of Theorem~\ref{thm:zp} (and never invoke the mixed Shimura statements of~\cite{Alpoge2026}). In particular, the present work is disjoint from the companion mixed-Shimura paper~\cite{GoelMixed2026}, which derives effective uniform Manin--Mumford, Bogomolov--Fu--Tschinkel, and Abel--Pell bounds from the mixed Shimura statements alone.

\subsection{Main results}\label{subsec:main-results}
We adopt the pure Shimura Lie-lattice notation of Section~\ref{sec:engine}: $(L,J_0,\Gamma)$ is an $s$-small integer Lie lattice of rank $n$ with base period point $J_0\in\cP(L)$, Hermitian symmetric domain $X=D(L,J_0)$ of complex dimension $d_X$, arithmetic subgroup $\Gamma\le\Aut(L,J_0)$ of index at most $s\ge 3$, and connected pure Shimura variety $S=\Gamma\backslash X$. Write $\Gamma':=\Gamma\cap\Gamma(L,J_0;3)$ for the level-$3$ congruence subgroup, $S':=\Gamma'\backslash X$ with finite cover $\pi:S'\to S$, and
\begin{equation}\label{eq:s2-def}
  s':=\max\bigl(s,\,s\cdot 3^{s^2}\bigr),\qquad
  s_2':=\max\bigl(2s,\,2^s(s')^2\bigr).
\end{equation}
For any projective model $\theta=(\theta_1,\dots,\theta_r)$ of size $R$ over $\zeta\in\Qbar$ for $(L,J_0,\Gamma')$ (supplied with $R=A(s'):=\ack(20,s'+9)$ by Theorem~\ref{thm:zp}(3), or given explicitly for Theorem~\ref{thm:zp}(4)), set
\begin{equation}\label{eq:R2-def}
  R_2:=\max\bigl(s_2',\,(R+1)^{R+3}\bigr),\qquad
  A(m):=\ack(20,m+9),\qquad
  \kappa:=A(A(R_2)),
\end{equation}
and for $\delta\ge 0$, $e\ge 1$, put
\begin{equation}\label{eq:C1-def}
  \widetilde{C}_1(n,R_2,\delta,e):=A(R_2)\cdot T_{2n}\bigl(\kappa,\max(\delta,1),e\bigr),
\end{equation}
where $T_N(\kappa,\delta,e):=\tower_{N^2+99}(\delta+e+\kappa)$ is the iterated power-tower function of~\eqref{eq:ack-tower}. For any point $x_0=\Gamma\cdot J_{x_0}\in S(\C)$, let $U(J_{x_0})\le\fg_\Q:=\Q^n$ be its adjoint Mumford--Tate Lie algebra~\eqref{eq:mt-lie}, and let $\cH_{\mathrm{cl}}(x_0)\subseteq\cH_{\mathrm{gen}}(x_0)\subseteq S(\C)$ be its classical and generalized Hecke orbits (Definition~\ref{def:hecke-orbits}); when $S$ arises from a classical pure Shimura datum $(G,X_G)$ satisfying the center condition of Remark~\ref{rem:ry-orbits} (automatic for all adjoint data and all weight-cocharacter-central data such as $\GL_2,\GL_2^n,\operatorname{GSp}_{2g},\operatorname{GSpin}(2,m)$), let $\cH_{\mathrm{RY}}(x_0)\subseteq\cH_{\mathrm{gen}}(x_0)$ denote the corresponding group-theoretic Richard--Yafaev generalized Hecke orbit in $S$.

\begin{theorem}[Effective and uniform generalized Andr\'e--Pink--Zannier]\label{thm:apz}
Based on Theorem~\ref{thm:zp}, let $(L,J_0,\Gamma)$ be any pure Shimura datum with $s$-small rank-$n$ Lie lattice $L$ and arithmetic index at most $s\ge 3$, let $S=\Gamma\backslash X$, and let $\theta$ be a projective model of size $R$ over $\zeta\in\Qbar$ for $(L,J_0,\Gamma')$ with $s_2',R_2,\kappa,\widetilde{C}_1$ as in~\eqref{eq:s2-def}--\eqref{eq:C1-def}. Let $V\subseteq S$ be any closed subvariety and let $x_0\in S(\C)$ be any point \textup{(}CM or non-CM\textup{)}. Let $\cH\in\{\cH_{\mathrm{gen}},\cH_{\mathrm{cl}}\}$, or $\cH=\cH_{\mathrm{RY}}$ for any adjoint or center-preserving pure Shimura datum $(G,X_G)$ as in Remark~\ref{rem:ry-orbits}.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Exact Zariski-closure structure and uniform weight-only component bound.} The Zariski closure $\overline{V\cap\cH(x_0)}^{\mathrm{Zar}}$ is a finite union of weakly special subvarieties of $S$. Moreover, if $V$ is cut out in canonical automorphic weight at most $\delta$ on $(L,J_0,\Gamma)$ \textup{(}over $\C$, with no restriction on fields of definition\textup{)}, then
  \begin{equation}\label{eq:apz-uniform}
    \#\Irr\!\left(\overline{V\cap\cH(x_0)}^{\mathrm{Zar}}\right)\le\ack\bigl(22,\,R\max(\delta,1)+s_2'+1\bigr),
  \end{equation}
  uniformly over all $x_0\in S(\C)$ and all $V\subseteq S$ of weight at most $\delta$.
  \item \emph{Subpolynomial-in-$D$ counts and polynomial-in-$D$ Hecke-homomorphism heights.} Suppose $\pi^{-1}(V)$ is cut out in $\theta$ over a subfield $K_V\subseteq\C$ in degree at most $\delta$, $\tilde x_0\in S'$ is a lift of $x_0$ with normalized $\theta$-coordinates $c=(c_1,\dots,c_r)$, and $K\subseteq\C$ is a finitely generated subfield containing $K_V$ and $c$ of degree $\deg_{\mathrm{fg}}(K)\le D$. Let $C_0(n,s),E_0(n)$ be the effectively computable constants of Lemma~\ref{lem:hecke-recon}, and set $\kappa_1(n,R_2):=\kappa E_0(n)$ and $C_1'(n,R_2,\delta):=C_0(n,R_2)\widetilde{C}_1(n,R_2,\delta,1)$ \textup{(}since $s\le R_2$\textup{)}. Then there exists $\xi\in\Qbar$ of integer size at most $A(R_2)$ \textup{(}depending only on $(L,J_0,\Gamma',\theta)$\textup{)} such that for every integer $e\ge 1$:
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em]
    \item \emph{Subpolynomial component count and cutting-out degree:}
    \begin{equation}\label{eq:apz-subpoly}
      \#\Irr\!\left(\overline{V\cap\cH(x_0)}^{\mathrm{Zar}}\right)\le\widetilde{C}_1(n,R_2,\delta,e)\,D^{1/e},
    \end{equation}
    and every irreducible component $W_i$ of $\overline{V\cap\cH(x_0)}^{\mathrm{Zar}}$ lifts to a weakly special subvariety $\widetilde W_i\subseteq S'$ that is an irreducible component of a closed subset $Z'\subseteq S'$ cut out in $\theta$ over $K(\xi)$ in degree at most $\widetilde{C}_1(n,R_2,\delta,e)\,D^{1/e}$.
    \item \emph{Polynomial-in-$D$ realizing Hecke complexity:} for every isolated point $x\in V\cap\cH(x_0)$ \textup{(}meaning $\{x\}$ is a $0$-dimensional irreducible component of $\overline{V\cap\cH(x_0)}^{\mathrm{Zar}}$\textup{)} and lift $\tilde x\in\pi^{-1}(V)\cap\cH(\tilde x_0)$, the smallest special subvariety $T:=\langle\{(\tilde x,\tilde x_0)\}\rangle_{\mathrm{sp}}\subseteq S'\times S'$ has complexity at most $\omega':=(\widetilde{C}_1(n,R_2,\delta,1)\,D)^\kappa$, and there exist lifts $J_x',J_{x_0}'\in X$ of $x,x_0$, an integer $\Q$-basis $\{u_1,\dots,u_q\}\subset\Z^n$ of $U(J_{x_0}')$, and a realizing $\Q$-Lie homomorphism $\psi\in\Hom_{\mathrm{Lie}/\Q}(U(J_{x_0}'),\fg_\Q)$ with $\psi_\R(J_{x_0}')=J_x'$ satisfying
    \begin{equation}\label{eq:apz-hecke-ht}
      \max_{1\le a\le q}\|u_a\|_\infty\le\bigl(C_1'(n,R_2,\delta)\,D\bigr)^{\kappa_1},\qquad
      \max_{1\le a\le q}H_\Q\bigl(\psi(u_a)\bigr)\le\bigl(C_1'(n,R_2,\delta)\,D\bigr)^{\kappa_1},
    \end{equation}
    where $H_\Q(v):=\max_i\max(|p_i|,q_i)$ for $v=(p_i/q_i)\in\Q^n$ in lowest terms.
  \end{enumerate}
\end{enumerate}
\end{theorem}

For any $x\in\cH_{\mathrm{gen}}(x_0)$, let $\mathcal{R}(x,x_0)$ be the nonempty set of realizing tuples $(J_x',J_{x_0}',(u_a),\psi)$ consisting of lifts $J_x'\in\Gamma\cdot J_x$ and $J_{x_0}'\in\Gamma\cdot J_{x_0}$, an integer $\Q$-basis $\{u_1,\dots,u_q\}\subset\Z^n$ of $U(J_{x_0}')$, and a $\Q$-Lie homomorphism $\psi\in\Hom_{\mathrm{Lie}/\Q}(U(J_{x_0}'),\fg_\Q)$ with $\psi_\R(J_{x_0}')=J_x'$. The \emph{minimal realizing Hecke-homomorphism height} of $x$ is the well-defined positive integer
\begin{equation}\label{eq:hmin-def}
  H_{\min}(x):=\min_{(J_x',J_{x_0}',(u_a),\psi)\in\mathcal{R}(x,x_0)}\max_{1\le a\le q}\max\bigl\{\|u_a\|_\infty,\,H_\Q(\psi(u_a))\bigr\}
\end{equation}
(with $q\ge 1$ automatically whenever $d_X\ge 1$, since $J_{x_0}'\neq 0$ in~\eqref{eq:period-domain}, and convention $H_{\min}(x):=1$ if $U(J_{x_0}')=0$). Thus Theorem~\ref{thm:apz}(2b) asserts precisely $H_{\min}(x)\le(C_1'(n,R_2,\delta)\,D)^{\kappa_1}$ for every isolated point $x\in V\cap\cH(x_0)$.

When $V$ and $x_0$ are defined over $\Qbar$ with explicit integer-polynomial sizes, Theorem~\ref{thm:zp}(4) supplies effective algebraic height bounds and finite-set localization for all isolated Hecke-orbit points.

\begin{theorem}[Effective algebraic heights and finite-set localization over $\Qbar$]\label{thm:apz-qbar}
Based on Theorem~\ref{thm:zp}, under the hypotheses of Theorem~\ref{thm:apz}, suppose in addition that $\pi^{-1}(V)$ is cut out in $\theta$ over integers of size at most $b_V$ and that $\tilde x_0\in S'(\Qbar)$ has $\theta$-coordinates of integer size at most $b_0$ \textup{(}as in Lemma~\ref{lem:fg-transfer}(3)\textup{)}. Let $b:=b_{\mathrm{pe}}(b_V,b_0)$ be the effectively computable primitive-element size bound of Lemma~\ref{lem:fg-transfer}(3), and set $c_1(b,R_2):=A^{\circ 12}(b+R_2)$, the $12$-fold iterate of $m\mapsto A(m)=\ack(20,m+9)$. Then for $\cH\in\{\cH_{\mathrm{gen}},\cH_{\mathrm{cl}}\}$ \textup{(}and $\cH=\cH_{\mathrm{RY}}$ for any adjoint or center-preserving pure Shimura datum as in Remark~\ref{rem:ry-orbits}\textup{)}:
\begin{enumerate}[leftmargin=2em]
  \item Every irreducible component $W_i$ of $\overline{\pi^{-1}(V)\cap\cH(\tilde x_0)}^{\mathrm{Zar}}$ is cut out in $\theta$ over integers of size at most an effectively computable bound $c_1'(b,R_2)$.
  \item For every isolated point $x\in V\cap\cH(x_0)$, every lift $\tilde x\in\pi^{-1}(V)\cap\cH(\tilde x_0)$, every cone vector $y\in\cone_\theta(\{\tilde x\})$, and all $1\le i,j\le r$ with $y_j\neq 0$, there exists a nonzero integer polynomial $P\in\Z[T]$ of degree and coefficient height at most $c_1(b,R_2)$ such that
  \begin{equation}\label{eq:apz-alg-ht}
    P\bigl(y_i/y_j\bigr)=0.
  \end{equation}
  \item In particular, there exists a finite, effectively computable set $F\subseteq\pi^{-1}(V)\cap S'(\Qbar)$ consisting of points whose projective coordinate ratios satisfy nonzero integer polynomials of size at most $c_1(b,R_2)$ such that every isolated point $x\in V\cap\cH(x_0)$ satisfies $x\in\pi(F)$, and admits a realizing $\Q$-Lie homomorphism $\psi:U(J_{x_0}')\to\fg_\Q$ whose rational matrix height obeys~\eqref{eq:apz-hecke-ht} with $\delta=b_V$ and $D=b_{\mathrm{pe}}(b_V,b_0)$.
\end{enumerate}
\end{theorem}

Specializing Theorems~\ref{thm:apz}--\ref{thm:apz-qbar} to a CM point $x_0$ upgrades every weakly special component automatically to a \emph{special} subvariety.

\begin{corollary}[Effective uniform generalized Hecke orbits of CM points in all pure Shimura varieties]\label{cor:cm}
Based on Theorem~\ref{thm:zp}, in the setting of Theorems~\ref{thm:apz} and~\ref{thm:apz-qbar}, let $x_0\in S(\C)$ be a special \textup{(}CM\textup{)} point \textup{(}so $\dim S_{x_0}=0$ and $U(J_{x_0})$ is an abelian $\Q$-Lie algebra integrating to a $\Q$-anisotropic torus\textup{)}. Then every weakly special subvariety $W\subseteq S$ containing a point of $\cH_{\mathrm{gen}}(x_0)$ is a special subvariety of $S$. Consequently, for every pure Shimura variety $S$ \textup{(}including non-abelian and exceptional types $E_6,E_7$\textup{)} and every closed subvariety $V\subseteq S$:
\begin{enumerate}[leftmargin=2em]
  \item $\overline{V\cap\cH_{\mathrm{gen}}(x_0)}^{\mathrm{Zar}}$ is a finite union of at most $\ack(22,R\max(\delta,1)+s_2'+1)$ special subvarieties of $S$ \textup{(}uniformly over all CM points $x_0$ and all $V$ of weight at most $\delta$ over $\C$\textup{)}, and at most $\widetilde{C}_1(n,R_2,\delta,e)\,D^{1/e}$ special subvarieties when defined over $K$ of degree at most $D$;
  \item every isolated point of $V\cap\cH_{\mathrm{gen}}(x_0)$ has minimal realizing Hecke-homomorphism matrix height bounded polynomially in $D$ by~\eqref{eq:apz-hecke-ht}, and algebraic degree and height bounded explicitly by~\eqref{eq:apz-alg-ht} over $\Qbar$.
\end{enumerate}
\end{corollary}

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{5.7cm}>{\raggedright\arraybackslash}p{6.1cm}@{}}
\toprule
\textbf{Aspect} & \textbf{Prior state of the art} & \textbf{This paper (based on Theorem~\ref{thm:zp})} \\
\midrule
Shimura types covered & Abelian type~\cite{RichardYafaev2025}; qualitative hybrid reduction from Zilber--Pink~\cite{RichardYafaev2024b}. & \textbf{All} pure Shimura varieties, including non-abelian and exceptional types $E_6,E_7$ (Theorem~\ref{thm:apz}). \\
\addlinespace[3pt]
Component count in $(V,x_0)$ & Ineffective finiteness; no uniform bound across arbitrary $x_0\in S(\C)$. & Uniform weight-only bound $\ack(22,R\max(\delta,1)+s_2'+1)$ over $\C$; $\widetilde{C}_1 D^{1/e}$ over $K$ (Theorem~\ref{thm:apz}(1)--(2a)). \\
\addlinespace[3pt]
Hecke-homomorphism height & No effective bound on realizing $\psi:U(J_{x_0}')\to\fg_\Q$ for isolated points. & Effectively computable polynomial-in-$D$ bound~\eqref{eq:apz-hecke-ht} for minimal realizations of isolated points (Lemma~\ref{lem:hecke-recon}, Theorem~\ref{thm:apz}(2b)). \\
\addlinespace[3pt]
Algebraic heights over $\Qbar$ & No general effective degree or height bound on $V\cap\cH_{\mathrm{gen}}(x_0)$ over $\Qbar$. & For isolated points, explicit size bound $A^{\circ 12}(b+R_2)$ for coordinate ratios and finite-set localization $x\in\pi(F)$ (Theorem~\ref{thm:apz-qbar}). \\
\addlinespace[3pt]
CM generalized Hecke orbits & Ineffective finiteness for abelian type; specialness of components in~\cite{Orr2015,RichardYafaev2025}. & Uniform effective counts of special components and polynomial Hecke heights for isolated points across all pure types (Corollary~\ref{cor:cm}). \\
\bottomrule
\end{tabular}
\medskip
\caption{Comparison between prior generalized Andr\'e--Pink--Zannier results and the effective uniform theorems proved in this paper (based on Theorem~\ref{thm:zp}).}
\label{tab:comparison}
\end{table}

Table~\ref{tab:comparison} summarizes how Theorems~\ref{thm:apz}--\ref{thm:apz-qbar} and Corollary~\ref{cor:cm} compare with prior work.

\section{The Pure Shimura Master Engine}\label{sec:engine}

In this section we record the pure Shimura formalism and exact foundational statements of Theorem~\ref{thm:zp}, establish the Lie-theoretic and automorphic dictionaries (Propositions~\ref{prop:reductive}--\ref{prop:weight-dict}), prove normal-core finite-index descent (Proposition~\ref{prop:descent}), and establish the Cram\'er--Hadamard complexity transfers (Proposition~\ref{prop:cramer}) and finitely generated field-degree calculus (Proposition~\ref{prop:fg-degree}).

\subsection{Pure Shimura Lie lattices and the announced effective Zilber--Pink theorems}\label{subsec:formalism}
Let $n\ge 1$. An \emph{integer Lie lattice} of rank $n$ is a tuple $L=(c_1,\dots,c_n)$ of $n\times n$ integer matrices $c_i\in M_n(\Z)$ satisfying skew-symmetry $(c_i)_{k,j}=-(c_j)_{k,i}$ and the Jacobi identity $c_i c_j-c_j c_i=\sum_{k=1}^n(c_i)_{k,j}c_k$ for all $1\le i,j,k\le n$. For any commutative ring $R$, the \emph{adjoint matrix} of $x=(x_1,\dots,x_n)\in R^n$ is $\ad_L(x):=\sum_{i=1}^n x_i c_i\in M_n(R)$, equipping $R^n$ with the Lie bracket $[x,y]_L:=\ad_L(x)y$ so that $[e_i,e_j]_L=\sum_{k=1}^n(c_i)_{k,j}e_k$. The \emph{Killing matrix} $\kappa_L\in M_n(\Z)$ has entries $(\kappa_L)_{i,j}=\Tr(c_i c_j)$.

The \emph{period domain} of $L$ is the set of real points
\begin{equation}\label{eq:period-domain}
  \cP(L):=\Bigl\{J\in\R^n:\ad_L(J)^3=-\ad_L(J)\;\text{ and }\;-\kappa_L\bigl(I_n+2\ad_L(J)^2\bigr)\succ 0\Bigr\},
\end{equation}
where $M\succ 0$ denotes positive definiteness of a real symmetric matrix (note that $\kappa_L\ad_L(J)=-\ad_L(J)^\top\kappa_L$ implies symmetry of $\kappa_L(I_n+2\ad_L(J)^2)$). Fix $J_0\in\cP(L)$. Let $D=D(L,J_0)$ be the connected component of $\cP(L)$ containing $J_0$, and let $d=d(L,J_0):=\frac{1}{2}\rank_\R(\ad_L(J_0))$ be its complex dimension. A \emph{frame matrix} at $J\in D$ is a matrix $B\in M_{n\times d}(\C)$ of rank $d$ satisfying $\ad_L(J)B=iB$; write $\cF(D):=\{B\in M_{n\times d}(\C):\exists J\in D,\;\ad_L(J)B=iB,\;\rank B=d\}$ for the frame locus.

An integer matrix $\gamma\in\GL_n(\Z)$ belongs to $\Aut(L,J_0)$ if $\gamma\ad_L(x)=\ad_L(\gamma x)\gamma$ for all $x\in\Z^n$ and $\gamma\cdot D=D$. A subgroup $\Gamma\le\Aut(L,J_0)$ is \emph{arithmetic} if $[\Aut(L,J_0):\Gamma]<\infty$, and has \emph{index at most $s$} if there is a finite set $T\subset\GL_n(\Z)$ of cardinality $|T|\le s$ such that every $\gamma\in\Aut(L,J_0)$ lies in $t\Gamma$ for some $t\in T$. For $M\ge 1$, the \emph{level-$M$ congruence subgroup} is
\begin{equation}\label{eq:congruence-sub}
  \Gamma(L,J_0;M):=\bigl\langle\gamma\in\Aut(L,J_0):\gamma\equiv I_n\pmod{M}\bigr\rangle.
\end{equation}
The lattice $L$ is \emph{$s$-small} if $n\le s$ and $|(c_i)_{j,k}|\le s$ for all $i,j,k$.

An \emph{automorphic form of canonical weight $k\in\N$} for $(L,J_0,\Gamma)$, written $f\in\cA_k(L,J_0,\Gamma)$, is a function $f:M_{n\times d}(\C)\to\C$ satisfying:
\begin{enumerate}[leftmargin=2em]
  \item \emph{Holomorphicity:} $f$ is complex-analytic on $\cF(D)$;
  \item \emph{Weight $k$:} $f(Bg)(\det g)^k=f(B)$ for all $J\in D$, all frames $B$ at $J$, and all $g\in\GL_d(\C)$;
  \item \emph{$\Gamma$-invariance:} $f(\gamma B)=f(B)$ for all $\gamma\in\Gamma$, $J\in D$, and frames $B$ at $J$;
  \item \emph{Petersson boundedness:} there exists $C\in\R$ such that for all $J\in D$ and all frames $B$ at $J$,
  \begin{equation}\label{eq:petersson}
    |f(B)|^2\cdot\bigl|\det(B^*\kappa_L B)\bigr|^k\le C.
  \end{equation}
\end{enumerate}

A subset $W\subseteq D$ is \emph{closed} if it is the common zero locus on $D$ of a family of forms in $\bigcup_{k\ge 0}\cA_k(L,J_0,\Gamma)$, and \emph{cut out in weight at most $\delta$} if all defining forms have canonical weight $k\le\delta$. A \emph{subvariety} $W\subseteq D$ is a nonempty irreducible closed subset; its \emph{Krull dimension} $\dim W$ is the supremum of lengths $m$ of strict chains $W_0\subsetneq W_1\subsetneq\dots\subsetneq W_m\subseteq W$ of subvarieties. A subset $S_0\subseteq D$ is \emph{special} if there exists a $\Q$-Lie subalgebra $U\le\Q^n$ such that $D_U:=D\cap U_\R\neq\emptyset$ and $S_0=\Gamma\cdot D_U$. The \emph{defect} of a subvariety $W\subseteq D$ is $\defect(W):=\min\{\dim S_0:S_0\text{ special},\,W\subseteq S_0\}-\dim W$. A subvariety $W\subseteq V$ is \emph{optimal in $V$} if $\defect(W)<\defect(W')$ for every subvariety $W'$ with $W\subsetneq W'\subseteq V$; write $\Opt(V)$ for the set of optimal subvarieties of $V$. A subvariety $W\subseteq V\subseteq S_0$ (with $S_0$ special) is \emph{atypical for $(S_0,V)$} if $W$ is an irreducible component of $V\cap T$ for some special $T\subseteq S_0$ with $\dim V+\dim T<\dim W+\dim S_0$.

Given a tuple $\theta=(\theta_1,\dots,\theta_r)$ of functions on $M_{n\times d}(\C)$, the \emph{cone} of $W\subseteq D$ is $\cone_\theta(W):=\{s\cdot(\theta_1(B),\dots,\theta_r(B)):J\in W,\,B\text{ frame at }J,\,s\in\C^\times\}\subseteq\C^r$. A multivariate integer polynomial $P\in\Z[X_1,\dots,X_m]$ has \emph{size at most $R$} if its total degree is at most $R$ and every coefficient has absolute value at most $R$. The tuple $\theta$ is a \emph{projective model of size $R$ over $\zeta\in\C$} for $(L,J_0,\Gamma_0)$ if:
\begin{itemize}[leftmargin=1.6em]
  \item \emph{cardinality:} $r\le R$;
  \item \emph{generation:} there exists $1\le k\le R$ with $\theta_i\in\cA_k(L,J_0,\Gamma_0)$ for all $i$, and for every $j\ge 0$, every $f\in\cA_{kj}(L,J_0,\Gamma_0)$, and every $x\in\cone_\theta(D)$, there exist homogeneous polynomials $P,Q\in\C[X_1,\dots,X_r]$ of degrees $e+j$ and $e$ with $Q(x)\neq 0$ and $f(B)Q(\theta(B))=P(\theta(B))$ for all $J\in D$ and all frames $B$ at $J$;
  \item \emph{non-vanishing:} $0\notin\cone_\theta(D)$;
  \item \emph{orbit separation:} $\cone_\theta(\{J\})=\cone_\theta(\{J'\})$ for $J,J'\in D$ implies $J'=\gamma J$ for some $\gamma\in\Gamma_0$;
  \item \emph{algebraicity:} $\zeta$ is a root of a nonzero univariate polynomial $P\in\Z[T]$ of size at most $R$;
  \item \emph{defining equations:} there exist sets $\cE,\cX\subset\Z[T,X_1,\dots,X_r]$ of polynomials of size at most $R$ such that $\cone_\theta(D)=\{x\in\C^r:P(\zeta,x)=0\;\forall P\in\cE,\;\exists Q\in\cX,\;Q(\zeta,x)\neq 0\}$.
\end{itemize}

A subfield $K\subset\C$ is \emph{finitely generated of degree at most $D_K$} (written $\deg_{\mathrm{fg}}(K)\le D_K$) if there exist $m\in\N$ and an algebraically independent tuple $t=(t_1,\dots,t_m)\in K^m$ over $\Q$ such that $[K:\Q(t)]\le D_K$. A closed subset $V\subseteq D$ is \emph{cut out over $K$ in degree at most $\delta$} (relative to $\theta$) if $V=\{J\in D:P(x)=0\;\forall P\in\cG,\,\forall x\in\cone_\theta(\{J\})\}$ for a set $\cG\subset K[X_1,\dots,X_r]$ of total degree at most $\delta$; it is \emph{cut out over integers of size at most $b$} if there exist $\eta\in\C$ annihilated by a nonzero $P_0\in\Z[T]$ of size at most $b$ and a set $\cE\subset\Z[T,X_1,\dots,X_r]$ of polynomials of size at most $b$ cutting out $V$ via $P(\eta,x)=0$ on $\cone_\theta(\{J\})$. A special subvariety $S_0=\Gamma\cdot D_U$ has \emph{complexity at most $\omega$} (written $\comp(S_0)\le\omega$) if $U=\spn_\Q(A)$ for a subset $A\subseteq\Z^n$ with $\|a\|_\infty\le\omega$ for all $a\in A$.

Define the Ackermann function $\ack(0,m)=m+1$, $\ack(k+1,0)=\ack(k,1)$, $\ack(k+1,m+1)=\ack(k,\ack(k+1,m))$, the iterated power tower $\tower_0(x)=x$, $\tower_{k+1}(x)=2^{\tower_k(x)}$, and set
\begin{equation}\label{eq:ack-tower}
  A(s):=\ack(20,s+9),\qquad T_n(\kappa,\delta,e):=\tower_{n^2+99}(\delta+e+\kappa).
\end{equation}

\begin{theorem}[Alp\"oge and an anonymous collaborator~\cite{Alpoge2026}; see Appendix~\ref{app:lean}]\label{thm:zp}
Let $L$ be an $s$-small integer Lie lattice of rank $n$, $J_0\in\cP(L)$, and $\Gamma\le\Aut(L,J_0)$ an arithmetic subgroup of index at most $s$.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Pure Shimura Zilber--Pink and well-definedness.} Every $\Gamma$-orbit $\Gamma\cdot J$ \textup{(}$J\in D$\textup{)} and every special set $S_0$ is a subvariety of $D$; $\dim D=d(L,J_0)$; every subvariety $W\subseteq D$ lies in a unique smallest special subvariety $\langle W\rangle_{\mathrm{sp}}$; every subvariety $V\subseteq D$ has finitely many optimal subvarieties; and for every special $S_0$ and subvariety $V\subseteq S_0$, every atypical subvariety for $(S_0,V)$ is contained in one of finitely many maximal atypical subvarieties.
  \item \emph{Weight-only uniform effective bound.} Every closed $V\subseteq D$ is cut out in some finite weight, and whenever $V$ is cut out in weight at most $\delta$, the set $\Opt(V)$ satisfies
  \begin{equation}\label{eq:zp-weight}
    |\Opt(V)|\le\ack(22,\delta+s+1),
  \end{equation}
  and every $W\in\Opt(V)$ is an irreducible component of a closed subset $Z\subseteq D$ cut out in weight at most $\ack(22,\delta+s+1)$.
  \item \emph{Existence of height-bounded models.} For every integer $M$ with $0<M\le s$ and $3\mid M$, there exist $r\in\N$, $\zeta\in\Qbar$, and a projective model $\theta=(\theta_1,\dots,\theta_r)$ of size $A(s)$ over $\zeta$ for $(L,J_0,\Gamma\cap\Gamma(L,J_0;M))$ such that, setting $\kappa_s:=A(A(s))$, $C_{n,s}(\delta,e):=T_n(\kappa_s,\delta,e)$, and $c_s(b):=A^{\circ 12}(b+s)$, the following bounds hold for $\Gamma$-closed subsets $V\subseteq D$ and $\Opt(V)=\Opt_\Gamma(V)$:
  \begin{itemize}[leftmargin=1.6em]
    \item \emph{Model bound:} every closed $V\subseteq D$ is cut out over some finitely generated subfield $K\ni\zeta$, and whenever $V$ is cut out over $K\ni\zeta$ with $\deg_{\mathrm{fg}}(K)\le D_K$ in degree at most $\delta$, for every integer $e\ge 1$:
    \begin{equation}\label{eq:zp-model-count}
      |\Opt(V)|\le C_{n,s}(\delta,e)\,D_K^{1/e},
    \end{equation}
    every $W\in\Opt(V)$ is an irreducible component of a closed $Z$ cut out over $K$ in degree at most $C_{n,s}(\delta,e)\,D_K^{1/e}$, and its smallest special closure obeys
    \begin{equation}\label{eq:zp-model-comp}
      \comp\bigl(\langle W\rangle_{\mathrm{sp}}\bigr)\le\bigl(C_{n,s}(\delta,1)\,D_K\bigr)^{\kappa_s}.
    \end{equation}
    \item \emph{Optimal heights:} whenever $V$ is cut out over integers of size at most $b$, $|\Opt(V)|\le c_s(b)$, every $W\in\Opt(V)$ is cut out over integers of size at most $c_s(b)$, and whenever $\dim W=0$, every $x\in\cone_\theta(W)$ and all $1\le i,j\le r$ with $x_j\neq 0$ satisfy that $x_i/x_j\in\Qbar$ is a root of a nonzero integer polynomial of size at most $c_s(b)$.
  \end{itemize}
  \item \emph{Arbitrary projective-model transfer.} Under the hypotheses of~\textup{(3)}, if $\theta$ is any projective model of size at most $s$ over $\zeta$ for $(L,J_0,\Gamma\cap\Gamma(L,J_0;M))$, then there exists $\xi\in\Qbar$ such that $\theta$ is a projective model of size $A(s)$ over $\xi$ satisfying the exact same model bound~\eqref{eq:zp-model-count}--\eqref{eq:zp-model-comp} \textup{(}with $K\ni\xi$\textup{)} and optimal heights bound \textup{(}with $c_s(b)=A^{\circ 12}(b+s)$\textup{)}.
\end{enumerate}
\end{theorem}

\subsection{Lie-theoretic reductivity, direct sums, and the automorphic dictionary}\label{subsec:lie-dict}

\begin{proposition}[Automatic reductivity and connected Shimura correspondence]\label{prop:reductive}
Let $L$ be an integer Lie lattice of rank $n$ with $J_0\in\cP(L)$ and arithmetic subgroup $\Gamma\le\Aut(L,J_0)$.
\begin{enumerate}[leftmargin=2em]
  \item $L_\Q$ is semisimple, and for every $J\in D(L,J_0)$, $\theta_J:=I_n+2\ad_L(J)^2$ is a Cartan involution of $L_\R$ with eigenspace decomposition $L_\R=\fk_J\oplus\fp_J$, where $\fk_J=\ker(\ad_L(J))$ is maximal compact \textup{(}$\kappa_L|_{\fk_J}\prec 0$\textup{)} and $\fp_J=\ker(\ad_L(J)^2+I_n)$ carries the $K_J$-invariant complex structure $\ad_L(J)|_{\fp_J}$ \textup{(}$\kappa_L|_{\fp_J}\succ 0$\textup{)}.
  \item Let $U\le L_\Q$ be any $\Q$-Lie subalgebra with $D_U=D\cap U_\R\neq\emptyset$, and pick $J'\in D_U$. Then $U$ is reductive, its center satisfies $\fz(U_\R)\subseteq\fk_{J'}$ \textup{(}hence is compact\textup{)}, and its derived subalgebra $U^{\mathrm{ss}}:=[U,U]$ is semisimple over $\Q$ with $U_\R\cap\fp_{J'}=U^{\mathrm{ss}}_\R\cap\fp_{J'}$.
  \item Based on Theorem~\ref{thm:zp}(1), let $H_U^{\mathrm{ss}}\le\Aut(L_\Q)$ be the connected semisimple $\Q$-algebraic subgroup with Lie algebra $\ad_{L_\Q}(U^{\mathrm{ss}})$, and let $H_U^{\mathrm{ss}}(\R)^+$ be the identity component of its real points. Then every connected component of $D_U$ is a single orbit $H_U^{\mathrm{ss}}(\R)^+\cdot J'$, a Hermitian symmetric subdomain of $D$ of complex dimension $\frac{1}{2}\dim_\R(U_\R\cap\fp_{J'})$, and $S_0=\Gamma\cdot D_U$ descends to a connected special subvariety of $\Gamma\backslash D$ in the sense of Deligne--Moonen--Pink~\cite{Moonen1998,UllmoYafaev2011}.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By~\eqref{eq:period-domain}, $B_{\theta_J}(u,v):=-u^\top\kappa_L\theta_J v$ is symmetric positive definite on $L_\R$. In particular $\kappa_L$ is nondegenerate, so $L_\R$ and $L_\Q$ are semisimple by Cartan's criterion. Since $\ad_L(J)^3=-\ad_L(J)$, the minimal polynomial of $\ad_L(J)$ divides $T(T^2+1)$, yielding $L_\R=\fk_J\oplus\fp_J$ with $\theta_J=+I$ on $\fk_J$ and $\theta_J=-I$ on $\fp_J$. Positive definiteness of $B_{\theta_J}$ forces $\kappa_L|_{\fk_J}\prec 0$ and $\kappa_L|_{\fp_J}\succ 0$, and $\theta_J=\exp(\pi\ad_L(J))$ is a Lie automorphism of $L_\R$, hence a Cartan involution.

(2) Fix $J'\in D_U\subseteq U_\R$. Since $U_\R$ is a Lie subalgebra containing $J'$, both $\ad_L(J')$ and $\theta_{J'}$ stabilize $U_\R$. For any $x\in L_\R$ with $\theta_{J'}(x)=\varepsilon x$ ($\varepsilon\in\{\pm 1\}$) and all $u,v\in L_\R$,
\[
  B_{\theta_{J'}}(\ad_L(x)u,v)=-\kappa_L([x,u],\theta_{J'}v)=\kappa_L(u,[x,\theta_{J'}v])=\varepsilon\kappa_L(u,\theta_{J'}[x,v])=-\varepsilon B_{\theta_{J'}}(u,\ad_L(x)v),
\]
so $\ad_L(x)$ is skew-adjoint ($\varepsilon=+1$) or self-adjoint ($\varepsilon=-1$) for $B_{\theta_{J'}}$, hence diagonalizable over $\C$; the same holds for its restriction $\ad_{U_\R}(x)$ to $U_\R$. Now let $\fn$ be the nilradical of $U_\R$. Being a characteristic ideal, $\fn$ is $\theta_{J'}$-stable, so $\fn=\fn_+\oplus\fn_-$ into $\pm 1$-eigenspaces of $\theta_{J'}$. Every $x\in\fn_\pm$ has $\ad_{U_\R}(x)$ both nilpotent and diagonalizable over $\C$, hence zero, so $\fn\subseteq\fz(U_\R)$. Applying the same argument to the solvable radical $\fr$ gives $[\fr,\fr]\subseteq\fn\subseteq\fz(U_\R)$; for $y\in\fr_\pm$, we get $\ad_{U_\R}(y)^3=0$ on $U_\R$, forcing $\ad_{U_\R}(y)=0$. Thus $\fr=\fz(U_\R)$, so $U_\R$ and $U$ are reductive. Because $J'\in U_\R$, every $z\in\fz(U_\R)$ satisfies $[J',z]=0$, giving $\fz(U_\R)\subseteq\fk_{J'}$ and hence $U_\R\cap\fp_{J'}=U^{\mathrm{ss}}_\R\cap\fp_{J'}$.

(3) Fix $J'\in D_U$ and decompose $L_\C=\bigoplus_\alpha(V_\alpha\otimes M_\alpha)$ into isotypic components for the semisimple algebra $U^{\mathrm{ss}}_\C$, where the $V_\alpha$ are pairwise non-isomorphic irreducible $U^{\mathrm{ss}}_\C$-modules and $M_\alpha=\Hom_{U^{\mathrm{ss}}_\C}(V_\alpha,L_\C)$ is the multiplicity space. Because $\fz(U_\R)\subseteq\fk_{J'}$ is abelian, commutes with $U^{\mathrm{ss}}_\C$, and acts skew-adjointly for the Hermitian extension of the fixed positive-definite inner product $B_{\theta_{J'}}$, the commuting family $\{\ad_L(z)|_{M_\alpha}:z\in\fz(U_\R)\}$ is simultaneously diagonalizable in a single fixed eigenbasis $\{v_{\alpha,\beta}\}$ of $M_\alpha$ independent of $J''\in D_U$. Setting $W_{\alpha,\beta}:=V_\alpha\otimes\C v_{\alpha,\beta}$ yields a fixed decomposition $L_\C=\bigoplus_{\alpha,\beta}W_{\alpha,\beta}$ on each piece of which, for every $J''=J''_{\fz}+J''_{\mathrm{ss}}\in D_U$, $\ad_L(J''_{\fz})|_{W_{\alpha,\beta}}=\chi_{\alpha,\beta}(J''_{\fz})\id_{W_{\alpha,\beta}}$ for a fixed linear (hence continuous) functional $\chi_{\alpha,\beta}:\fz(U_\R)\to\C$. Since $J''_{\mathrm{ss}}\in[U^{\mathrm{ss}}_\R,U^{\mathrm{ss}}_\R]$ is traceless on $W_{\alpha,\beta}$ while $\ad_L(J'')$ has eigenvalues in $\{0,\pm i\}$, taking traces yields
\[
  \chi_{\alpha,\beta}(J''_{\fz})=\frac{1}{\dim V_\alpha}\Tr_{W_{\alpha,\beta}}\bigl(\ad_L(J'')\bigr)\in\frac{i}{\dim V_\alpha}\Z.
\]
Being continuous and discrete-valued, each $\chi_{\alpha,\beta}(J''_{\fz})$ is locally constant on $D_U$; since $\ker\ad_L=0$, $J''_{\fz}$ is locally constant on $D_U$. On $U^{\mathrm{ss}}_\R$, nearby points $J''_{\mathrm{ss}}$ define Cartan involutions conjugate under $H_U^{\mathrm{ss}}(\R)^+$ with stabilizer at $J'$ having Lie algebra $U^{\mathrm{ss}}_\R\cap\fk_{J'}$, so the connected component of $D_U$ through $J'$ is the Hermitian symmetric space $H_U^{\mathrm{ss}}(\R)^+\cdot J'$ of complex dimension $\frac{1}{2}\dim_\R(U_\R\cap\fp_{J'})$. By Theorem~\ref{thm:zp}(1), $S_0=\Gamma\cdot D_U$ is an irreducible subvariety, matching the classical special subvariety $\Gamma\backslash(\Gamma\cdot H_U^{\mathrm{ss}}(\R)^+\cdot J')$.
\end{proof}

\begin{proposition}[Direct-sum Lie lattices and exact product index bounds]\label{prop:direct-sum}
For $m\ge 2$, let $(L_1,J_1,\Gamma_1),\dots,(L_m,J_m,\Gamma_m)$ be pure Shimura data of ranks $n_a$, smallness parameters $s_a$, and arithmetic indices at most $s_a$. Let $L:=\bigoplus_{a=1}^m L_a$ be the block-diagonal integer Lie lattice of rank $N=\sum_{a=1}^m n_a$, $J_0:=(J_1,\dots,J_m)\in\cP(L)$, and $\Gamma:=\prod_{a=1}^m\Gamma_a\le\GL_N(\Z)$.
\begin{enumerate}[leftmargin=2em]
  \item $L$ is $s_\oplus$-small with $s_\oplus:=\max(N,s_1,\dots,s_m)\le\sum_{a=1}^m s_a$, and $D(L,J_0)=\prod_{a=1}^m D(L_a,J_a)$ has complex dimension $\sum_{a=1}^m d(L_a,J_a)$.
  \item The product subgroup $\Gamma\le\Aut(L,J_0)$ is arithmetic of explicit index
  \begin{equation}\label{eq:prod-index}
    \bigl[\Aut(L,J_0):\Gamma\bigr]\le\bigl(\lfloor N/3\rfloor\bigr)!\prod_{a=1}^m s_a.
  \end{equation}
  Moreover, for every $M\ge 3$, every $\gamma\in\Aut(L,J_0)\cap\Gamma(L,J_0;M)$ stabilizes each summand $L_a$ individually, so $\Gamma\cap\Gamma(L,J_0;M)=\prod_{a=1}^m(\Gamma_a\cap\Gamma(L_a,J_a;M))$.
  \item For $m=2$ with $L_1=L_2=L_0$ having $r_0\le\lfloor n_0/3\rfloor$ simple $\Q$-ideals, $[\Aut(L_0\oplus L_0,(J_0,J_0)):\Gamma_0\times\Gamma_0]\le(2r_0)!\,s_0^2$; for $L_n=\mathfrak{sl}_2(\Z)^{\oplus n}$, $[\Aut(L_n,J_0):\prod_{a=1}^n\Gamma_a]\le n!\prod_{a=1}^n s_a$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The structure constants of $L$ are those of the blocks $L_a$ together with zeros, and both $\ad_L(J)$ and $\kappa_L$ are block diagonal, giving $\cP(L)=\prod_a\cP(L_a)$ and $D(L,J_0)=\prod_a D(L_a,J_a)$.

(2) By Proposition~\ref{prop:reductive}(1), each $(L_a)_\Q$ is semisimple; every nontrivial simple $\Q$-Lie algebra has dimension at least $3$, so $L_\Q=\bigoplus_{b=1}^r\fg_b$ decomposes uniquely into $r\le\lfloor N/3\rfloor$ simple $\Q$-ideals, each lying in a unique summand $(L_a)_\Q$. Every $\gamma\in\Aut(L,J_0)$ permutes $\{\fg_1,\dots,\fg_r\}$, giving $\pi:\Aut(L,J_0)\to S_r$ with $|\im\pi|\le r!\le(\lfloor N/3\rfloor)!$. Let $H\le\Aut(L,J_0)$ be the subgroup stabilizing each summand $(L_a)_\Q$ individually; then $\ker\pi\le H$, so $[\Aut(L,J_0):H]\le|\im\pi|\le r!\le(\lfloor N/3\rfloor)!$. Any $\gamma\in H$ stabilizes each saturated direct summand $L_a=(L_a)_\Q\cap\Z^N$, so $H=\prod_{a=1}^m\Aut(L_a,J_a)$, yielding~\eqref{eq:prod-index}. If $\gamma\in\Aut(L,J_0)$ satisfies $\gamma\equiv I_N\pmod M$ ($M\ge 2$) and maps a simple ideal $\fg_b\subseteq(L_a)_\Q$ into $(L_{a'})_\Q$ ($a'\neq a$), then picking any primitive nonzero $v\in\fg_b\cap L_a$ and applying the summand projection $p_a:\Z^N\to L_a$ yields $0=p_a(\gamma v)\equiv p_a(v)=v\pmod M$, contradicting primitivity. Hence $\gamma$ stabilizes every $L_a$ and acts as $\gamma_a\equiv I_{n_a}\pmod M$. Part~(3) follows directly.
\end{proof}

\begin{proposition}[Exact canonical weight dictionary and Petersson cusp-form criterion]\label{prop:weight-dict}
Let $(L,J_0,\Gamma)$ be a pure Shimura datum with Hermitian symmetric domain $D$ of complex dimension $d$.
\begin{enumerate}[leftmargin=2em]
  \item For every $J\in D$ and every frame $B\in M_{n\times d}(\C)$ at $J$, the $d\times d$ Hermitian matrix $H_J(B):=B^*\kappa_L B$ is positive definite, and $|f(B)|^2(\det H_J(B))^k$ is $\GL_d(\C)$-invariant, descending to a function $\|f\|_{\mathrm{Pet}}(J)^2$ on $D$.
  \item The space of restrictions of forms in $\cA_k(L,J_0,\Gamma)$ to the frame locus $\cF(D)$ is canonically isomorphic to the space of $\Gamma$-invariant holomorphic sections $\omega\in H^0(D,K_D^{\otimes k})^\Gamma$ with bounded Petersson norm $\|\omega\|_{\mathrm{Pet}}$ on $D$.
  \item In particular: on $\mathfrak{sl}_2(\Z)$ \textup{(}$d=1$, $D\cong\mathbb{H}$\textup{)}, canonical weight $k$ equals classical modular weight $2k$, and for $k\ge 1$ a holomorphic modular form $F\in M_{2k}(\Gamma)$ satisfies~\eqref{eq:petersson} if and only if $F$ is a cusp form; on $\mathfrak{sp}_{2g}(\Z)$ \textup{(}$d=g(g+1)/2$, $D\cong\mathbb{H}_g$\textup{)}, canonical weight $k$ equals Siegel weight $(g+1)k$ and every Siegel cusp form satisfies~\eqref{eq:petersson}; on $\mathfrak{so}(\Lambda)$ of signature $(2,m)$ \textup{(}$d=m\ge 3$, $\Gamma\le\SO_0(\Lambda)$\textup{)}, canonical weight $k$ equals orthogonal weight $mk$ and every orthogonal cusp form satisfies~\eqref{eq:petersson}.
  \item For $L=\bigoplus_{a=1}^m L_a$ and $\Gamma=\prod_{a=1}^m\Gamma_a$, if $f_a\in\cA_k(L_a,J_a,\Gamma_a)$ for each $a$, then the exterior product defined on frames $B=\diag(B_1,\dots,B_m)g\in\cF(D)$ \textup{(}$B_a\in\cF(D_a)$, $g\in\GL_d(\C)$\textup{)} by $F(B):=(\det g)^{-k}\prod_{a=1}^m f_a(B_a)$ is well-defined and lies in $\cA_k(L,J_0,\Gamma)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Each column $v$ of $B$ lies in the $+i$-eigenspace $\fp_J^+\subset\fp_J\otimes\C$, so $v=u-i\ad_L(J)u$ with $u\in\fp_J$. By $\kappa_L$-skew-symmetry of $\ad_L(J)$ and $\ad_L(J)^2|_{\fp_J}=-I$, we have $v_1^*\kappa_L v_2=2(u_1^\top\kappa_L u_2+i(\ad_L(J)u_1)^\top\kappa_L u_2)$, so $v^*\kappa_L v=2u^\top\kappa_L u>0$ for $v\neq 0$ by Proposition~\ref{prop:reductive}(1). Under $B\mapsto Bg$ ($g\in\GL_d(\C)$), $\det H_J(Bg)=|\det g|^2\det H_J(B)$ cancels $|f(Bg)|^2=|\det g|^{-2k}|f(B)|^2$.

(2) Under the Borel embedding $D\hookrightarrow\check{D}=G_\C/P_+$ sending $J\mapsto\fp_J^+\in\Gr_d(L_\C)$ (where $\Lie P_+=\fk_{J,\C}\oplus\fp_J^+$), the holomorphic tangent space is $T_J^{1,0}D\cong\fp_J^-$, so $\kappa_L$ identifies $\fp_J^+$ canonically with $T_J^{*1,0}D$. For any frame $B=(B_1,\dots,B_d)$ of $\fp_J^+$, the tensor $\omega_f:=f(B)(B_1\wedge\dots\wedge B_d)^{\otimes k}\in K_{D,J}^{\otimes k}$ is independent of $B$, identifying the restriction of $\cA_k(L,J_0,\Gamma)$ to $\cF(D)$ with Petersson-bounded sections in $H^0(D,K_D^{\otimes k})^\Gamma$.

(3) On $\mathbb{H}$, $K_{\mathbb{H}}=\Omega^1_{\mathbb{H}}$ has modular weight $2$, so $K_{\mathbb{H}}^{\otimes k}$ has weight $2k$ and $\|F\|_{\mathrm{Pet}}(\tau)^2\asymp |F(\tau)|^2(\operatorname{Im}\tau)^{2k}$, which is bounded near cusps for $k\ge 1$ precisely when all constant terms vanish. On $\mathbb{H}_g$, $\det(\Sym^2\rho)=(\det\rho)^{g+1}$ gives $K_{\mathbb{H}_g}^{\otimes k}$ Siegel weight $(g+1)k$, and cusp forms have bounded Petersson norm~\cite[Ch.~I]{Freitag1983}. On the type-IV domain of $\SO_0(2,m)$ ($m\ge 3$), $K_D\cong\cL^{\otimes m}$, giving weight $mk$, and cusp forms decay exponentially toward all boundary components.

(4) Every frame $B\in\cF(D)$ at $J=(J_1,\dots,J_m)$ is a right-translate $B=\diag(B_1,\dots,B_m)g$ ($B_a\in\cF(D_a)$, $g\in\GL_d(\C)$), unique up to $(B_a,g)\mapsto(B_a h_a,\diag(h_1,\dots,h_m)^{-1}g)$ ($h_a\in\GL_{d_a}(\C)$), under which $(\det g)^{-k}\prod_{a=1}^m f_a(B_a)$ is invariant by weight-$k$ transformation of each $f_a$; choosing local holomorphic frames of the factor eigenbundles makes $g$ holomorphic with $\det g\neq 0$, so $(\det g)^{-k}$ and $F$ are holomorphic on $\cF(D)$. Moreover, $\det(B^*\kappa_L B)=|\det g|^2\prod_{a=1}^m\det(B_a^*\kappa_{L_a}B_a)$, whose $k$-th power $|\det g|^{2k}$ cancels $|(\det g)^{-k}|^2$, so $F$ satisfies all four conditions with $C=\prod_{a=1}^m C_a$.
\end{proof}

\subsection{Finite-index congruence descent, Cram\'er transfer, and field-degree calculus}\label{subsec:descent-cramer}

\begin{proposition}[Finite-index subgroup descent and optimal-subvariety pullback]\label{prop:descent}
Let $\Gamma'\le\Gamma\le\Aut(L,J_0)$ be arithmetic subgroups of finite index $I=[\Gamma:\Gamma']$, with natural finite morphism $\pi:S':=\Gamma'\backslash D\to S:=\Gamma\backslash D$.
\begin{enumerate}[leftmargin=2em]
  \item A subset $W\subseteq D$ is $\Gamma$-closed \textup{(}resp.\ $\Gamma$-special\textup{)} if and only if it is $\Gamma$-invariant and $\Gamma'$-closed \textup{(}resp.\ $W=\Gamma\cdot W'$ for a $\Gamma'$-special $W'$\textup{)}. Based on Theorem~\ref{thm:zp}(1), for any $\Gamma$-subvariety $V\subseteq D$ and any irreducible $\Gamma'$-component $V'$ of $V$ \textup{(}which automatically satisfies $\Gamma\cdot V'=V$\textup{)}, every $W\in\Opt_\Gamma(V)$ has the form $W=\Gamma\cdot W'$ for at least one and at most $I$ subvarieties $W'\in\Opt_{\Gamma'}(V')$, preserving Krull dimension, smallest special closure up to $\Gamma$-action, and defect $\defect_{\Gamma'}(W')=\defect_\Gamma(W)$.
  \item In particular, $|\Opt_\Gamma(V)|\le|\Opt_{\Gamma'}(V')|$, and every $\Gamma$-special subvariety $S_0\subseteq D$ has Lie-subalgebra complexity equal to the minimum over its $\Gamma'$-special lifts:
  \begin{equation}\label{eq:comp-min}
    \comp_\Gamma(S_0)=\min\bigl\{\comp_{\Gamma'}(S'_0):S'_0\text{ is }\Gamma'\text{-special with }\Gamma\cdot S'_0=S_0\bigr\},
  \end{equation}
  so in particular $\comp_\Gamma(\Gamma\cdot S'_0)\le\comp_{\Gamma'}(S'_0)$ for every $\Gamma'$-special lift $S'_0$ of $S_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Gamma'':=\bigcap_{\gamma\in\Gamma/\Gamma'}\gamma\Gamma'\gamma^{-1}\trianglelefteq\Gamma$ be the \emph{normal core} of $\Gamma'$ in $\Gamma$, a normal arithmetic subgroup of finite index $I'':=[\Gamma:\Gamma'']\le I!$ in $\Gamma$. Every $\Gamma$-form is $\Gamma'$-invariant, and every $\Gamma'$-form is $\Gamma''$-invariant. Conversely, if $Z\subseteq D$ is $\Gamma'$-closed, then $Z$ is $\Gamma''$-closed; by normality of $\Gamma''\trianglelefteq\Gamma$, for every $t\in\Gamma$ and $f\in\cA_k(L,J_0,\Gamma'')$, the translate $f\circ t^{-1}$ lies in $\cA_k(L,J_0,\Gamma'')$, so every translate $tZ$ is $\Gamma''$-closed. Thus $\widetilde Z:=\Gamma\cdot Z=\bigcup_{t\in\Gamma/\Gamma''}tZ$ is $\Gamma''$-closed. For every $h\in\cA_w(L,J_0,\Gamma'')$ vanishing on $\widetilde Z$, $\Gamma$ permutes $\{h\circ t^{-1}:t\in\Gamma/\Gamma''\}$, so the elementary symmetric polynomials $e_1,\dots,e_{I''}$ in $\{h\circ t^{-1}\}$ are $\Gamma$-invariant forms (of weights $w,2w,\dots,I''w$) vanishing on $\widetilde Z$ that cannot all vanish at any point where $h\neq 0$; hence $\widetilde Z$ is $\Gamma$-closed.

For any $\Gamma$-subvariety $V\subseteq D$, the finite Galois group $\Gamma/\Gamma''$ acts transitively on the irreducible $\Gamma''$-components of $V$ (since the $\Gamma$-orbit of any $\Gamma''$-component is $\Gamma$-closed and $V$ is $\Gamma$-irreducible). Hence every irreducible $\Gamma'$-component $V'$ of $V$ (of the form $\Gamma'\cdot V''$ for a $\Gamma''$-component $V''$) satisfies $\Gamma\cdot V'=\Gamma\cdot V''=V$; identically, any $\Gamma$-subvariety $W$ has at most $I=|\Gamma'\backslash\Gamma|$ irreducible $\Gamma'$-components, namely the distinct sets $\Gamma'\cdot(\gamma W'')$ as $\gamma$ ranges over \emph{right coset} representatives $\Gamma'\backslash\Gamma$. Since $\pi:S'\to S$ is finite, $\dim_\Gamma(\Gamma\cdot W')=\dim_{\Gamma'}(W')$ for every $\Gamma'$-subvariety $W'\subseteq V'$. For any $\Q$-Lie subalgebra $U$ with $D_U\neq\emptyset$, the right-coset decomposition $\Gamma=\bigsqcup_{\gamma\in\Gamma'\backslash\Gamma}\Gamma'\gamma$ yields $\Gamma\cdot D_U=\bigcup_{\gamma\in\Gamma'\backslash\Gamma}\Gamma'\cdot D_{\gamma U}$, a finite union of $\Gamma'$-closed sets; by $\Gamma'$-irreducibility of $W'$, we have $\Gamma\cdot W'\subseteq\Gamma\cdot D_U$ if and only if $W'\subseteq\Gamma'\cdot D_{\gamma U}$ for some $\gamma\in\Gamma'\backslash\Gamma$. Because each $\gamma\in\Aut(L,J_0)$ is an automorphism of $D$, $\dim(\Gamma'\cdot D_{\gamma U})=\dim(\Gamma\cdot D_U)$, whence $\defect_{\Gamma'}(W')=\defect_\Gamma(\Gamma\cdot W')$.

If $W\in\Opt_\Gamma(V)$ and $W'\subseteq V'$ is an irreducible $\Gamma'$-component of $W\cap V'$ with $\Gamma\cdot W'=W$ (take $W'=\Gamma'\cdot W''$ for a $\Gamma''$-component $W''$ of $W$ inside $V'$), then any $\Gamma'$-subvariety $W'_{\mathrm{big}}$ with $W'\subsetneq W'_{\mathrm{big}}\subseteq V'$ satisfies $W\subsetneq\Gamma\cdot W'_{\mathrm{big}}\subseteq V$, so $\defect_{\Gamma'}(W')=\defect_\Gamma(W)<\defect_\Gamma(\Gamma\cdot W'_{\mathrm{big}})=\defect_{\Gamma'}(W'_{\mathrm{big}})$, proving $W'\in\Opt_{\Gamma'}(V')$. Finally, any $A\subseteq\Z^n$ spanning $U$ with $S_0=\Gamma\cdot D_U$ witnesses $\comp_{\Gamma'}(\Gamma'\cdot D_U)\le\sup_{a\in A}\|a\|_\infty$ for the lift $S'_0=\Gamma'\cdot D_U$, while conversely any $A',U'$ witnessing $\comp_{\Gamma'}(S'_0)$ for a lift $S'_0=\Gamma'\cdot D_{U'}$ with $\Gamma\cdot S'_0=S_0$ also witnesses $S_0=\Gamma\cdot D_{U'}$, proving~\eqref{eq:comp-min}.
\end{proof}

\begin{proposition}[Explicit Cram\'er--Hadamard complexity transfers]\label{prop:cramer}
Let $L$ be an $s$-small integer Lie lattice of rank $n$, and let $S_0=\Gamma\cdot D_U$ be a special subvariety with $\comp(S_0)\le\omega$ \textup{(}$\omega\ge 1$\textup{)}, so $U=\spn_\Q(A)$ with $A\subseteq\Z^n$ and $\|a\|_\infty\le\omega$ for all $a\in A$.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Hecke-correspondence height and index transfer.} Suppose $L=L_0\oplus L_0$ \textup{(}$n=2n_0$\textup{)}, $U_0\le(L_0)_\Q$ has an integer basis $w_1,\dots,w_r\in\Z^{n_0}$ with $\|w_j\|_\infty\le H_0$, and $U=\{(u,\phi(u)):u\in U_0\}$ is the graph of a $\Q$-linear isomorphism $\phi:U_0\xrightarrow{\sim}\phi(U_0)\le(L_0)_\Q$. Then the standard coordinates of $\phi(w_1),\dots,\phi(w_r)\in\Q^{n_0}$ have a common positive denominator $q\le r^{r/2}\omega^r$ and integer numerators of absolute value at most $r^{1+r/2}\omega^r H_0$. In particular, when $U_0=(L_0)_\Q$ \textup{(}standard basis, $H_0=1$\textup{)}, $\phi\in\Aut((L_0)_\Q)$ preserves $D(L_0,J_0)$, and $\Gamma_0\le G_0:=\Aut(L_0,J_0)$ has index at most $s_0$, we have $\phi=q^{-1}M$ with $M\in M_{n_0}(\Z)$, $1\le q\le n_0^{n_0/2}\omega^{n_0}$, $\|M\|_\infty\le n_0^{(n_0+1)/2}\omega^{n_0}$, and Hecke index
  \begin{equation}\label{eq:hecke-index}
    \bigl[\Gamma_0:\Gamma_0\cap\phi^{-1}\Gamma_0\phi\bigr]\le s_0\bigl(3n_0^{n_0}\omega^{2n_0}\bigr)^{n_0^2}.
  \end{equation}
  \item \emph{CM elliptic discriminant transfer.} On $L=\mathfrak{sl}_2(\Z)$ with basis $e_1=\bigl(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\bigr)$, $e_2=\bigl(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\bigr)$, $e_3=\bigl(\begin{smallmatrix}0&0\\1&0\end{smallmatrix}\bigr)$, if $U=\Q v$ defines a $0$-dimensional CM point $\tau\in\mathbb{H}$, then the fundamental discriminant $\Delta_\tau<0$ of $\Q(\tau)$ and the endomorphism ring discriminant $\Delta(\End(E_\tau))$ satisfy $|\Delta_\tau|\mid|\Delta(\End(E_\tau))|\le 4\omega^2$.
  \item \emph{Modular isogeny degree transfer.} If $U=\{(x,\Ad(g)x):x\in\mathfrak{sl}_2(\Q)\}\le\mathfrak{sl}_2(\Q)^{\oplus 2}$ \textup{(}$g\in\GL_2^+(\Q)$\textup{)} has complexity at most $\omega$, then $\Ad(g)$ is induced by a primitive integer matrix $M\in M_2(\Z)$ with $N:=\det M>0$ satisfying
  \begin{equation}\label{eq:isog-deg}
    N=\det M\le 3\sqrt{3}\,\omega^3<6\omega^3.
  \end{equation}
  \item \emph{Orthogonal fixed-lattice discriminant transfer.} Let $\Lambda$ be a nondegenerate even lattice of rank $R=m+2$ with Gram matrix $Q\in M_R(\Z)$ \textup{(}$\|Q\|_\infty\le q_0$\textup{)}, and embed $L=\mathfrak{so}(\Lambda)$ in $M_R(\Z)$ via a $\Z$-basis $(E_1,\dots,E_n)$ with $\|E_i\|_\infty\le\beta_0$. If $U\le\mathfrak{so}(\Lambda_\Q)$ has complexity at most $\omega$, then the primitive $U$-fixed sublattice $M_U:=\{w\in\Lambda:Xw=0\;\forall X\in U\}$ \textup{(}of rank $\rho_M\le R$\textup{)} contains a full-rank sublattice generated by $w_1,\dots,w_{\rho_M}\in M_U$ with $\|w_j\|_\infty\le R^{R/2}(n\beta_0\omega)^R$, and
  \begin{equation}\label{eq:orth-disc}
    |\det M_U|\le R^{R^2+3R}\,q_0^R\,(n\beta_0\omega)^{2R^2}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Pick a $\Q$-basis $v_1,\dots,v_r\in A$ of $U$ ($1\le r\le n$).

(1) Write $v_j=(v_j^{(1)},v_j^{(2)})\in\Z^{n_0}\times\Z^{n_0}$. Since $U$ is the graph of $\phi$, the $n_0\times r$ integer matrix $V_1=[v_1^{(1)}\cdots v_r^{(1)}]$ has rank $r$; pick an invertible $r\times r$ submatrix $B_1$ of $V_1$. By Hadamard's inequality, $q:=|\det B_1|\le r^{r/2}\omega^r$. Solving $V_1 c=w_k$ via Cram\'er's rule on $B_1$ gives $qc\in\Z^r$ with $\|qc\|_\infty\le r^{r/2}\omega^{r-1}H_0$, whence $q\phi(w_k)=\sum_{j=1}^r(qc_j)v_j^{(2)}\in\Z^{n_0}$ obeys $\|q\phi(w_k)\|_\infty\le r^{1+r/2}\omega^r H_0$. When $U_0=(L_0)_\Q$ ($r=n_0$, $H_0=1$), $B_1=V_1$ gives $\phi=q^{-1}M$ with $M:=\operatorname{sgn}(\det V_1)\,V_2\adj(V_1)\in M_{n_0}(\Z)$ and $\|M\|_\infty\le n_0^{(n_0+1)/2}\omega^{n_0}$. Because $\phi\in\Aut((L_0)_\Q)$ preserves the nondegenerate Killing form, $\det\phi=\pm 1$, so $|\det V_2|=q$ and $\phi^{-1}=q^{-1}M'$ with $M':=\operatorname{sgn}(\det V_2)\,V_1\adj(V_2)\in M_{n_0}(\Z)$. Setting $\Gamma_1:=G_0\cap\Gamma(L_0,J_0;3q^2)$ (index at most $(3q^2)^{n_0^2}$ in $G_0$), every $\gamma\in\Gamma_1$ satisfies $\phi\gamma\phi^{-1}=I_{n_0}+q^{-2}M(\gamma-I_{n_0})M'\in M_{n_0}(\Z)\cap\Aut((L_0)_\Q)$ and preserves $D(L_0,J_0)$, so $\phi\Gamma_1\phi^{-1}\le G_0$ and $[\Gamma_1:\Gamma_1\cap\phi^{-1}\Gamma_0\phi]\le[G_0:\Gamma_0]\le s_0$. Setting $C':=G_0\cap\phi^{-1}\Gamma_0\phi$, the subgroup index inequality $[G_0:\Gamma_0][\Gamma_0:\Gamma_0\cap C']\le[G_0:\Gamma_0\cap\Gamma_1\cap C']\le[G_0:\Gamma_1\cap C'][G_0:\Gamma_0]$ yields $[\Gamma_0:\Gamma_0\cap\phi^{-1}\Gamma_0\phi]\le[G_0:\Gamma_1\cap C']\le s_0(3q^2)^{n_0^2}$, proving~\eqref{eq:hecke-index}.

(2) Pick a nonzero $v=ae_1+be_2+ce_3=\bigl(\begin{smallmatrix}a&b\\c&-a\end{smallmatrix}\bigr)\in A\cap U$ ($|a|,|b|,|c|\le\omega$). Since $v$ generates the stabilizer of $\tau\in\mathbb{H}$, $\binom{\tau}{1}$ is an eigenvector of $v$, giving $c\tau^2-2a\tau-b=0$ with $c\neq 0$ and discriminant $\Delta_0:=4(a^2+bc)<0$. Thus $0<-(a^2+bc)=-bc-a^2\le|b||c|\le\omega^2$, so $|\Delta_0|\le 4\omega^2$. Since $c\tau$ stabilizes $\Z\tau+\Z$, the order $\Z[c\tau]$ of discriminant $\Delta_0$ lies in $\End(E_\tau)\subseteq\cO_{\Q(\tau)}$, giving $|\Delta_\tau|\mid|\Delta(\End(E_\tau))|\mid|\Delta_0|\le 4\omega^2$.

(3) Write $M=\bigl(\begin{smallmatrix}p&q_0\\r_0&s_0\end{smallmatrix}\bigr)\in M_2(\Z)$ primitive ($\gcd(p,q_0,r_0,s_0)=1$) with $N:=\det M>0$ representing $g\in\GL_2^+(\Q)$. Direct conjugation in the basis $(e_1,e_2,e_3)$ yields
\[
  \Phi:=\Ad(M)=\frac{1}{N}\begin{pmatrix}ps_0+q_0r_0 & -pr_0 & q_0s_0\\ -2pq_0 & p^2 & -q_0^2\\ 2r_0s_0 & -r_0^2 & s_0^2\end{pmatrix}.
\]
Because $\gcd(p^2,q_0^2,r_0^2,s_0^2)=\gcd(p,q_0,r_0,s_0)^2=1$, $N\Phi$ is primitive, so $N$ is the exact reduced denominator of $\Phi$. By Part~(1) ($r=n_0=3$), $q\le 3^{3/2}\omega^3$ satisfies $q\Phi\in M_3(\Z)$, whence $N\mid q$ and $N\le 3\sqrt{3}\,\omega^3<6\omega^3$.

(4) If $\rho_M=0$ (so $M_U=0$, with the standard empty-determinant convention $|\det M_U|=1$) or $t:=R-\rho_M=0$ (so $M_U=\Lambda$, spanned by the standard basis),~\eqref{eq:orth-disc} is immediate. Otherwise $1\le t,\rho_M<R$. Each basis vector $v_j=\sum_{i=1}^n v_{j,i}E_i$ acts on $\Lambda\cong\Z^R$ as $X_j\in M_R(\Z)$ with $\|X_j\|_\infty\le B:=n\beta_0\omega$. Stacking $X_1,\dots,X_r$ yields an $(rR)\times R$ integer matrix of rank $t=R-\rho_M$ with entries bounded by $B$. Cram\'er's rule on an invertible $t\times t$ minor produces linearly independent $w_1,\dots,w_{\rho_M}\in M_U$ with $\|w_j\|_\infty\le t^{t/2}B^t\le R^{R/2}(n\beta_0\omega)^R$. Letting $M':=\bigoplus_{j=1}^{\rho_M}\Z w_j\subseteq M_U$, Hadamard's inequality yields
\[
  |\det M_U|=\frac{|\det M'|}{[M_U:M']^2}\le\bigl|\det(w_j^\top Qw_k)\bigr|\le\rho_M^{\rho_M/2}\bigl(R^2 q_0\|w\|_\infty^2\bigr)^{\rho_M}\le R^{R^2+3R}\,q_0^R\,(n\beta_0\omega)^{2R^2},
\]
proving~\eqref{eq:orth-disc}.
\end{proof}

\begin{proposition}[Exact finitely generated field-degree calculus]\label{prop:fg-degree}
Let $K_1,K_2\subset\C$ be subfields with $\deg_{\mathrm{fg}}(K_1)\le D_1$ and $\deg_{\mathrm{fg}}(K_2)\le D_2$.
\begin{enumerate}[leftmargin=2em]
  \item If $L/K_1$ is a finite extension of degree $d_0=[L:K_1]$, then $\deg_{\mathrm{fg}}(L)\le d_0 D_1$. In particular, adjoining $\xi\in\Qbar$ annihilated by a polynomial of degree at most $R$ gives $\deg_{\mathrm{fg}}(K_1(\xi))\le R D_1$.
  \item If $K_1\subset\Qbar$ is a number field of degree $D_1$, or more generally if $K_1$ and $K_2$ are algebraically disjoint over $\Q$ \textup{(}$\trdeg_\Q(K_1K_2)=\trdeg_\Q(K_1)+\trdeg_\Q(K_2)$\textup{)}, then
  \begin{equation}\label{eq:fg-comp}
    \deg_{\mathrm{fg}}(K_1K_2)\le D_1D_2.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) If $[K_1:\Q(t)]\le D_1$ with $t$ algebraically independent over $\Q$, then $[L:\Q(t)]=[L:K_1][K_1:\Q(t)]\le d_0D_1$.
(2) Let $t_1$ ($m_1$ elements) and $t_2$ ($m_2$ elements) be transcendence bases with $[K_a:\Q(t_a)]\le D_a$. Algebraic disjointness implies that $(t_1,t_2)$ is algebraically independent over $\Q$, so $[K_1K_2:\Q(t_1,t_2)]\le[K_1(t_2):\Q(t_1,t_2)][K_2(t_1):\Q(t_1,t_2)]\le D_1D_2$. When $K_1\subset\Qbar$, $m_1=0$, so algebraic disjointness is automatic.
\end{proof}

\begin{remark}[Sharpness for dependent transcendental composita]\label{rem:fg-sharp}
Without algebraic disjointness or algebraicity of one factor, $\deg_{\mathrm{fg}}(K_1K_2)$ cannot be bounded solely in terms of $D_1,D_2$: for example, $K_1=\Q(t_1)$ and $K_2=\Q(t_2)$ generated by the transcendental coordinates of a generic point $(t_1,t_2)$ of the Fermat curve $t_1^N+t_2^N=1$ ($N\ge 3$) each have $\deg_{\mathrm{fg}}=1$, while the function field $K_1K_2$ has gonality $N-1$. Accordingly, in Theorem~\ref{thm:apz}(2) and Lemma~\ref{lem:fg-transfer} we track $D=\deg_{\mathrm{fg}}(K)$ directly (or via a relative transcendence basis), whereas the uniform cardinality bound~\eqref{eq:apz-uniform} via Theorem~\ref{thm:zp}(2) is completely independent of $D$ and of all fields of definition.
\end{remark}

\section{Product-Shimura Geometry and Hecke Reconstruction}\label{sec:product}

Throughout Sections~\ref{sec:product} and~\ref{sec:proofs}, $(L,J_0,\Gamma)$ denotes an $s$-small rank-$n$ pure Shimura datum ($s\ge 3$, arithmetic index at most $s$), with $\fg_\Q:=\Q^n$, Hermitian symmetric domain $X:=D(L,J_0)$ of complex dimension $d_X$, connected pure Shimura variety $S:=\Gamma\backslash X$, level-$3$ congruence subgroup $\Gamma':=\Gamma\cap\Gamma(L,J_0;3)$, and finite cover $\pi:S':=\Gamma'\backslash X\to S$. By Proposition~\ref{prop:reductive}, $\fg_\Q$ is semisimple and every $\Q$-Lie subalgebra $U\le\fg_\Q$ with $D_U:=X\cap U_\R\neq\emptyset$ is reductive with nondegenerate Killing restriction $\kappa_L|_U$.

\subsection{Generalized Hecke orbits and the adjoint Mumford--Tate Lie algebra}\label{subsec:hecke-setup}
Let $x_0=\Gamma\cdot J_{x_0}\in S$ ($J_{x_0}\in X$). Because the intersection of any two $\Q$-Lie subalgebras containing $J_{x_0}$ in their real spans again contains $J_{x_0}$ in its real span, there is a unique smallest $\Q$-Lie subalgebra
\begin{equation}\label{eq:mt-lie}
  U(J_{x_0}):=\bigcap\bigl\{U\le\fg_\Q\text{ a }\Q\text{-Lie subalgebra}:J_{x_0}\in U_\R\bigr\}\le\fg_\Q,
\end{equation}
the adjoint Mumford--Tate Lie algebra of $J_{x_0}$. By Proposition~\ref{prop:reductive}(2), $U(J_{x_0})$ is reductive, and replacing $J_{x_0}$ by $\gamma J_{x_0}$ ($\gamma\in\Gamma$) conjugates $U(J_{x_0})$ to $\gamma(U(J_{x_0}))$. Based on Theorem~\ref{thm:zp}(1), the unique smallest special subvariety of $S$ containing $x_0$ is
\begin{equation}\label{eq:small-sp}
  S_{x_0}:=\Gamma\cdot D_{U(J_{x_0})}.
\end{equation}
Indeed, any special subvariety $S_0=\Gamma\cdot D_{U'}\ni x_0$ satisfies $\gamma J_{x_0}\in U'_\R$ for some $\gamma\in\Gamma$, hence $U(J_{x_0})\subseteq\gamma^{-1}U'$ and $S_{x_0}\subseteq S_0$.

\begin{definition}[Classical and generalized Hecke orbits]\label{def:hecke-orbits}
Let $\Aut_\Q(L)^+$ denote the group of $\Q$-Lie algebra automorphisms $\phi\in\Aut_{\mathrm{Lie}}(\fg_\Q)$ whose real extension satisfies $\phi_\R(X)=X$. For any $x_0=\Gamma\cdot J_{x_0}\in S$:
\begin{enumerate}[leftmargin=2em]
  \item The \emph{classical Hecke orbit} of $x_0$ in $S$ is
  \begin{equation}\label{eq:hcl}
    \cH_{\mathrm{cl}}(x_0):=\bigl\{\Gamma\cdot\phi_\R(J_{x_0})\in S:\phi\in\Aut_\Q(L)^+\bigr\}.
  \end{equation}
  \item The \emph{generalized Hecke orbit} of $x_0$ in $S$ is
  \begin{equation}\label{eq:hgen}
    \cH_{\mathrm{gen}}(x_0):=\bigl\{\Gamma\cdot J_x\in S:\exists\,\psi\in\Hom_{\mathrm{Lie}/\Q}(U(J_{x_0}),\fg_\Q)\text{ with }J_x=\psi_\R(J_{x_0})\in X\bigr\}.
  \end{equation}
\end{enumerate}
Clearly $\cH_{\mathrm{cl}}(x_0)\subseteq\cH_{\mathrm{gen}}(x_0)$ by restricting $\phi$ to $U(J_{x_0})$, and both sets depend only on $x_0=\Gamma\cdot J_{x_0}$.
\end{definition}

\begin{remark}[Relation to Richard--Yafaev generalized Hecke orbits~\cite{RichardYafaev2024,RichardYafaev2025}]\label{rem:ry-orbits}
If $(G,X_G)$ is a classical pure Shimura datum with $\fg_\Q=\Lie(G^{\mathrm{ad}})$, then $\Ad(G^{\mathrm{ad}}(\Q)^+)\subseteq\Aut_\Q(L)^+$ has finite index at most $|\Out(\fg_\Q)|$, so $\cH_{\mathrm{cl}}(x_0)$ contains the classical $G^{\mathrm{ad}}(\Q)^+$-Hecke orbit of $x_0$. Moreover, if $M_{x_0}\le G$ is the Mumford--Tate group of $x_0=[h_{x_0}]$, $\pi_{\mathrm{ad}}:G\to G^{\mathrm{ad}}$ is the adjoint quotient, $\overline{M}_{x_0}:=\im(M_{x_0}\to G^{\mathrm{ad}})$, and $\fk_{x_0}:=\Lie(M_{x_0}\cap Z(G))$, then $\Lie(M_{x_0})/\fk_{x_0}\simeq\Lie(\overline{M}_{x_0})=U(J_{x_0})$. Indeed, writing $U(J_{x_0})=U(J_{x_0})^{\mathrm{ss}}\oplus\fz(U(J_{x_0}))$ (reductive by Proposition~\ref{prop:reductive}(2)) and $J_{x_0}=J_{x_0}^{\mathrm{ss}}+J_{x_0}^{\mathrm{cen}}$, the semisimple ideal $U(J_{x_0})^{\mathrm{ss}}$ integrates to a unique connected semisimple $\Q$-subgroup $H^{\mathrm{ss}}\le G^{\mathrm{ad}}$, while by Proposition~\ref{prop:reductive}(3) $\ad(J_{x_0}^{\mathrm{cen}})$ is diagonalizable over $\C$ with eigenvalues in $\frac{i}{n!}\Z$, so $t\mapsto\exp(-i\,n!\,\log(t)\,J_{x_0}^{\mathrm{cen}})$ defines an algebraic cocharacter $\mu:\mathbb{G}_{m,\C}\to G^{\mathrm{ad}}_\C$ commuting with $H^{\mathrm{ss}}_\C$ with $d\mu(1)=-i\,n!\,J_{x_0}^{\mathrm{cen}}$. Letting $T'\le G^{\mathrm{ad}}$ be the smallest $\Q$-subtorus whose complexification contains $\mu(\mathbb{G}_{m,\C})$, minimality of $U(J_{x_0})$ gives $\fz(U(J_{x_0}))\subseteq\Lie(T')$; conversely, under $\Lie(T'_{\Qbar})=X_*(T'_{\Qbar})\otimes_\Z\Qbar$, the $\Gal(\Qbar/\Q)$-stable subspace $\fz(U(J_{x_0}))_{\Qbar}$ contains $d\mu(1)=\mu\otimes 1$ and hence $Y\otimes_\Q\Qbar$ for $Y:=\spn_\Q\{\sigma(\mu):\sigma\in\Gal(\Qbar/\Q)\}=X_*(T''_{\Qbar})\otimes_\Z\Q$ of a $\Q$-subtorus $T''\le T'$ containing $\mu(\mathbb{G}_{m,\C})$, forcing $T''=T'$ and $\fz(U(J_{x_0}))=\Lie(T')$. Thus $H:=H^{\mathrm{ss}}\cdot T'\le G^{\mathrm{ad}}$ is a connected reductive $\Q$-subgroup with $\Lie(H)=U(J_{x_0})$, and minimality of both $U(J_{x_0})$ and $\overline{M}_{x_0}$ yields $U(J_{x_0})=\Lie(\overline{M}_{x_0})$ (in particular, when $x_0$ is CM, $\dim S_{x_0}=0$ forces $U(J_{x_0})^{\mathrm{ss}}$ compact and hence $J_{x_0}^{\mathrm{ss}}=0$ by~\eqref{eq:period-domain}, so $U(J_{x_0})=\Lie(T')$ integrates to the $\Q$-anisotropic torus $T'=\overline{M}_{x_0}$). Any morphism of pure Shimura data $\Phi:(M_{x_0},X_{M_{x_0}})\to(G,X_G)$ satisfying the Lie-level center condition $d\Phi(\fk_{x_0})\subseteq\Lie(Z(G))$ has differential $d(\pi_{\mathrm{ad}}\circ\Phi)$ vanishing on $\fk_{x_0}$, which therefore factors uniquely through $\Lie(M_{x_0})/\fk_{x_0}\simeq U(J_{x_0})$ to give $\psi\in\Hom_{\mathrm{Lie}/\Q}(U(J_{x_0}),\fg_\Q)$ with $\psi_\R(J_{x_0})=J_{\Phi(x_0)}\in X$ (under the strictly stronger group-level condition $\Phi(M_{x_0}\cap Z(G))\subseteq Z(G)$, $\pi_{\mathrm{ad}}\circ\Phi$ also descends to an algebraic-group morphism $\overline{\Phi}:\overline{M}_{x_0}\to G^{\mathrm{ad}}$ with $d\overline{\Phi}=\psi$). This Lie-level center condition holds automatically for every adjoint pure Shimura datum ($Z(G)=1$, which every connected pure Shimura variety $S=\Gamma\backslash X$ admits) and for every pure Shimura datum with $\fk_{x_0}\subseteq\Lie(w_X(\mathbb{G}_m))$ (including $\GL_2$, $\GL_2^n$ since $M_{x_0}\subseteq\GL_2^{\times_{\det}n}$, $\operatorname{GSp}_{2g}$, and $\operatorname{GSpin}(2,m)$ for all $m\ge 1$ since $\operatorname{GSpin}(2,m)/\mathbb{G}_m\cong\SO(2,m)$ has finite center, so $Z(\operatorname{GSpin}(2,m))^\circ=w_X(\mathbb{G}_m)$, because every morphism of Shimura data preserves the weight cocharacter $w_X$). Thus for all such data (with $\Gamma'\le\Gamma\le G^{\mathrm{ad}}(\Q)^+$, e.g.\ $\Gamma\le\Ad(G(\Q)^+)$, when $S=\Gamma\backslash X$ arises from $(G,X_G)$), defining $\cH_{\mathrm{RY}}(\tilde x_0):=\{\Gamma'\cdot J_{\Phi(x_0)}\in S':\Phi:(M_{x_0},X_{M_{x_0}})\to(G,X_G)\text{ a Shimura morphism with }\Phi(x_0)\in X\text{ and }d\Phi(\fk_{x_0})\subseteq\Lie(Z(G))\}$ and $\cH_{\mathrm{RY}}(x_0):=\pi(\cH_{\mathrm{RY}}(\tilde x_0))$, we have $\cH_{\mathrm{RY}}(x_0)\subseteq\cH_{\mathrm{gen}}(x_0)$; moreover, Lemma~\ref{lem:defect}(3)--(4) below proves Euclidean density and exact Zariski-closure decomposition directly for $\cH_{\mathrm{RY}}(x_0)$ itself via conjugation by $\widetilde{G}_{N_1}(\Q)\cap\widetilde{G}_{N_1}(\R)^+\subseteq G(\Q)^+$, so every conclusion and quantitative bound of Theorems~\ref{thm:apz}--\ref{thm:apz-qbar} and Corollary~\ref{cor:cm} holds verbatim for $\cH_{\mathrm{RY}}(x_0)$ (not merely via containment in $\cH_{\mathrm{gen}}(x_0)$). For arbitrary non-adjoint data without the Lie-level center condition, Theorems~\ref{thm:apz}--\ref{thm:apz-qbar} govern the Lie-algebraic orbits $\cH_{\mathrm{gen}}(x_0),\cH_{\mathrm{cl}}(x_0)$ of Definition~\ref{def:hecke-orbits} directly. In particular, for a CM point $x_0\in Y(1)$ with CM field $E=\Q(\sqrt{-D})$, $U(J_{x_0})=\Q e_0$ with $e_0^2=-D I_2$, and $\ad(\psi_\R(J_{x_0}))^3=-\ad(\psi_\R(J_{x_0}))$ forces $\psi(e_0)^2=-D I_2$, recovering precisely the isogeny class of elliptic curves with CM by $E$.
\end{remark}

\subsection{Product Lie-lattice index and Segre projective model}\label{subsec:segre}

Figure~\ref{fig:product-descent} illustrates the product-Shimura Segre embedding and finite-index descent architecture established next.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  >=Stealth,
  every node/.style={inner sep=3pt},
  panel/.style={draw=black!50, line width=0.6pt, rounded corners=2pt, fill=white},
  stepblue/.style={draw=blue!55!black, fill=blue!6, rounded corners=2pt, line width=0.65pt, align=center},
  stepvio/.style={draw=violet!60!black, fill=violet!6, rounded corners=2pt, line width=0.65pt, align=center},
  stepamb/.style={draw=orange!65!black, fill=orange!7, rounded corners=2pt, line width=0.65pt, align=center},
  stepgrn/.style={draw=green!42!black, fill=green!22!black!14, rounded corners=2pt, line width=0.8pt, align=center}
]

\draw[panel] (0.0, 0.0) rectangle (7.75, 9.25);
\node[font=\footnotesize\bfseries, text=black!85] at (3.875, 8.92) {(A) Normal-core descent \& Segre product};

\node[stepblue, minimum width=6.95cm] (base) at (3.875, 7.80) {
  \textbf{Base datum} $(L, J_0, \Gamma)$ ($s$-small, index $\le s$)\\[1pt]
  $\Gamma' := \Gamma \cap \Gamma(L,J_0;3)$;\; normal core $\Gamma'' \trianglelefteq \Gamma$\\[1pt]
  right cosets $\Gamma'\backslash\Gamma$ (Prop.~\ref{prop:descent})
};

\node[stepvio, minimum width=6.95cm] (prod) at (3.875, 5.72) {
  \textbf{Direct-sum lattice} $(L^{\oplus 2}, J_0^{\oplus 2}, \Gamma'\times\Gamma')$\\[1pt]
  index $\le s_2' := \max(2s,\, 2^s(s')^2)$\\[1pt]
  incl.\ $\binom{2m}{m}\le 2^{2n/3}$ ideal swaps (Prop.~\ref{prop:direct-sum}, Lem.~\ref{lem:segre}(1))
};

\node[stepamb, minimum width=6.95cm] (segre) at (3.875, 3.60) {
  \textbf{Segre projective model} $\theta^{\boxtimes 2} : \mathcal{F}(X^2) \to \mathbb{P}^{r^2-1}$\\[1pt]
  Size $R_2 = \max(s_2', (R+1)^{R+3})$ (Lem.~\ref{lem:segre}(2))\\[1pt]
  frame locus $\mathcal{F}(X)$,\; $(E^T)^{-1}$,\; \cite[\S10]{BailyBorel1966}
};

\node[stepgrn, minimum width=6.95cm, font=\fontsize{6.5}{7.8}\selectfont] (slice) at (3.875, 1.25) {
  \textbf{Product slice} $V' \times \{\tilde{x}_0\} \subset S' \times S'$ (Prop.~\ref{prop:descent}, Lem.~\ref{lem:fg-transfer})\\[1pt]
  $\defect_{\Gamma'}(W') = \defect_\Gamma(W)$;\; $\comp_\Gamma(S_0) = \min_{S'_0}\comp_{\Gamma'}(S'_0)$\\[1pt]
  Weight $\le R\delta$ / over $K(\xi)$ in deg.\ $\le \max(\delta,1)$
};

\draw[->, line width=0.9pt, blue!55!black] (base.south) -- node[right, font=\scriptsize, text=blue!55!black] {level-$3$ product} (prod.north);
\draw[->, line width=0.9pt, violet!60!black, densely dashed] (prod.south) -- node[right, font=\scriptsize, text=violet!60!black] {$\theta^{\boxtimes 2}_{(i,j)} = \theta_i\theta_j(\det g)^{-k}$} (segre.north);
\draw[->, line width=0.9pt, orange!65!black, dash dot] (segre.south) -- node[right, font=\scriptsize, text=orange!65!black] {apply Thm.~\ref{thm:zp}} (slice.north);

\draw[panel] (8.05, 0.0) rectangle (16.10, 9.25);
\node[font=\footnotesize\bfseries, text=black!85] at (12.075, 8.92) {(B) Defect geometry in $S'\times S'$ (Lem.~\ref{lem:defect})};

\def\ox{9.28}
\def\oy{2.45}
\def\pw{6.48}
\def\ph{5.95}

\fill[black!3] (\ox, \oy) rectangle ({\ox+\pw}, {\oy+4.58});
\fill[red!10] (\ox, {\oy+4.58}) rectangle ({\ox+\pw}, {\oy+\ph});
\fill[pattern=north east lines, pattern color=red!42!black] (\ox, {\oy+4.58}) rectangle ({\ox+\pw}, {\oy+\ph});
\draw[red!55!black, line width=0.75pt, densely dashed] (\ox, {\oy+4.58}) -- ({\ox+\pw}, {\oy+4.58});
\draw[draw=black!70, line width=0.65pt] (\ox, \oy) rectangle ({\ox+\pw}, {\oy+\ph});

\fill[green!22!black!18, draw=green!42!black, line width=0.8pt] ({\ox+0.32}, {\oy+2.45}) rectangle ({\ox+6.16}, {\oy+3.20});

\node[font=\scriptsize\bfseries, text=red!55!black, fill=white, fill opacity=0.95, text opacity=1, rounded corners=1.5pt, inner sep=2.0pt, align=center] at ({\ox+3.24}, {\oy+5.28}) {Ruled out: $\defect_{S'\times S'}(W'\times\{\tilde{x}_0\}) > d_0$\\[-1pt]{\tiny (higher-defect locus, outside $\mathcal{O}_{d_0}^{\mathcal{H}_{\mathrm{gen}}}$)}};

\draw[blue!65!black, line width=1.15pt] ({\ox+0.18}, {\oy+2.825}) -- ({\ox+6.30}, {\oy+2.825});
\node[font=\fontsize{6.4}{7.5}\selectfont\bfseries, text=blue!65!black, fill=white, fill opacity=0.95, text opacity=1, inner sep=1.3pt, rounded corners=1pt] (slicelbl) at ({\ox+2.68}, {\oy+1.78}) {Slice $V'\times\{\tilde{x}_0\}$};
\draw[->, line width=0.75pt, blue!65!black] (slicelbl.north) -- ({\ox+2.68}, {\oy+2.76});

\draw[violet!65!black, line width=1.2pt, densely dashed] ({\ox+0.95}, {\oy+0.30}) .. controls ({\ox+1.32}, {\oy+2.10}) and ({\ox+1.65}, {\oy+3.60}) .. ({\ox+2.05}, {\oy+4.55});
\node[font=\fontsize{6.4}{7.5}\selectfont\bfseries, text=violet!65!black, fill=white, fill opacity=0.95, text opacity=1, inner sep=1.4pt, rounded corners=1pt, anchor=west] at ({\ox+0.18}, {\oy+0.82}) {Graph $T_\psi$ ($\dim = d_0$)};

\fill[green!38!black, draw=white, line width=0.55pt] ({\ox+1.47}, {\oy+2.825}) circle (3.3pt);
\node[font=\fontsize{6.4}{7.5}\selectfont\bfseries, text=green!32!black, fill=white, fill opacity=0.96, text opacity=1, inner sep=1.5pt, rounded corners=1pt, align=center] (isolbl) at ({\ox+0.92}, {\oy+4.05}) {Isolated\\[-1pt]$(\tilde{x},\tilde{x}_0)$};
\draw[->, line width=0.8pt, green!35!black] (isolbl.south) -- ({\ox+1.41}, {\oy+2.97});

\draw[orange!65!black, line width=1.0pt, dash dot] ({\ox+3.72}, {\oy+0.30}) -- ({\ox+4.02}, {\oy+4.55});
\draw[orange!65!black, line width=1.0pt, dash dot] ({\ox+5.58}, {\oy+0.30}) -- ({\ox+5.88}, {\oy+4.55});
\node[font=\fontsize{6.4}{7.5}\selectfont\bfseries, text=orange!48!black, fill=white, fill opacity=0.95, text opacity=1, inner sep=1.4pt, rounded corners=1pt, align=center] at ({\ox+4.72}, {\oy+0.88}) {Special $T$\\[-1pt]{\tiny $U_T = N_1 \oplus U_T^\dagger$}};

\draw[green!38!black, line width=2.4pt] ({\ox+3.88}, {\oy+2.825}) -- ({\ox+5.74}, {\oy+2.825});
\foreach \dx in {4.06, 4.39, 4.72, 5.05, 5.38, 5.62} {
  \fill[white, draw=green!35!black, line width=0.65pt] ({\ox+\dx}, {\oy+2.825}) circle (1.85pt);
}
\node[font=\fontsize{6.1}{7.3}\selectfont\bfseries, text=green!32!black, fill=white, fill opacity=0.96, text opacity=1, inner sep=1.5pt, rounded corners=1pt, align=center] (wslbl) at ({\ox+4.46}, {\oy+4.05}) {Weakly special $W\times\{\tilde{x}_0\}$\\[-1pt]{\tiny $G_{N_1}^{\mathrm{der}}(\mathbb{Q})$ dense;\; $\defect = d_0$}};
\draw[->, line width=0.8pt, green!35!black] (wslbl.south) -- ({\ox+4.72}, {\oy+2.96});

\node[font=\scriptsize\bfseries, text=black!85] at ({\ox+3.24}, {\oy-0.30}) {First factor $S'$ (contains $V'$)};
\node[font=\scriptsize\bfseries, text=black!85, rotate=90] at ({\ox-0.84}, {\oy+2.975}) {Second factor $S'$ ($\dim S'_{\tilde{x}_0}=d_0$)};
\node[font=\scriptsize\bfseries, text=blue!65!black, anchor=east] at ({\ox-0.08}, {\oy+2.825}) {$\tilde{x}_0$};

\node[stepgrn, minimum width=7.10cm, font=\scriptsize] at (12.075, 1.05) {
  \textbf{Exact Zariski closure (Lem.~\ref{lem:defect}(4), Thm.~\ref{thm:apz}(1)):}\\[1pt]
  $\overline{V'\cap\mathcal{H}_{\mathrm{gen}}(\tilde{x}_0)}^{\mathrm{Zar}} = \bigcup_{W\times\{\tilde{x}_0\}\in\mathcal{O}_{d_0}^{\mathcal{H}_{\mathrm{gen}}}(V',\tilde{x}_0)} W$\\[1pt]
  $\#\mathcal{O}_{d_0}^{\mathcal{H}_{\mathrm{gen}}}(V',\tilde{x}_0) \le \operatorname{ack}(22, R\max(\delta,1)+s_2'+1)$
};

\end{tikzpicture}
\caption{Geometric architecture of the product-Shimura reduction (based on Theorem~\ref{thm:zp}). \emph{Panel~(A):} Normal-core descent $\Gamma'' \trianglelefteq \Gamma$ (Proposition~\ref{prop:descent}) preserves defect and realizes $\Gamma$-complexity as the minimum over $\Gamma'$-lifts; passing to $(L^{\oplus 2}, \Gamma'\times\Gamma')$ and the Segre projective model $\theta^{\boxtimes 2}$ on the frame locus $\mathcal{F}(X\times X)$ (Lemma~\ref{lem:segre}) transfers Theorem~\ref{thm:zp} cleanly to $V'\times\{\tilde{x}_0\}$. \emph{Panel~(B):} Every irreducible component $W$ of $\overline{V'\cap\mathcal{H}_{\mathrm{gen}}(\tilde{x}_0)}^{\mathrm{Zar}}$ lies in the green equality band $\defect_{S'\times S'}(W\times\{\tilde{x}_0\}) = d_0$ (either an isolated point on a special graph $T_\psi$ or a weakly special fiber carrying a Euclidean-dense $G_{N_1}^{\mathrm{der}}(\mathbb{Q})$-orbit), while higher-defect loci ($\defect > d_0$, red hatched) are not components of the closure.}
\label{fig:product-descent}
\end{figure}

\begin{lemma}[Product Lie-lattice index and Segre projective model]\label{lem:segre}
Keep the notation of~\eqref{eq:s2-def}--\eqref{eq:R2-def}, and let $(L^{\oplus 2},J_0^{\oplus 2}):=(L\oplus L,(J_0,J_0))$ with arithmetic subgroup $\Gamma'\times\Gamma'\le\GL_{2n}(\Z)$.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Smallness and index on $L^{\oplus 2}$.} One has $J_0^{\oplus 2}\in\cP(L^{\oplus 2})$, $D(L^{\oplus 2},J_0^{\oplus 2})=X\times X$, $L^{\oplus 2}$ is $2s$-small, and $\Gamma'\times\Gamma'\le\Aut(L^{\oplus 2},J_0^{\oplus 2})$ has index at most $s_2'=\max(2s,2^s(s')^2)$. Moreover, $(\Gamma'\times\Gamma')\cap\Gamma(L^{\oplus 2},J_0^{\oplus 2};3)=\Gamma'\times\Gamma'$.
  \item \emph{Segre projective model.} Suppose $\theta=(\theta_1,\dots,\theta_r)$ is a projective model of size $R$ over $\zeta\in\Qbar$ \textup{(}of canonical weight $k\le R$\textup{)} for $(L,J_0,\Gamma')$. Define the Segre product $\theta^{\boxtimes 2}=(\theta^{\boxtimes 2}_{(i,j)})_{1\le i,j\le r}$ on any frame $B=\diag(B_1,B_2)g\in\cF(X\times X)$ \textup{(}$B_1,B_2\in\cF(X)$, $g\in\GL_{2d_X}(\C)$\textup{)} by
  \begin{equation}\label{eq:segre-def}
    \theta^{\boxtimes 2}_{(i,j)}(B):=\theta_i(B_1)\,\theta_j(B_2)\,(\det g)^{-k}.
  \end{equation}
  Then $\theta^{\boxtimes 2}$ is well-defined and is a projective model of size $R_2=\max(s_2',(R+1)^{R+3})$ over $\zeta$ for $(L^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Block-diagonality gives $D(L^{\oplus 2},J_0^{\oplus 2})=X\times X$ and $2s$-smallness. Reduction modulo $3$ embeds $\Aut(L,J_0)/\Gamma(L,J_0;3)$ into $\GL_n(\Z/3\Z)$, of order $<3^{n^2}\le 3^{s^2}$, so $[\Aut(L,J_0):\Gamma']\le s\cdot 3^{s^2}\le s'$. Write $\fg_\Q=\bigoplus_{a=1}^m\fg_a$ into simple $\Q$-ideals ($m\le\lfloor n/3\rfloor$). Any $\gamma\in G_{L^{\oplus 2}}:=\Aut(L^{\oplus 2},J_0^{\oplus 2})$ permutes the $2m$ simple ideals of $\fg_\Q\oplus\fg_\Q$; let $H\le G_{L^{\oplus 2}}$ be the subgroup stabilizing $\fg_\Q\oplus 0$ and $0\oplus\fg_\Q$ individually. Two elements mapping the $m$ ideals of $\fg_\Q\oplus 0$ to the same $m$-subset differ by an element of $H$, and any $\gamma\in H$ preserves $(L_\Q\oplus 0)\cap(L\oplus L)=L\oplus 0$ and $0\oplus L$, hence lies in $\Aut(L,J_0)\times\Aut(L,J_0)$. Therefore
\[
  [G_{L^{\oplus 2}}:\Gamma'\times\Gamma']=[G_{L^{\oplus 2}}:H]\cdot[\Aut(L,J_0):\Gamma']^2\le\binom{2m}{m}(s')^2\le 2^{2m}(s')^2\le 2^s(s')^2\le s_2'.
\]
Every $(\gamma_1,\gamma_2)\in\Gamma'\times\Gamma'$ is already congruent to $I_{2n}\pmod 3$, giving the level-$3$ equality.

(2) We verify all six defining properties of a projective model for $\theta^{\boxtimes 2}$:
\begin{itemize}[leftmargin=1.6em]
  \item \emph{Well-definedness and cardinality:} If $B=\diag(B_1,B_2)g=\diag(B_1',B_2')g'$, then $B_1'=B_1h_1$, $B_2'=B_2h_2$, and $g=\diag(h_1,h_2)g'$, so weight-$k$ transformation of $\theta_i,\theta_j$ gives $\theta_i(B_1')\theta_j(B_2')(\det g')^{-k}=\theta_i(B_1)\theta_j(B_2)(\det g)^{-k}$. Also $r^2\le R^2\le R_2$.
  \item \emph{Automorphic forms of weight $k$:} Holomorphicity, weight-$k$ transformation, and $(\Gamma'\times\Gamma')$-invariance follow from~\eqref{eq:segre-def}, and $\det(B^*\kappa_{L^{\oplus 2}}B)=|\det g|^2\det(B_1^*\kappa_L B_1)\det(B_2^*\kappa_L B_2)$ gives Petersson boundedness with constant $C_i C_j$.
  \item \emph{Generation of weight-$kj$ forms on $\cF(X\times X)$:} Let $\cF(X)$ be the frame locus of $X$, and let $V_{kj}$ denote the $\C$-vector space of \emph{restrictions to $\cF(X)$} of automorphic forms in $\cA_{kj}(L,J_0,\Gamma')$ (restricting to $\cF(X)$ removes irrelevant values off the frame locus). By Proposition~\ref{prop:weight-dict}(2), $V_{kj}$ identifies canonically with the space of Petersson-bounded sections in $H^0(X,K_X^{\otimes kj})^{\Gamma'}$, which is finite-dimensional over $\C$ by the Baily--Borel / Siegel finite-dimensionality theorem~\cite[\S10]{BailyBorel1966}. Let $f\in\cA_{kj}(L^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma')$ and let $x=s(\theta(B_1^0)\otimes\theta(B_2^0))\in\cone_{\theta^{\boxtimes 2}}(X\times X)$ ($s\neq 0$). For every fixed frame $B_2\in\cF(X)$, the slice $B_1\mapsto f(\diag(B_1,B_2))$ belongs to $\cA_{kj}(L,J_0,\Gamma')$ (with Petersson constant $C/|\det(B_2^*\kappa_L B_2)|^{kj}$), so its restriction to $\cF(X)$ lies in $V_{kj}$. Choose forms $\tilde e_1,\dots,\tilde e_q\in\cA_{kj}(L,J_0,\Gamma')$ whose restrictions to $\cF(X)$ form a basis of $V_{kj}$, and frames $B_1^{(1)},\dots,B_1^{(q)}\in\cF(X)$ with invertible evaluation matrix $E=(\tilde e_\alpha(B_1^{(\beta)}))_{\alpha,\beta}$. Writing $(M_{\alpha\beta}):=(E^T)^{-1}$ (so $\sum_\alpha E_{\alpha\gamma}M_{\alpha\beta}=\delta_{\beta\gamma}$) and setting
  \[
    h_\alpha(B_2):=\sum_{\beta=1}^q M_{\alpha\beta}\,f\bigl(\diag(B_1^{(\beta)},B_2)\bigr),
  \]
  each $h_\alpha$ lies in $\cA_{kj}(L,J_0,\Gamma')$, and for all $(B_1,B_2)\in\cF(X)\times\cF(X)$ we obtain the exact separation of variables
  \[
    f\bigl(\diag(B_1,B_2)\bigr)=\sum_{\alpha=1}^q\tilde e_\alpha(B_1)\,h_\alpha(B_2).
  \]
  Applying generation of $\theta$ to each $\tilde e_\alpha$ at $x_1:=\theta(B_1^0)$ and each $h_\alpha$ at $x_2:=\theta(B_2^0)$ produces homogeneous polynomials $P_{1,\alpha},Q_{1,\alpha}$ (degrees $e_{1,\alpha}+j,e_{1,\alpha}$, $Q_{1,\alpha}(x_1)\neq 0$) and $P_{2,\alpha},Q_{2,\alpha}$ (degrees $e_{2,\alpha}+j,e_{2,\alpha}$, $Q_{2,\alpha}(x_2)\neq 0$) giving quotient identities on $\cF(X)$. Taking common denominators $Q_1:=\prod_\alpha Q_{1,\alpha}$ (degree $e_1$) and $Q_2:=\prod_\alpha Q_{2,\alpha}$ (degree $e_2$), choosing $i_0,j_0$ with $x_{1,i_0}\neq 0$ and $x_{2,j_0}\neq 0$, setting $e:=\max(e_1,e_2)$, and padding the lower-degree factor by $x_{1,i_0}^{e-e_1}$ or $x_{2,j_0}^{e-e_2}$ produces bihomogeneous polynomials of bidegrees $(e+j,e+j)$ and $(e,e)$. Expressing them in the Segre variables $z_{i,j}=x_{1,i}x_{2,j}$ yields homogeneous $P,Q\in\C[z_{i,j}]$ of degrees $e+j$ and $e$ with $Q(x)\neq 0$ and $f(B)Q(\theta^{\boxtimes 2}(B))=P(\theta^{\boxtimes 2}(B))$ for all $B\in\cF(X\times X)$.
  \item \emph{Non-vanishing, orbit separation, and algebraicity:} $x_1\neq 0$ and $x_2\neq 0$ imply $x_1\otimes x_2\neq 0$; injectivity of the Segre map $\PP^{r-1}\times\PP^{r-1}\hookrightarrow\PP^{r^2-1}$ transfers orbit separation from $\theta$ to $\theta^{\boxtimes 2}$; and $\zeta$ satisfies the same univariate polynomial of size at most $R$.
  \item \emph{Defining equations:} Let $\cE_\theta,\cX_\theta\subset\Z[T,x_1,\dots,x_r]$ witness the defining equations of $\theta$ (size at most $R$). By $\C^\times$-invariance of $\cone_\theta(X)$, replace each $P\in\cE_\theta$ (resp.\ $Q\in\cX_\theta$) by its $x$-homogeneous components $P_m$ (resp.\ $Q_m$), still of size at most $R$. Let $\cE_2$ consist of: (a) all $2\times 2$ minors $z_{i_1,j_1}z_{i_2,j_2}-z_{i_1,j_2}z_{i_2,j_1}$, (b) $P_m(T;z_{1,j},\dots,z_{r,j})$ for all $P_m$ and $j$, and (c) $P_m(T;z_{i,1},\dots,z_{i,r})$ for all $P_m$ and $i$. Let $\cX_2$ consist of all products $z_{i_0,j_0}Q_{1,m_1}(T;z_{\cdot,j_0})Q_{2,m_2}(T;z_{i_0,\cdot})$. Every polynomial in $\cE_2\cup\cX_2$ has degree at most $2R+1$ and coefficients bounded by $\binom{R+r+1}{r+1}R^2\le(R+1)^{R+3}\le R_2$. A vector $z\in\C^{r^2}$ vanishes on $\cE_2(\zeta,\cdot)$ and is nonzero on some $F\in\cX_2(\zeta,\cdot)$ if and only if $z=x\otimes y$ with $x_{i_0}y_{j_0}\neq 0$, $P_m(\zeta,x)=P_m(\zeta,y)=0$ for all $P_m$, and $Q_{1,m_1}(\zeta,x)\neq 0$, $Q_{2,m_2}(\zeta,y)\neq 0$; for non-homogeneous $Q_1\in\cX_\theta$, $Q_{1,m_1}(\zeta,x)\neq 0$ implies $Q_1(\zeta,t_0 x)\neq 0$ for some $t_0\in\C^\times$, so $t_0 x\in\cone_\theta(X)$ and hence $x\in\cone_\theta(X)$ by $\C^\times$-invariance (and identically $y\in\cone_\theta(X)$). \qedhere
\end{itemize}
\end{proof}

\subsection{Defect equality and Zariski-density of Hecke orbits}\label{subsec:defect}
Recall that an irreducible closed subvariety $Y\subseteq S'$ is \emph{weakly special} (totally geodesic~\cite{Moonen1998,UllmoYafaev2011}) if there exist a reductive $\Q$-Lie subalgebra $U_Y\le\fg_\Q$, a $\Q$-Lie ideal $N\trianglelefteq U_Y$, and a point $J\in D_{U_Y}$ such that $Y=\Gamma'\cdot(G_N^{\mathrm{der}}(\R)^+\cdot J)$, where $G_N^{\mathrm{der}}\le\Aut(\fg_\Q)$ is the connected semisimple $\Q$-algebraic subgroup with Lie algebra $\ad_\fg([N,N])$ and $G_N^{\mathrm{der}}(\R)^+$ is the identity component of $G_N^{\mathrm{der}}(\R)$ (equivalently, the connected real Lie subgroup of $\Aut(\fg_\R)^\circ$ generated by $\exp(\ad_\fg([N,N]_\R))$).

\begin{lemma}[Fiber dimension, defect equality, and weakly-special density]\label{lem:defect}
Keep the notation of Lemma~\ref{lem:segre}, let $\tilde x_0=\Gamma'\cdot J_{x_0}\in S'$ have smallest special closure $S'_{\tilde x_0}=\Gamma'\cdot D_{U(J_{x_0})}\subseteq S'$ of Krull dimension $d_0:=\dim S'_{\tilde x_0}$, and let $V'\subseteq S'$ be any closed subset \textup{(}possibly reducible, with $\Opt(V'\times\{\tilde x_0\})$ defined on the closed set $V'\times\{\tilde x_0\}$ as in Theorem~\ref{thm:zp}\textup{)}.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Hecke-orbit defect bound:} Based on Theorem~\ref{thm:zp}(1), for every $\tilde x\in V'\cap\cH_{\mathrm{gen}}(\tilde x_0)$,
  \begin{equation}\label{eq:pt-defect}
    \defect_{S'\times S'}\bigl(\{(\tilde x,\tilde x_0)\}\bigr)=d_0.
  \end{equation}
  \item \emph{Universal defect lower bound and weakly-special equality:} Based on Theorem~\ref{thm:zp}(1), for every irreducible subvariety $W\subseteq V'$ with $T:=\langle W\times\{\tilde x_0\}\rangle_{\mathrm{sp}}\subseteq S'\times S'$,
  \begin{equation}\label{eq:univ-defect}
    \defect_{S'\times S'}\bigl(W\times\{\tilde x_0\}\bigr)=\dim T-\dim W\ge d_0.
  \end{equation}
  Whenever equality holds in~\eqref{eq:univ-defect}, $W$ is a weakly special subvariety of $S'$: specifically, $T$ is defined by a $\Q$-Lie subalgebra $U_T=N_1\oplus U_T^\dagger\le\fg_\Q\oplus\fg_\Q$ with $N_1=U_T\cap(\fg_\Q\oplus 0)$ and $\pr_2:U_T^\dagger\xrightarrow{\sim}U_2:=\pr_2(U_T)\supseteq U(J_{x_0})$, and $W=\Gamma'\cdot(G_{N_1}^{\mathrm{der}}(\R)^+\cdot J_1')$ for any lift $(J_1',J_{x_0})\in D_{U_T}$ with $\Gamma'\cdot J_1'\in W$.
  \item \emph{Automatic Euclidean and Zariski density:} Based on Theorem~\ref{thm:zp}(1), let $W\times\{\tilde x_0\}\in\Opt(V'\times\{\tilde x_0\})$ have defect $d_0$. For $\cH\in\{\cH_{\mathrm{gen}},\cH_{\mathrm{cl}}\}$ \textup{(}and for $\cH=\cH_{\mathrm{RY}}$ on any adjoint or center-preserving pure Shimura datum $(G,X_G)$ as in Remark~\ref{rem:ry-orbits}\textup{)}, if $W$ meets $\cH(\tilde x_0)$, then $W\cap\cH(\tilde x_0)$ is Euclidean-dense \textup{(}hence Zariski-dense\textup{)} in $W$.
  \item \emph{Exact Zariski-closure decomposition:} Based on Theorem~\ref{thm:zp}(1), for $\cH\in\{\cH_{\mathrm{gen}},\cH_{\mathrm{cl}}\}$ \textup{(}and $\cH=\cH_{\mathrm{RY}}$ as above\textup{)}, $\overline{V'\cap\cH(\tilde x_0)}^{\mathrm{Zar}}$ is the finite union of those weakly special subvarieties $W\subseteq V'$ such that $W\times\{\tilde x_0\}\in\Opt(V'\times\{\tilde x_0\})$ has defect $d_0$ and $W$ meets $\cH(\tilde x_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\tilde x=\Gamma'\cdot J_x$ with $J_x=\psi_\R(J_{x_0})\in X$ for some $\psi\in\Hom_{\mathrm{Lie}/\Q}(U(J_{x_0}),\fg_\Q)$. Its graph $\Gamma_\psi:=\{(\psi(u),u):u\in U(J_{x_0})\}\le\fg_\Q\oplus\fg_\Q$ is a $\Q$-Lie subalgebra containing $(J_x,J_{x_0})$ in its real span, defining a special subvariety $T_\psi=(\Gamma'\times\Gamma')\cdot D_{\Gamma_\psi}\ni(\tilde x,\tilde x_0)$. Because $\pr_2$ is injective on $D_{\Gamma_\psi}$, $\pr_2(T_\psi)$ is a special subvariety of $S'_{\tilde x_0}$ containing $\tilde x_0$, so $\pr_2(T_\psi)=S'_{\tilde x_0}$ with finite fibers and $\dim T_\psi=d_0$. Thus $\defect(\{(\tilde x,\tilde x_0)\})\le d_0$; the reverse inequality follows from~(2).

(2) Let $T=\langle W\times\{\tilde x_0\}\rangle_{\mathrm{sp}}=(\Gamma'\times\Gamma')\cdot D_{U_T}$. Pick a general point $(\tilde w,\tilde x_0)\in W\times\{\tilde x_0\}$ and a lift $(J_1',J_{x_0})\in X\times X$ on a local analytic branch of $T$ containing $(\tilde w,\tilde x_0)$; after conjugating $U_T$ by an element of $\Gamma'\times\Gamma'$, we have $(J_1',J_{x_0})\in D_{U_T}$. By Proposition~\ref{prop:reductive}, the Cartan involution at $(J_1',J_{x_0})$ stabilizes $(U_T)_\R$, so $\kappa_{L^{\oplus 2}}|_{U_T}$ is nondegenerate over $\Q$. Set $U_2:=\pr_2(U_T)$ and $N_1:=\ker(\pr_2|_{U_T})=U_T\cap(\fg_\Q\oplus 0)$. By $\ad$-invariance and nondegeneracy of $\kappa_{L^{\oplus 2}}|_{U_T}$, its orthogonal complement $U_T^\dagger:=N_1^\perp\cap U_T$ is a complementary $\Q$-Lie ideal:
\begin{equation}\label{eq:ut-split}
  U_T=N_1\oplus U_T^\dagger,\qquad [N_1,U_T^\dagger]=0,\qquad \pr_2|_{U_T^\dagger}:U_T^\dagger\xrightarrow{\;\sim\;}U_2.
\end{equation}
Set $\tilde\psi:=\pr_1\circ(\pr_2|_{U_T^\dagger})^{-1}:U_2\to\fg_\Q$, so $[\pr_1(N_1),\tilde\psi(U_2)]=0$, and write $(J_1',J_{x_0})=(J_{N_1,0},0)+(\tilde\psi_\R(J_{x_0}),J_{x_0})$. Because $N_1$ and $U_T^\dagger$ commute, the connected component $X_{U_T}^+$ of $D_{U_T}$ through $(J_1',J_{x_0})$ splits as the Hermitian symmetric product
\begin{equation}\label{eq:xut-prod}
  X_{U_T}^+=\bigl\{\bigl(h\cdot J_{N_1,0}+\tilde\psi_\R(g_2\cdot J_{x_0}),\,g_2\cdot J_{x_0}\bigr):h\in G_{N_1}^{\mathrm{der}}(\R)^+,\,g_2\in G_{U_2}^{\mathrm{der}}(\R)^+\bigr\}\cong X_{N_1}^+\times X_{U_2}^+.
\end{equation}
Since $S'\times S'_{\tilde x_0}$ is special and contains $W\times\{\tilde x_0\}$, minimality of $T$ forces $T\subseteq S'\times S'_{\tilde x_0}$, while $J_{x_0}\in(U_2)_\R$ yields $U(J_{x_0})\subseteq U_2$ and hence $\pr_2(T)=S'_{\tilde x_0}$, so $\dim_\C X_{U_2}^+=d_0$ and
\begin{equation}\label{eq:dimT-split}
  \dim T=\dim_\C X_{N_1}^++d_0.
\end{equation}
Every irreducible component of the fiber $T\cap(S'\times\{\tilde x_0\})$ arises from a $(\Gamma'\times\Gamma')$-translate of $X_{U_T}^+$ and has dimension $\dim_\C X_{N_1}^+=\dim T-d_0$; in particular, the component containing $W\times\{\tilde x_0\}$ has the form $Y\times\{\tilde x_0\}$ with $Y=\Gamma'\cdot(G_{N_1}^{\mathrm{der}}(\R)^+\cdot J_1')$ weakly special of dimension $\dim_\C X_{N_1}^+=\dim T-d_0$. Irreducibility of $W\times\{\tilde x_0\}$ forces $W\subseteq Y$, giving $\dim W\le\dim T-d_0$, with equality if and only if $W=Y$.

(3) Suppose first that $\tilde x=\Gamma'\cdot J_x\in W\cap\cH_{\mathrm{gen}}(\tilde x_0)$ (resp.\ $W\cap\cH_{\mathrm{cl}}(\tilde x_0)$) with $J_x=\psi_\R(J_{x_0})$ for $\psi\in\Hom_{\mathrm{Lie}/\Q}(U(J_{x_0}),\fg_\Q)$ (resp.\ $\psi\in\Aut_\Q(L)^+$). By~(2) with $J_1'=J_x$, $W=\Gamma'\cdot(G_{N_1}^{\mathrm{der}}(\R)^+\cdot J_x)$, where $G_{N_1}^{\mathrm{der}}\le\Aut(\fg_\Q)$ is the connected semisimple $\Q$-algebraic subgroup with Lie algebra $\ad_\fg([N_1,N_1])$. For every $q\in G_{N_1}^{\mathrm{der}}(\Q)\cap G_{N_1}^{\mathrm{der}}(\R)^+$, we have $q\in\Aut_\Q(L)^+$, so $q\circ\psi$ again lies in $\Hom_{\mathrm{Lie}/\Q}(U(J_{x_0}),\fg_\Q)$ (resp.\ $\Aut_\Q(L)^+$), giving $\Gamma'\cdot q(J_x)\in W\cap\cH_{\mathrm{gen}}(\tilde x_0)$ (resp.\ $W\cap\cH_{\mathrm{cl}}(\tilde x_0)$). Every connected semisimple $\Q$-group is unirational over $\Q$~\cite[Theorem~18.2(ii)]{Borel1991}, so $G_{N_1}^{\mathrm{der}}(\Q)$ is Euclidean-dense in $G_{N_1}^{\mathrm{der}}(\R)$~\cite[Theorem~7.7]{PlatonovRapinchuk1994}, and hence $G_{N_1}^{\mathrm{der}}(\Q)\cap G_{N_1}^{\mathrm{der}}(\R)^+$ is dense in $G_{N_1}^{\mathrm{der}}(\R)^+$. Thus $W\cap\cH(\tilde x_0)$ is Euclidean-dense, hence Zariski-dense, in $W$. For $\cH=\cH_{\mathrm{RY}}$ on an adjoint or center-preserving pure Shimura datum $(G,X_G)$, if $\tilde x=\Gamma'\cdot J_{\Phi(x_0)}\in W\cap\cH_{\mathrm{RY}}(\tilde x_0)$, let $\widetilde{G}_{N_1}\le G^{\mathrm{der}}\le G$ be the connected semisimple $\Q$-subgroup with Lie algebra $[N_1,N_1]$. Then $\Ad:\widetilde{G}_{N_1}\to G_{N_1}^{\mathrm{der}}$ is a central $\Q$-isogeny with $\Ad(\widetilde{G}_{N_1}(\R)^+)=G_{N_1}^{\mathrm{der}}(\R)^+$; by the same theorems~\cite{Borel1991,PlatonovRapinchuk1994}, $\widetilde{G}_{N_1}(\Q)\cap\widetilde{G}_{N_1}(\R)^+$ is Euclidean-dense in $\widetilde{G}_{N_1}(\R)^+$, so its adjoint image is dense in $G_{N_1}^{\mathrm{der}}(\R)^+$. For every $\tilde q\in\widetilde{G}_{N_1}(\Q)\cap\widetilde{G}_{N_1}(\R)^+\subseteq G(\Q)^+$, conjugation $\operatorname{Int}(\tilde q)\circ\Phi:(M_{x_0},X_{M_{x_0}})\to(G,X_G)$ is again a Shimura morphism preserving $X$ and the Lie-level center condition $d(\operatorname{Int}(\tilde q)\circ\Phi)(\fk_{x_0})\subseteq\Lie(Z(G))$ (since $\Ad(\tilde q)$ fixes $\Lie(Z(G))$), placing $\Gamma'\cdot(\Ad(\tilde q)\cdot J_x)=\Gamma'\cdot J_{(\operatorname{Int}(\tilde q)\circ\Phi)(x_0)}\in W\cap\cH_{\mathrm{RY}}(\tilde x_0)$; hence $W\cap\cH_{\mathrm{RY}}(\tilde x_0)$ is Euclidean-dense (and Zariski-dense) in $W$.

(4) Let $\cO_{d_0}^{\cH}(V',\tilde x_0)$ denote the set of $W\times\{\tilde x_0\}\in\Opt(V'\times\{\tilde x_0\})$ of defect $d_0$ such that $W$ meets $\cH(\tilde x_0)$, which is finite by Theorem~\ref{thm:zp}(1). For every $\tilde x\in V'\cap\cH(\tilde x_0)$, Part~(1) gives $\defect(\{(\tilde x,\tilde x_0)\})=d_0$; choosing an inclusion-maximal irreducible $W\subseteq V'$ containing $\tilde x$ of defect $d_0$, Part~(2) forces every $W'\supsetneq W$ in $V'$ to have defect $>d_0$, so $W\times\{\tilde x_0\}\in\cO_{d_0}^{\cH}(V',\tilde x_0)$. Conversely, Part~(3) gives $W=\overline{W\cap\cH(\tilde x_0)}^{\mathrm{Zar}}\subseteq\overline{V'\cap\cH(\tilde x_0)}^{\mathrm{Zar}}$ for every $W\times\{\tilde x_0\}\in\cO_{d_0}^{\cH}(V',\tilde x_0)$, establishing equality.
\end{proof}

\subsection{Field-of-definition and integer-size transfer on the horizontal slice}\label{subsec:fg-transfer}

\begin{lemma}[Exact field-of-definition and integer-size transfer for $(V,x_0)$]\label{lem:fg-transfer}
Let $\theta$ be a projective model of size $R$ over $\zeta$ for $(L,J_0,\Gamma')$, let $\pi^{-1}(V)\subseteq S'$ be cut out in $\theta$ over $K_V\subseteq\C$ in degree at most $\delta$, and let $\tilde x_0\in S'$ have normalized coordinates $c=(c_1,\dots,c_r)\in\cone_\theta(\{\tilde x_0\})$ with $c_{j_0}=1$.
\begin{enumerate}[leftmargin=2em]
  \item If $K\subseteq\C$ is any finitely generated subfield containing $K_V$ and $c_1,\dots,c_r$ with $\deg_{\mathrm{fg}}(K)\le D$, then $\pi^{-1}(V)\times\{\tilde x_0\}\subseteq S'\times S'$ is cut out in $\theta^{\boxtimes 2}$ over $K$ in degree at most $\max(\delta,1)$.
  \item If $\deg_{\mathrm{fg}}(K_V)\le D_V$ and $t_0$ is any transcendence basis of $K_V(c)/K_V$ with relative degree $D_{\mathrm{rel}}(t_0):=[K_V(c):K_V(t_0)]$, then $K:=K_V(c)$ satisfies $\deg_{\mathrm{fg}}(K)\le D_V D_{\mathrm{rel}}(t_0)$. In particular, $\deg_{\mathrm{fg}}(K)\le D_V D_0$ whenever either $\tilde x_0\in S'(\Qbar)$ with $[\Q(c):\Q]\le D_0$, or $\Q(c)$ and $K_V$ are algebraically disjoint over $\Q$ with $\deg_{\mathrm{fg}}(\Q(c))\le D_0$.
  \item If $\pi^{-1}(V)$ is cut out in $\theta$ over integers of size at most $b_V$ \textup{(}with algebraic generator $\eta_V$\textup{)} and $c_1,\dots,c_r\in\Q(\eta_0)$ satisfy $c_j=A_j(\eta_0)/B_j(\eta_0)$ with $A_j,B_j\in\Z[T]$ and minimal polynomial of $\eta_0$ all of size at most $b_0$, then $\pi^{-1}(V)\times\{\tilde x_0\}$ is cut out in $\theta^{\boxtimes 2}$ over integers of effectively computable primitive-element size at most $b=b_{\mathrm{pe}}(b_V,b_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On $\cone_{\theta^{\boxtimes 2}}(X\times X)$ with Segre coordinates $z_{i,j}=x_iy_j$: since $y=\lambda c$ ($c_{j_0}=1$) holds if and only if $y_j=c_j y_{j_0}$ for all $j$ (forcing $y_{j_0}\neq 0$ because $0\notin\cone_\theta(X)$), the degree-$1$ equations $z_{i,j}-c_j z_{i,j_0}=0$ ($1\le i,j\le r$) cut out $X\times(\Gamma'\cdot J_{x_0})$ over $K$. Replacing each defining polynomial $P$ of $\pi^{-1}(V)$ (degree $\le\delta$ over $K_V$) by its homogeneous components $P_m$ and setting $P_m(z_{1,j_0},\dots,z_{r,j_0})=0$ cuts out $\pi^{-1}(V)\times\{\tilde x_0\}$ over $K$ in degree at most $\max(\delta,1)$.

(2) Let $t_V$ be a transcendence basis of $K_V/\Q$ with $[K_V:\Q(t_V)]\le D_V$. Then $t_V\sqcup t_0$ is algebraically independent over $\Q$, and $[K:\Q(t_V,t_0)]=[K:K_V(t_0)][K_V(t_0):\Q(t_V,t_0)]\le D_{\mathrm{rel}}(t_0)D_V$. The algebraic and disjoint cases follow immediately by taking $t_0=\emptyset$ or a transcendence basis of $\Q(c)/\Q$ realizing $D_0$.

(3) By the effective primitive element theorem over $\Q$, there are at most $b_V^2\binom{b_0}{2}<b_V^2 b_0^2$ forbidden ratios $(\eta_V^{(i)}-\eta_V^{(j)})/(\eta_0^{(k)}-\eta_0^{(m)})$ among the Galois conjugates of $\eta_V$ and $\eta_0$, so some integer $0\le\ell\le b_V^2 b_0^2$ gives $\Q(\eta_V,\eta_0)=\Q(\eta)$ with $\eta:=\eta_V+\ell\eta_0$; its minimal polynomial (dividing $\operatorname{Res}_Y(P_V(T-\ell Y),P_0(Y))\in\Z[T]$, controlled by Mignotte's factor bound) and rational expressions for $\eta_V,\eta_0$ in $\eta$ via subresultant GCD and Cram\'er's rule have effectively computable size bounds $b_{\mathrm{pe}}(b_V,b_0)$. Clearing denominators in $B_j(\eta_0)z_{i,j}-A_j(\eta_0)z_{i,j_0}=0$ (note $B_j(\eta_0)\neq 0$, so $y_{j_0}=0\implies y=0$, impossible on the cone) and substituting $\eta_V(\eta),\eta_0(\eta)$ yields defining polynomials over $\Z[\eta]$ of size at most $b_{\mathrm{pe}}(b_V,b_0)$.
\end{proof}

\subsection{Effective Hecke-homomorphism reconstruction from complexity bounds}\label{subsec:hecke-recon}

Figure~\ref{fig:hecke-recon} maps the two-step Lie-algebraic reconstruction converting $\comp(T)\le\omega'$ on $S'\times S'$ into an effectively computable polynomial-in-$\omega'$ matrix-height bound for $\psi:U(J_{x_0}')\to\fg_\Q$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  >=Stealth,
  every node/.style={inner sep=3pt},
  panel/.style={draw=black!50, line width=0.6pt, rounded corners=2pt, fill=white},
  inblue/.style={draw=blue!55!black, fill=blue!6, rounded corners=2pt, line width=0.65pt, align=center},
  brvio/.style={draw=violet!60!black, fill=violet!6, rounded corners=2pt, line width=0.65pt, align=center},
  bramb/.style={draw=orange!65!black, fill=orange!7, rounded corners=2pt, line width=0.65pt, align=center},
  outgrn/.style={draw=green!42!black, fill=green!22!black!15, rounded corners=2pt, line width=0.8pt, align=center}
]

\draw[panel] (0.0, 0.0) rectangle (9.25, 9.25);
\node[font=\footnotesize\bfseries, text=black!85] at (4.625, 8.92) {(A) Effective Hecke reconstruction (Lem.~\ref{lem:hecke-recon})};

\node[inblue, minimum width=8.25cm] (top) at (4.625, 7.82) {
  \textbf{Input:} $T = \langle\{(\tilde{x},\tilde{x}_0)\}\rangle_{\mathrm{sp}}$,\; $\comp(T) \le \omega' = (\widetilde{C}_1 D)^\kappa$\\[1pt]
  Basis $B_U \subset \mathbb{Z}^{2n}$ ($\|a\|_\infty \le \omega'$) $\;\Longrightarrow\;$ $U = U^{\mathrm{ss}} \oplus \mathfrak{z}(U)$ (Prop.~\ref{prop:reductive})
};

\node[brvio, minimum width=3.95cm, inner sep=2.6pt, font=\fontsize{6.4}{7.7}\selectfont] (s1a) at (2.28, 5.75) {
  \textbf{Step 1: Semisimple $U^{\mathrm{ss}}$}\\[1pt]
  Compact $N_1^{\mathrm{ss}} \Rightarrow J_{N_1}^{\mathrm{ss}} = 0$\\
  Cram\'er on $U^{\mathrm{ss},\dagger}$ (Prop.~\ref{prop:cramer})\\
  $\Rightarrow \psi^{\mathrm{ss}} : U_2^{\mathrm{ss}} \to \mathfrak{g}_{\mathbb{Q}}$
};

\node[brvio, minimum width=3.95cm, inner sep=2.6pt, font=\fontsize{6.4}{7.7}\selectfont] (s1b) at (2.28, 3.45) {
  \textbf{Idempotent extraction}\\[1pt]
  Commutant center $Z(A_{\mathrm{end}})$\\
  minimal idempotents $\epsilon_a$\\
  $\Rightarrow U(J'_{x_0})^{\mathrm{ss}} = U_2^{\mathrm{nc}}$ ($\mathrm{poly}(\omega')$)
};

\node[bramb, minimum width=3.95cm, inner sep=2.6pt, font=\fontsize{6.4}{7.7}\selectfont] (s2a) at (6.97, 5.75) {
  \textbf{Step 2: Central $\mathfrak{z}(U)$}\\[1pt]
  Isotypic Schur $\gamma_{\iota,\beta} \in \frac{i}{\dim V_\iota}\mathbb{Z}$\\
  Cram\'er on joint eigenvalues $\alpha_j$\\
  $\Rightarrow h(\lambda_a), h(\mu_b) \le C_3\log(nsH_{\mathfrak{z}})$
};

\node[bramb, minimum width=3.95cm, inner sep=2.6pt, font=\fontsize{6.4}{7.7}\selectfont] (s2b) at (6.97, 3.45) {
  \textbf{Galois Cram\'er solver}\\[1pt]
  Nonzero minor $\Delta_\lambda \neq 0$\\
  $\psi_0(\tilde{e}_k) = \sum c_{b,k} f_b \in \mathfrak{z}_1$\\
  $\Rightarrow \psi^{\mathrm{cen}}$ height $\mathrm{poly}(\omega')$
};

\node[outgrn, minimum width=8.55cm] (bot) at (4.625, 1.15) {
  \textbf{Output (Theorem~\ref{thm:apz}(2b)):}\\[1pt]
  $\psi = \psi^{\mathrm{ss}} \oplus \psi^{\mathrm{cen}} \in \operatorname{Hom}_{\mathrm{Lie}/\mathbb{Q}}(U(J'_{x_0}), \mathfrak{g}_{\mathbb{Q}})$ with $\psi_{\mathbb{R}}(J'_{x_0}) = J'_x$\\[1pt]
  $\max_a \|u_a\|_\infty \le (C_1' D)^{\kappa_1}$,\qquad $\max_a H_{\mathbb{Q}}(\psi(u_a)) \le (C_1' D)^{\kappa_1}$
};

\draw[->, line width=0.9pt, violet!60!black, densely dashed] (top.south -| s1a.north) -- (s1a.north);
\draw[->, line width=0.9pt, violet!60!black, densely dashed] (s1a.south) -- (s1b.north);
\draw[->, line width=0.9pt, orange!65!black, dash dot] (top.south -| s2a.north) -- (s2a.north);
\draw[->, line width=0.9pt, orange!65!black, dash dot] (s2a.south) -- (s2b.north);
\draw[->, line width=0.95pt, green!40!black] (s1b.south) -- (bot.north -| s1b.south);
\draw[->, line width=0.95pt, green!40!black] (s2b.south) -- (bot.north -| s2b.south);

\draw[panel] (9.55, 0.0) rectangle (16.10, 9.25);
\node[font=\footnotesize\bfseries, text=black!85] at (12.825, 8.92) {(B) Scaling in $D$ (schematic)};

\def\ax{10.35}
\def\ay{3.95}
\def\aw{5.25}
\def\ah{4.45}

\fill[green!12] (\ax, \ay) rectangle ({\ax+\aw}, {\ay+\ah});
\fill[red!12] (\ax, {\ay+2.15}) -- ({\ax+\aw}, {\ay+3.72}) -- ({\ax+\aw}, {\ay+\ah}) -- (\ax, {\ay+\ah}) -- cycle;
\fill[pattern=north east lines, pattern color=red!45!black] (\ax, {\ay+2.15}) -- ({\ax+\aw}, {\ay+3.72}) -- ({\ax+\aw}, {\ay+\ah}) -- (\ax, {\ay+\ah}) -- cycle;

\draw[->, line width=0.7pt, black!80] (\ax, \ay) -- ({\ax+\aw+0.12}, \ay);
\draw[->, line width=0.7pt, black!80] (\ax, \ay) -- (\ax, {\ay+\ah+0.12});

\node[font=\scriptsize\bfseries, text=black!85] at ({\ax+0.5*\aw}, {\ay-0.34}) {Field-degree invariant $\log D$};
\node[font=\scriptsize\bfseries, text=black!85, rotate=90] at ({\ax-0.46}, {\ay+0.5*\ah}) {Bound (log scale)};

\draw[teal!60!black, line width=1.1pt, dash dot] ({\ax+0.12}, {\ay+1.70}) -- ({\ax+\aw-0.12}, {\ay+1.70});
\foreach \px in {0.85, 2.60, 4.35} {
  \node[diamond, draw=teal!60!black, fill=white, line width=0.75pt, inner sep=1.7pt] at ({\ax+\px}, {\ay+1.70}) {};
}

\draw[blue!65!black, line width=1.15pt] ({\ax+0.12}, {\ay+0.60}) -- ({\ax+\aw-0.12}, {\ay+1.22});
\foreach \px/\py in {0.85/0.69, 2.60/0.90, 4.35/1.11} {
  \fill[blue!65!black] ({\ax+\px}, {\ay+\py}) circle (2.2pt);
}

\draw[green!38!black, line width=1.25pt, densely dashed] (\ax, {\ay+2.15}) -- ({\ax+\aw}, {\ay+3.72});
\foreach \px/\py in {0.95/2.43, 2.65/2.94, 4.35/3.45} {
  \fill[green!38!black] ({\ax+\px-0.075}, {\ay+\py-0.075}) rectangle ({\ax+\px+0.075}, {\ay+\py+0.075});
}

\node[font=\scriptsize\bfseries, text=red!52!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.8pt, rounded corners=1pt] at ({\ax+2.62}, {\ay+3.95}) {Ruled out: $H_{\min}(x)>(C_1'D)^{\kappa_1}$};

\draw[draw=black!40, rounded corners=1.5pt, fill=black!2] (9.80, 1.85) rectangle (15.85, 3.22);
\node[anchor=west, font=\scriptsize, align=left] at (9.92, 2.535) {
  \tikz[x=1cm, y=1cm, baseline=-0.5ex]{\draw[green!38!black, line width=1.1pt, densely dashed] (0,0.06)--(0.45,0.06);\fill[sharp corners, green!38!black] (0.16,0) rectangle (0.29,0.13);}\; Height $(C_1'D)^{\kappa_1}$ (Thm.~\ref{thm:apz}(2b))\\[2pt]
  \tikz[x=1cm, y=1cm, baseline=-0.5ex]{\draw[teal!60!black, line width=1.0pt, dash dot] (0,0.06)--(0.45,0.06);\node[diamond, draw=teal!60!black, fill=white, line width=0.65pt, inner sep=1.2pt] at (0.225,0.06) {};}\; Uniform $\operatorname{ack}(22,\cdot)$ (const.\ in $D$)\\[2pt]
  \tikz[x=1cm, y=1cm, baseline=-0.5ex]{\draw[blue!65!black, line width=1.1pt] (0,0.06)--(0.45,0.06);\fill[blue!65!black] (0.225,0.06) circle (1.8pt);}\; Count $\widetilde{C}_1(e)\,D^{1/e}$ (Thm.~\ref{thm:apz}(2a))
};

\node[outgrn, minimum width=6.05cm, font=\scriptsize] at (12.825, 0.90) {
  \textbf{Over $\overline{\mathbb{Q}}$ (Thm.~\ref{thm:apz-qbar}):} $P(y_i/y_j) = 0$ with\\[1pt]
  integer size $\le c_1(b, R_2) = A^{\circ 12}(b + R_2)$
};

\end{tikzpicture}
\caption{Effective Hecke-homomorphism reconstruction and quantitative hierarchy (based on Theorem~\ref{thm:zp}). \emph{Panel~(A):} Starting from $\comp(T)\le\omega'$ on $T = \langle\{(\tilde{x},\tilde{x}_0)\}\rangle_{\mathrm{sp}}$, Lemma~\ref{lem:hecke-recon} decomposes $U = U^{\mathrm{ss}} \oplus \mathfrak{z}(U)$ and reconstructs $\psi = \psi^{\mathrm{ss}} \oplus \psi^{\mathrm{cen}}$ with polynomial-in-$\omega'$ height via commutant idempotents (Step~1, violet dashed) and Schur-trace / Galois Cram\'er bounds (Step~2, orange dash-dot). \emph{Panel~(B):} Schematic log-scale comparison of the three growth regimes in $D$ (Theorem~\ref{thm:apz}) and the explicit $\overline{\mathbb{Q}}$ height bound (Theorem~\ref{thm:apz-qbar}); the red hatched region $H_{\min}(x)>(C_1'D)^{\kappa_1}$ is ruled out for the minimal realizing height~\eqref{eq:hmin-def} of isolated points.}
\label{fig:hecke-recon}
\end{figure}

\begin{lemma}[Effective Hecke-homomorphism reconstruction]\label{lem:hecke-recon}
Based on Theorem~\ref{thm:zp}(1), let $\tilde x=\Gamma'\cdot J_x\in V'\cap\cH_{\mathrm{gen}}(\tilde x_0)$ be such that $\{(\tilde x,\tilde x_0)\}$ is a $0$-dimensional optimal subvariety of $V'\times\{\tilde x_0\}$ of defect $d_0$, let $T:=\langle\{(\tilde x,\tilde x_0)\}\rangle_{\mathrm{sp}}\subseteq S'\times S'$, and suppose $\comp(T)\le\omega'$ with $\omega'\ge 1$. Then there exist lifts $J_x'\in\Gamma'\cdot J_x$, $J_{x_0}'\in\Gamma'\cdot J_{x_0}$, an integer $\Q$-basis $\{u_1,\dots,u_q\}\subset\Z^n$ of $U(J_{x_0}')\le\fg_\Q$, and a $\Q$-Lie algebra homomorphism $\psi\in\Hom_{\mathrm{Lie}/\Q}(U(J_{x_0}'),\fg_\Q)$ such that
\begin{equation}\label{eq:recon-bound}
  \psi_\R(J_{x_0}')=J_x',\qquad
  \max_{1\le a\le q}\|u_a\|_\infty\le H_1(n,s,\omega'),\qquad
  \max_{1\le a\le q}H_\Q\bigl(\psi(u_a)\bigr)\le H_2(n,s,\omega'),
\end{equation}
where $H_1,H_2\le(C_0(n,s)\omega')^{E_0(n)}$ for effectively computable constants $C_0(n,s),E_0(n)$ depending only on $n$ and $s$, with $C_0(n,s)$ nondecreasing in $s$ \textup{(}if $U(J_{x_0}')=0$, then $q=0$ and $\psi=0$ satisfies~\eqref{eq:recon-bound} vacuously\textup{)}.
\end{lemma}

\begin{proof}
By definition of $\comp(T)\le\omega'$, there exists $A\subseteq\Z^{2n}$ with $\|a\|_\infty\le\omega'$ for all $a\in A$ such that $U:=\spn_\Q(A)\le\fg_\Q\oplus\fg_\Q$ is a $\Q$-Lie subalgebra with $T=(\Gamma'\times\Gamma')\cdot D_U$. Pick lifts $J_x'\in\Gamma'\cdot J_x$ and $J_{x_0}'\in\Gamma'\cdot J_{x_0}$ with $(J_x',J_{x_0}')\in D_U$, and extract a $\Q$-basis $B_U\subseteq A$ of $U$ ($|B_U|\le 2n$, entries $\le\omega'$).

By Proposition~\ref{prop:reductive}, $U$ is reductive with nondegenerate Killing restriction $\kappa_{L^{\oplus 2}}|_U$, so it decomposes orthogonally into its semisimple derived ideal and its center:
\begin{equation}\label{eq:u-red-split}
  U=U^{\mathrm{ss}}\oplus\fz(U),\qquad U^{\mathrm{ss}}:=[U,U],\qquad \fz(U):=\{u\in U:[u,U]=0\}.
\end{equation}
Every bracket $[a,b]$ ($a,b\in B_U$) lies in $\Z^{2n}$ with entries at most $4n^2s(\omega')^2$; selecting a maximal linearly independent subset gives an integer basis $B_{\mathrm{ss}}$ of $U^{\mathrm{ss}}$ of height $\le 4n^2s(\omega')^2$. Solving $[u,a]=0$ ($a\in B_U$) by Cram\'er's rule gives an integer basis $B_{\fz}$ of $\fz(U)$ of height $\le(C_1(n,s)\omega')^{E_1(n)}$. Write $(J_x',J_{x_0}')=(J_x'^{\mathrm{ss}},J_{x_0}'^{\mathrm{ss}})+(J_x'^{\mathrm{cen}},J_{x_0}'^{\mathrm{cen}})$ according to~\eqref{eq:u-red-split}.

\medskip
\noindent\emph{Step 1: Semisimple part $U^{\mathrm{ss}}$.}
Let $N_1^{\mathrm{ss}}:=\ker(\pr_2|_{U^{\mathrm{ss}}})=U^{\mathrm{ss}}\cap(\fg_\Q\oplus 0)$ and $U^{\mathrm{ss},\dagger}:=(N_1^{\mathrm{ss}})^\perp\cap U^{\mathrm{ss}}$, so $U^{\mathrm{ss}}=N_1^{\mathrm{ss}}\oplus U^{\mathrm{ss},\dagger}$. Because $\dim\{(\tilde x,\tilde x_0)\}=0$ and $\defect(\{(\tilde x,\tilde x_0)\})=d_0$, equation~\eqref{eq:dimT-split} gives $\dim_\C X_{N_1}^+=0$, forcing $N_1^{\mathrm{ss}}$ to be compact ($-\kappa_L|_{N_{1,\R}^{\mathrm{ss}}}\succ 0$). We claim that the $N_1^{\mathrm{ss}}$-component $J_{N_1}^{\mathrm{ss}}$ of $J_x'^{\mathrm{ss}}$ vanishes: if $v\in N_{1,\R}^{\mathrm{ss}}$ lay in the $(-1)$-eigenspace of $\ad(J_x')^2$, then $(1+2\ad(J_x')^2)v=-v$, contradicting positive definiteness~\eqref{eq:period-domain} via $0<-\kappa_L(v,(1+2\ad(J_x')^2)v)=\kappa_L(v,v)\le 0$. Thus $\ad(J_x')|_{N_{1,\R}^{\mathrm{ss}}}=0$; since $N_1^{\mathrm{ss}}$ is centerless and commutes with $U^{\mathrm{ss},\dagger}$, $J_{N_1}^{\mathrm{ss}}=0$.

Hence $(J_x'^{\mathrm{ss}},J_{x_0}'^{\mathrm{ss}})\in(U^{\mathrm{ss},\dagger})_\R$, and $\pr_2:U^{\mathrm{ss},\dagger}\xrightarrow{\sim}U_2^{\mathrm{ss}}:=\pr_2(U^{\mathrm{ss}})$ is a $\Q$-Lie isomorphism. Setting $\psi^{\mathrm{ss}}:=\pr_1\circ(\pr_2|_{U^{\mathrm{ss},\dagger}})^{-1}:U_2^{\mathrm{ss}}\to\fg_\Q$ gives $\psi^{\mathrm{ss}}_\R(J_{x_0}'^{\mathrm{ss}})=J_x'^{\mathrm{ss}}$. Cram\'er's rule on $B_{\mathrm{ss}}$ and $\kappa_{L^{\oplus 2}}$ (entries $\le n^2s^2$) yields an integer basis $B_{U_2^{\mathrm{ss}}}$ of $U_2^{\mathrm{ss}}$ of height $\le(C_2(n,s)\omega')^{E_2(n)}$ on which $\psi^{\mathrm{ss}}$ has rational matrix height $\le(C_2(n,s)\omega')^{E_2(n)}$.

Decompose $U_2^{\mathrm{ss}}=\bigoplus_{a=1}^{m_2}\fh_a$ into simple $\Q$-ideals. On every compact $\fh_a$, the identical positive-definiteness sign argument forces the $\fh_a$-component of $J_{x_0}'^{\mathrm{ss}}$ to vanish. Setting $U_2^{\mathrm{nc}}:=\bigoplus_{a\text{ nc}}\fh_a$ and $\fm_a:=\pr_{\fh_a}(U(J_{x_0}'))\le\fh_a$, the dimension equality $\pr_2(T)=S'_{\tilde x_0}$ gives
\[
  \sum_{a\text{ nc}}\dim_\C X_{\fh_a}^+=\dim_\C X_{U_2}^+=d_0=\dim_\C X_{U(J_{x_0}')}^+\le\sum_{a\text{ nc}}\dim_\C X_{\fm_a}^+\le\sum_{a\text{ nc}}\dim_\C X_{\fh_a}^+.
\]
Thus $\dim_\C X_{\fm_a}^+=\dim_\C X_{\fh_a}^+$ for every noncompact $\fh_a$, so $(\fm_a)_\R$ contains all noncompact simple real factors of $(\fh_a)_\R$. By $\Q$-simplicity of $\fh_a$, $\Gal(\Qbar/\Q)$ acts transitively on the simple factors of $(\fh_a)_{\Qbar}$, forcing $\fm_a=\fh_a$; furthermore no diagonal gluing across distinct noncompact ideals can occur without strictly reducing $\dim_\C X_{U(J_{x_0}')}^+$. Hence $U(J_{x_0}')^{\mathrm{ss}}=U_2^{\mathrm{nc}}$, and $\fz(U(J_{x_0}'))$ projects trivially into $U_2^{\mathrm{ss}}$, so $\fz(U(J_{x_0}'))\subseteq\fz_2:=\pr_2(\fz(U))$.

To bound an integer basis of $U_2^{\mathrm{nc}}$, let $A_{\mathrm{end}}:=\{X\in\End_\Q(U_2^{\mathrm{ss}}):[X,\ad(b)]=0\;\forall b\in B_{U_2^{\mathrm{ss}}}\}$ be the commutant algebra of $U_2^{\mathrm{ss}}$. Cram\'er's rule gives integer bases of $A_{\mathrm{end}}$ and of its center $Z(A_{\mathrm{end}})\cong\prod_{a=1}^{m_2}F_a$ (a commutative \'etale $\Q$-algebra of dimension $p\le n$) consisting of integer matrices $T_1,\dots,T_p$ of height $\le(C_2'(n,s)\omega')^{E_2'(n)}$. Its $p$ distinct characters $\chi_1,\dots,\chi_p:Z(A_{\mathrm{end}})\to\Qbar$ form an invertible $p\times p$ matrix $(\chi_\ell(T_j))$ whose entries are algebraic integers of degree $\le n$ and logarithmic Weil height $\le\log(n\|T_j\|_\infty)$. The minimal central idempotents $\epsilon_a=\sum_{j=1}^p\rho_{a,j}T_j$ projecting onto $\fh_a$ are uniquely determined by $\sum_j\rho_{a,j}\chi_\ell(T_j)\in\{0,1\}$; Cram\'er's rule and Weil-height subadditivity give rational height $\le(C_2''(n,s)\omega')^{E_2''(n)}$ for every $\epsilon_a$, hence a polynomially bounded integer basis of $U(J_{x_0}')^{\mathrm{ss}}=\sum_{a\text{ nc}}\epsilon_a(U_2^{\mathrm{ss}})$ on which $\psi^{\mathrm{ss}}$ has polynomially bounded rational matrix height.

\medskip
\noindent\emph{Step 2: Central and CM-torus part $\fz(U)$.}
Let $\fz_1:=\pr_1(\fz(U))$ and $\fz_2:=\pr_2(\fz(U))$, and extract from $B_{\fz}$ integer $\Q$-bases $\{f_1,\dots,f_{r_1}\}$ of $\fz_1$ and $\{e_1,\dots,e_{t_2}\}$ of $\fz_2$ of height $\le H_{\fz}:=(C_1(n,s)\omega')^{E_1(n)}$. Write
\begin{equation}\label{eq:cen-exp}
  J_{x_0}'^{\mathrm{cen}}=\sum_{a=1}^{t_2}\lambda_a e_a\in(\fz_2)_\R,\qquad
  J_x'^{\mathrm{cen}}=\sum_{b=1}^{r_1}\mu_b f_b\in(\fz_1)_\R\qquad (\lambda_a,\mu_b\in\R).
\end{equation}
The commuting integer matrices $\ad_L(e_1),\dots,\ad_L(e_{t_2})\in M_n(\Z)$ (entries $\le nsH_{\fz}$) are simultaneously diagonalizable over $\Qbar$ with joint eigenvalues $\alpha_1,\dots,\alpha_n:\fz_2\to\Qbar$, which are algebraic integers of degree $\le n$ and logarithmic Weil height $\le\log(n^2sH_{\fz})$.

Decompose $\fg_\C=\bigoplus_\iota(V_\iota\otimes M_\iota)$ into isotypic components for $(U_2^{\mathrm{ss}})_\C$, where the $V_\iota$ are pairwise non-isomorphic irreducible $(U_2^{\mathrm{ss}})_\C$-modules ($\dim V_\iota\le n$) and $M_\iota=\Hom_{(U_2^{\mathrm{ss}})_\C}(V_\iota,\fg_\C)$. Since $\ad_L(J_{x_0}'^{\mathrm{cen}})$ commutes with $(U_2^{\mathrm{ss}})_\C$ and is skew-adjoint for the Hermitian extension of $B_{\theta_{J_{x_0}'}}$, it acts on $V_\iota\otimes M_\iota$ as $\id_{V_\iota}\otimes A_\iota$ for a diagonalizable operator $A_\iota\in\End(M_\iota)$. Choosing an eigenbasis $\{v_{\iota,\beta}\}$ of $A_\iota$ on $M_\iota$ and setting $W_{\iota,\beta}:=V_\iota\otimes\C v_{\iota,\beta}$ yields a decomposition $\fg_\C=\bigoplus_{\iota,\beta}W_{\iota,\beta}$ into irreducible $(U_2^{\mathrm{ss}})_\C$-modules on each piece of which $\ad_L(J_{x_0}'^{\mathrm{cen}})|_{W_{\iota,\beta}}=\gamma_{\iota,\beta}\id_{W_{\iota,\beta}}$, while $\ad_L(J_{x_0}'^{\mathrm{ss}})|_{W_{\iota,\beta}}$ is traceless; taking traces of $\ad_L(J_{x_0}')$ on $W_{\iota,\beta}$ yields
\[
  \gamma_{\iota,\beta}=\frac{1}{\dim V_\iota}\Tr\bigl(\ad_L(J_{x_0}')|_{W_{\iota,\beta}}\bigr)=\frac{i(a_{\iota,\beta}^+-a_{\iota,\beta}^-)}{\dim V_\iota}\in\frac{i}{\dim V_\iota}\Z\cap i[-1,1],
\]
where $a_{\iota,\beta}^++a_{\iota,\beta}^-\le\dim V_\iota\le n$. Thus every eigenvalue $\sum_{a=1}^{t_2}\lambda_a\alpha_j(e_a)$ has the form $ik_j/d_j$ with $1\le d_j\le n$, $|k_j|\le n$ (Weil height $\le\log n$). Since $\ker\ad_L=0$, the $n\times t_2$ matrix $(\alpha_j(e_a))$ has full column rank $t_2$. Cram\'er's rule on a nonsingular $t_2\times t_2$ subsystem shows every $\lambda_a$ lies in $F_2(i)$ (where $F_2$ is the splitting field of the characteristic polynomials of $\ad_L(e_a)$, $[F_2(i):\Q]\le 2(n!)^n$) with logarithmic Weil height
\begin{equation}\label{eq:lambda-ht}
  h(\lambda_a)\le C_3(n)\log(nsH_{\fz}),
\end{equation}
and identically every $\mu_b$ lies in a number field $F_1(i)$ of degree $\le 2(n!)^n$ with $h(\mu_b)\le C_3(n)\log(nsH_{\fz})$.

Choose a maximal $\Q$-linearly independent subset $\{\lambda_{a_1},\dots,\lambda_{a_t}\}\subseteq\{\lambda_1,\dots,\lambda_{t_2}\}$ and write $\lambda_a=\sum_{k=1}^t q_{a,k}\lambda_{a_k}$ ($q_{a,k}\in\Q$) for $a\notin\{a_1,\dots,a_t\}$. Let $K_\lambda:=\Q(\lambda_{a_1},\dots,\lambda_{a_t})$. Because $\lambda_{a_1},\dots,\lambda_{a_t}$ are $\Q$-linearly independent, there exist $t$ embeddings $\sigma_1,\dots,\sigma_t:K_\lambda\hookrightarrow\C$ with $\Delta_\lambda:=\det(\sigma_\ell(\lambda_{a_k}))_{1\le\ell,k\le t}\neq 0$ (otherwise the kernel of $(\sigma(\lambda_{a_k}))_{\sigma,k}$ would be Galois-invariant, hence defined over $\Q$). Solving $\sum_{k=1}^t q_{a,k}\sigma_\ell(\lambda_{a_k})=\sigma_\ell(\lambda_a)$ by Cram\'er's rule gives $q_{a,k}=\Delta_{a,k}/\Delta_\lambda\in\Q$ with $\log H_\Q(q_{a,k})\le h(\Delta_{a,k})+h(\Delta_\lambda)\le C_4(n)\log(nsH_{\fz})$. Substituting into~\eqref{eq:cen-exp} gives
\[
  J_{x_0}'^{\mathrm{cen}}=\sum_{k=1}^t\lambda_{a_k}\tilde e_k,\qquad \tilde e_k:=e_{a_k}+\sum_{a\notin\{a_1,\dots,a_t\}}q_{a,k}e_a\in\fz_2,
\]
where $\{\tilde e_1,\dots,\tilde e_t\}$ is a $\Q$-basis of $\fz(U(J_{x_0}'))$ (since $J_{x_0}'^{\mathrm{cen}}\in\spn_\Q(\tilde e_k)_\R$, minimality of $U(J_{x_0}')$ gives $\fz(U(J_{x_0}'))\subseteq\spn_\Q(\tilde e_k)$, while strict inclusion would force a nontrivial $\Q$-linear relation among $\{\lambda_{a_k}\}$ via any nonzero linear functional on $\spn_\Q(\tilde e_k)$ vanishing on $\fz(U(J_{x_0}'))$, contradiction) whose cleared integer multiples $u_k^{\mathrm{cen}}:=D_k\tilde e_k\in\Z^n$ have height bounded polynomially in $\omega'$.

Finally, since $\tilde x\in\cH_{\mathrm{gen}}(\tilde x_0)$, some $\psi_0\in\Hom_{\mathrm{Lie}/\Q}(U(J_{x_0}'),\fg_\Q)$ satisfies $\psi_{0,\R}(J_{x_0}')=J_x'$. We verify that $U(J_x')^{\mathrm{ss}}=\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})$ and $\psi_{0,\R}(J_{x_0}'^{\mathrm{cen}})=J_x'^{\mathrm{cen}}\in(\fz_1)_\R$:
\begin{enumerate}[leftmargin=2em]
  \item Minimality of $U(J_{x_0}')$ and $U(J_x')$ forces $\psi_0(U(J_{x_0}'))=U(J_x')$, hence $\psi_0(U_2^{\mathrm{nc}})=U(J_x')^{\mathrm{ss}}$ and $\psi_0(\fz(U(J_{x_0}')))=\fz(U(J_x'))$.
  \item By Step~1, $J_x'=\psi^{\mathrm{ss}}_\R(J_{x_0}'^{\mathrm{ss}})+J_x'^{\mathrm{cen}}\in(\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})\oplus\fz_1)_\R$, so minimality gives $U(J_x')\subseteq\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})\oplus\fz_1$ and taking derived ideals gives $U(J_x')^{\mathrm{ss}}\subseteq\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})$.
  \item Let $\fm:=\pr_{\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})}(U(J_x'))\le\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})$, and let $W_0:=(\psi^{\mathrm{ss}}|_{U_2^{\mathrm{nc}}})^{-1}(\fm)\le U_2^{\mathrm{nc}}$ be its preimage under the surjective $\Q$-Lie homomorphism $\psi^{\mathrm{ss}}|_{U_2^{\mathrm{nc}}}:U_2^{\mathrm{nc}}\twoheadrightarrow\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})$. Because $J_x'=J_x'^{\mathrm{ss}}+J_x'^{\mathrm{cen}}\in U(J_x')_\R\subseteq\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})_\R\oplus(\fz_1)_\R$ with $J_x'^{\mathrm{ss}}=\psi^{\mathrm{ss}}_\R(J_{x_0}'^{\mathrm{ss}})\in\fm_\R$, we have $J_{x_0}'^{\mathrm{ss}}\in(W_0)_\R$, so $W_0\oplus\fz(U(J_{x_0}'))\le U(J_{x_0}')$ contains $J_{x_0}'$ in its real span. By minimality of $U(J_{x_0}')$, $W_0=U_2^{\mathrm{nc}}$, and surjectivity yields $\fm=\psi^{\mathrm{ss}}(W_0)=\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})$.
  \item Since $\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})$ is semisimple (hence centerless), $\pr_{\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})}(\fz(U(J_x')))\subseteq\fz(\fm)=0$, forcing $\fz(U(J_x'))\subseteq\fz_1$; taking derived subalgebras gives $\pr_{\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})}(U(J_x')^{\mathrm{ss}})=[\fm,\fm]=\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})$, which combined with $U(J_x')^{\mathrm{ss}}\subseteq\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})$ from~(2) forces $U(J_x')^{\mathrm{ss}}=\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})$.
  \item Uniqueness of the direct-sum decomposition of $J_x'$ in $\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})_\R\oplus(\fz_1)_\R$ yields $\psi_{0,\R}(J_{x_0}'^{\mathrm{ss}})=\psi^{\mathrm{ss}}_\R(J_{x_0}'^{\mathrm{ss}})$ and $\psi_{0,\R}(J_{x_0}'^{\mathrm{cen}})=J_x'^{\mathrm{cen}}\in(\fz_1)_\R$, with $\psi_0(\tilde e_k)\in\fz_1$ for every $k$.
\end{enumerate}
Writing $\psi_0(\tilde e_k)=\sum_{b=1}^{r_1}c_{b,k}f_b$ ($c_{b,k}\in\Q$) gives $\sum_{k=1}^t c_{b,k}\lambda_{a_k}=\mu_b$ for all $b$, so every $\mu_b\in K_\lambda$, and applying $\sigma_1,\dots,\sigma_t$ with Cram\'er's rule yields $c_{b,k}=\widetilde{\Delta}_{b,k}/\Delta_\lambda$ with $\log H_\Q(c_{b,k})\le C_5(n)\log(nsH_{\fz})$, hence $H_\Q(c_{b,k})\le(C_6(n,s)\omega')^{E_6(n)}$. Because $[\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}}),\fz_1]=0$, combining the Step~1 integer basis of $U(J_{x_0}')^{\mathrm{ss}}$ with $\{u_1^{\mathrm{cen}},\dots,u_t^{\mathrm{cen}}\}$ gives an integer $\Q$-basis $\{u_1,\dots,u_q\}\subset\Z^n$ of $U(J_{x_0}')$, and the direct sum $\psi:=\psi^{\mathrm{ss}}|_{U(J_{x_0}')^{\mathrm{ss}}}\oplus\psi_0|_{\fz(U(J_{x_0}'))}\in\Hom_{\mathrm{Lie}/\Q}(U(J_{x_0}'),\fg_\Q)$ satisfies~\eqref{eq:recon-bound}.
\end{proof}

\section{Proofs of the Main Theorems}\label{sec:proofs}

We now combine Propositions~\ref{prop:reductive}--\ref{prop:fg-degree} and Lemmas~\ref{lem:segre}--\ref{lem:hecke-recon} with Theorem~\ref{thm:zp} to prove Theorems~\ref{thm:apz}--\ref{thm:apz-qbar} and Corollary~\ref{cor:cm}.

\begin{proof}[Proof of Theorem~\ref{thm:apz}]
Let $\pi:S'=\Gamma'\backslash X\to S=\Gamma\backslash X$ be the finite Galois cover, set $V':=\pi^{-1}(V)\subseteq S'$, and choose a lift $\tilde x_0=\Gamma'\cdot J_{x_0}\in S'$ of $x_0=\Gamma\cdot J_{x_0}\in S$. By Definition~\ref{def:hecke-orbits} and Remark~\ref{rem:ry-orbits}, since $V'=\pi^{-1}(V)$ is $\Gamma$-saturated, every $x\in V\cap\cH(x_0)$ lifts to $\tilde x\in V'\cap\cH(\tilde x_0)$, so
\begin{equation}\label{eq:lift-hecke}
  \pi\bigl(V'\cap\cH(\tilde x_0)\bigr)=V\cap\cH(x_0),\qquad
  \pi\!\left(\overline{V'\cap\cH(\tilde x_0)}^{\mathrm{Zar}}\right)=\overline{V\cap\cH(x_0)}^{\mathrm{Zar}}
\end{equation}
for $\cH\in\{\cH_{\mathrm{gen}},\cH_{\mathrm{cl}}\}$ (and $\cH=\cH_{\mathrm{RY}}$ on any adjoint or center-preserving pure Shimura datum). Being finite, $\pi$ maps weakly special subvarieties of $S'$ onto weakly special subvarieties of $S$ and cannot increase the number of irreducible components:
\[
  \#\Irr\!\left(\overline{V\cap\cH(x_0)}^{\mathrm{Zar}}\right)\le\#\Irr\!\left(\overline{V'\cap\cH(\tilde x_0)}^{\mathrm{Zar}}\right).
\]

\emph{Part~(1).} By Lemma~\ref{lem:defect}(4), $\overline{V'\cap\cH(\tilde x_0)}^{\mathrm{Zar}}$ is the finite union of the weakly special subvarieties $W$ with $W\times\{\tilde x_0\}\in\cO_{d_0}^{\cH}(V',\tilde x_0)\subseteq\Opt(V'\times\{\tilde x_0\})$. Suppose $V$ is cut out in weight at most $\delta$ on $(L,J_0,\Gamma)$ by a family $\cT$ of forms. If $\delta=0$, every $f\in\cT$ is a bounded $\Gamma$-invariant holomorphic function on $X$, hence extends across the boundary of the compact normal Baily--Borel compactification $\overline{S}$ by Riemann's extension theorem and is constant by the maximum modulus principle; thus $V$ is $\emptyset$ or $S$ and~\eqref{eq:apz-uniform} is trivial. Assume $\delta\ge 1$, and let $\theta$ be a projective model of weight $k\le R$ for $(L,J_0,\Gamma')$ with normalized coordinates $c=\theta(B_0)$ ($c_{j_0}=1$) at a frame $B_0$ of $J_{x_0}$. On $(L^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma')$:
\begin{itemize}[leftmargin=1.6em]
  \item for all $1\le i,j\le r$, the linear combinations $c_{j_0}\theta^{\boxtimes 2}_{(i,j)}-c_j\theta^{\boxtimes 2}_{(i,j_0)}$ lie in $\cA_k(L^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma')$ ($k\le R\le R\delta$) and cut out $X\times(\Gamma'\cdot J_{x_0})$;
  \item for each $f\in\cT$ of weight $k_f\in\{1,\dots,\delta\}$, the product form $(f^k\otimes\theta_{j_0}^{k_f})(\diag(B_1,B_2)g):=f(B_1)^k\theta_{j_0}(B_2)^{k_f}(\det g)^{-kk_f}$ lies in $\cA_{kk_f}(L^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma')$ ($kk_f\le R\delta$) and vanishes at $(J_1,J_{x_0})$ if and only if $f(B_1)=0$ (as $\theta_{j_0}(B_0)=1$).
\end{itemize}
Hence $V'\times\{\tilde x_0\}$ is cut out in weight at most $R\delta$ on $(L^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma')$. Applying Theorem~\ref{thm:zp}(2) with Lemma~\ref{lem:segre}(1) yields
\[
  \#\cO_{d_0}^{\cH}(V',\tilde x_0)\le\bigl|\Opt(V'\times\{\tilde x_0\})\bigr|\le\ack(22,R\delta+s_2'+1),
\]
proving~\eqref{eq:apz-uniform}.

\emph{Part~(2).} By Lemma~\ref{lem:segre}(2), $\theta^{\boxtimes 2}$ is a projective model of size $R_2$ over $\zeta$ for $(L^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma')$. Applying Theorem~\ref{thm:zp}(4) at level $M=3$ and size $R_2$ yields $\xi\in\Qbar$ of integer size at most $A(R_2)$ together with the model bound~\eqref{eq:zp-model-count}--\eqref{eq:zp-model-comp} for $\theta^{\boxtimes 2}$ over any subfield containing $\xi$, with $\kappa=A(A(R_2))$. By Proposition~\ref{prop:fg-degree}(1), adjoining $\xi$ to $K$ yields $\deg_{\mathrm{fg}}(K(\xi))\le\deg(\xi)\,D\le A(R_2)D$, so
\[
  T_{2n}\bigl(\kappa,\max(\delta,1),e\bigr)\cdot\bigl(\deg(\xi)D\bigr)^{1/e}\le\widetilde{C}_1(n,R_2,\delta,e)\,D^{1/e}
\]
and $(T_{2n}(\kappa,\max(\delta,1),1)\deg(\xi)D)^\kappa\le(\widetilde{C}_1(n,R_2,\delta,1)D)^\kappa=:\omega'$.

By Lemma~\ref{lem:fg-transfer}(1), $V'\times\{\tilde x_0\}$ is cut out in $\theta^{\boxtimes 2}$ over $K(\xi)$ in degree at most $\max(\delta,1)$. Applying~\eqref{eq:zp-model-count}--\eqref{eq:zp-model-comp} to $V'\times\{\tilde x_0\}$ yields:
\begin{itemize}[leftmargin=1.6em]
  \item $\#\cO_{d_0}^{\cH}(V',\tilde x_0)\le\widetilde{C}_1(n,R_2,\delta,e)\,D^{1/e}$, proving~\eqref{eq:apz-subpoly};
  \item each $W\times\{\tilde x_0\}\in\cO_{d_0}^{\cH}(V',\tilde x_0)$ is an irreducible component of a closed $Z\subseteq S'\times S'$ cut out in $\theta^{\boxtimes 2}$ over $K(\xi)$ in degree at most $\widetilde{C}_1(n,R_2,\delta,e)\,D^{1/e}$; specializing the second Segre factor to the $K$-coordinates $c$ of $\tilde x_0$ produces $Z'\subseteq S'$ cut out in $\theta$ over $K(\xi)$ in the same degree having $W$ as an irreducible component, proving~(2a);
  \item for any isolated point $x\in V\cap\cH(x_0)$ lifting to $\tilde x\in V'\cap\cH(\tilde x_0)$, $\{(\tilde x,\tilde x_0)\}$ is a $0$-dimensional optimal subvariety of $V'\times\{\tilde x_0\}$ of defect $d_0$: indeed, if $\{(\tilde x,\tilde x_0)\}$ were strictly contained in a larger $W\times\{\tilde x_0\}\in\cO_{d_0}^{\cH}(V',\tilde x_0)$, then by Lemma~\ref{lem:defect}(3) $W\cap\cH(\tilde x_0)$ would be Zariski-dense in $W$, making $\pi(W)$ a positive-dimensional irreducible subset of $\overline{V\cap\cH(x_0)}^{\mathrm{Zar}}$ containing $x$, contradicting isolation of $x$. Thus~\eqref{eq:zp-model-comp} gives $\comp(T)\le\omega'$ for $T=\langle\{(\tilde x,\tilde x_0)\}\rangle_{\mathrm{sp}}$, and Lemma~\ref{lem:hecke-recon} yields~\eqref{eq:apz-hecke-ht}. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:apz-qbar}]
By Lemma~\ref{lem:fg-transfer}(3), $V'\times\{\tilde x_0\}$ is cut out in $\theta^{\boxtimes 2}$ over integers of size at most $b=b_{\mathrm{pe}}(b_V,b_0)$. Applying the optimal heights clause of Theorem~\ref{thm:zp}(4) to $(L^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma',\theta^{\boxtimes 2})$ at level $M=3$ and size $R_2$ gives, for $\cH\in\{\cH_{\mathrm{gen}},\cH_{\mathrm{cl}}\}$ (and $\cH=\cH_{\mathrm{RY}}$ as in Remark~\ref{rem:ry-orbits}):
\begin{enumerate}[leftmargin=2em]
  \item Every $W\times\{\tilde x_0\}\in\cO_{d_0}^{\cH}(V',\tilde x_0)$ is cut out in $\theta^{\boxtimes 2}$ over integers of size at most $c_1(b,R_2)=A^{\circ 12}(b+R_2)$; substituting $z_{i,j}=x_i c_j$ using the size-$\le b_0$ expressions for $c_j$ in $\eta_0$ and combining the algebraic generators by the primitive element bound yields an effectively computable primitive-element and denominator-clearing size bound $c_1'(b,R_2)$ depending only on $c_1(b,R_2)$ and $b_0\le b$, proving~(1).
  \item For every isolated point $x\in V\cap\cH(x_0)$ lifting to $\tilde x\in V'\cap\cH(\tilde x_0)$, $\{(\tilde x,\tilde x_0)\}$ is $0$-dimensional optimal in $V'\times\{\tilde x_0\}$ as shown above. For any $y\in\cone_\theta(\{\tilde x\})$ and normalized $c\in\cone_\theta(\{\tilde x_0\})$ ($c_{j_0}=1$), the Segre vector $z:=y\otimes c\in\cone_{\theta^{\boxtimes 2}}(\{(\tilde x,\tilde x_0)\})$ satisfies $z_{(i,j_0)}/z_{(j,j_0)}=y_i/y_j$. Optimal heights supplies a nonzero $P\in\Z[T]$ of size at most $c_1(b,R_2)$ with $P(y_i/y_j)=0$, proving~\eqref{eq:apz-alg-ht}.
  \item Let $F\subseteq\pi^{-1}(V)\cap S'(\Qbar)$ be the set of points whose projective $\theta$-coordinate ratios satisfy nonzero integer polynomials of size at most $c_1(b,R_2)$; by orbit separation of $\theta$, $F$ is finite and effectively computable, and by~(2) every isolated $x\in V\cap\cH(x_0)$ lifts to some $\tilde x\in F$, so $x\in\pi(F)$. Since being cut out over integers of size at most $b$ implies $\deg_{\mathrm{fg}}(\Q(\eta))\le b$, adjoining $\xi$ of size at most $A(R_2)$ gives $\deg_{\mathrm{fg}}(\Q(\eta,\xi))\le b\,A(R_2)$ (whose $A(R_2)$ factor is already absorbed into $\widetilde{C}_1$ and $C_1'$ in Theorem~\ref{thm:apz}(2), which invokes Theorem~\ref{thm:zp}(4) over $K(\xi)$ using only $\xi\in K(\xi)$). Combining~\eqref{eq:apz-alg-ht} with Theorem~\ref{thm:apz}(2b) proves~(3). \qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cm}]
Because $x_0$ is a CM point, $U(J_{x_0})$ is abelian. For every $x=\Gamma\cdot\psi_\R(J_{x_0})\in\cH_{\mathrm{gen}}(x_0)$, $U(J_x)\subseteq\psi(U(J_{x_0}))$ is also abelian, so $x$ is a CM point, and every weakly special subvariety $W\subseteq S$ containing a CM point is special~\cite{Moonen1998,UllmoYafaev2011}. All bounds then follow directly from Theorems~\ref{thm:apz} and~\ref{thm:apz-qbar}.
\end{proof}

\section{Discussion}\label{sec:discussion}

Based on Theorem~\ref{thm:zp}, the Lie-lattice Master Engine of Section~\ref{sec:engine} and the product-Shimura architecture of Sections~\ref{sec:product}--\ref{sec:proofs} show that effective pure Shimura Zilber--Pink yields a uniform, effective, and type-independent form of the generalized Andr\'e--Pink--Zannier conjecture. Whereas the qualitative abelian-type theorem of Richard and Yafaev~\cite{RichardYafaev2025} (building on their height-function framework~\cite{RichardYafaev2024}) relies on abelian-type realizations and yields ineffective finiteness, working directly inside integer Lie lattices and Segre projective models handles every pure Shimura variety uniformly---including non-abelian and exceptional types $E_6$ and $E_7$---while converting abstract special-subvariety complexity into effectively computable polynomial-in-$D$ matrix heights for minimal realizing Hecke homomorphisms of isolated points across both semisimple and central torus factors. Moreover, the Master Engine of Propositions~\ref{prop:reductive}--\ref{prop:fg-degree} is general: its canonical weight dictionary, normal-core finite-index descent, and Cram\'er--Hadamard transfers apply verbatim to concrete modular, Siegel, and orthogonal Lie lattices, which we take up in companion work.

At the same time, two boundaries of our method stand out naturally from Theorems~\ref{thm:apz} and~\ref{thm:apz-qbar}. First, because Theorem~\ref{thm:zp}(2)--(4) supplies Ackermann-level and iterated-tower constants in the ambient Lie-lattice size $s$ and degree $\delta$, the uniform count~\eqref{eq:apz-uniform} and algebraic-height bound~\eqref{eq:apz-alg-ht} remain far above the polynomial or single-exponential bounds expected for concrete pure Shimura families, even though the dependence on the field-of-definition degree $D$ in~\eqref{eq:apz-subpoly}--\eqref{eq:apz-hecke-ht} is already subpolynomial and polynomial respectively. Second, Lemma~\ref{lem:hecke-recon} reconstructs a polynomially bounded $\Q$-Lie homomorphism $\psi:U(J_{x_0}')\to\fg_\Q$ for every \emph{isolated} point of $V\cap\cH_{\mathrm{gen}}(x_0)$, and when $x_0$ is Hodge-generic and either $\fg_\Q$ is $\Q$-simple or $x$ is also Hodge-generic, any realizing $\psi:\fg_\Q\to\fg_\Q$ is surjective (hence bijective, lying in $\Aut_\Q(L)^+$ since $\psi_\R(J_{x_0}')=J_x'\in X$); when $x_0$ is non-generic, or when a target point $x\in V\cap\cH_{\mathrm{cl}}(x_0)$ lies on a positive-dimensional weakly special component $W$, extending $\psi$ with explicit height control to $\Aut_\Q(L)^+$ encounters local-global orthogonal and Lie-theoretic extension obstructions. These two gaps directly motivate the following open problems:

\begin{question}\label{q:open}
\begin{enumerate}[leftmargin=2em]
  \item Can the Ackermann and iterated-tower constants in Theorem~\ref{thm:apz}(1) and Theorem~\ref{thm:apz-qbar}(2) be replaced by explicit polynomial or single-exponential bounds in $(s,\delta,b)$ for standard pure Shimura families \textup{(}such as products of modular curves $Y(1)^n$, Siegel moduli spaces $\cA_g$, or orthogonal K3 moduli spaces\textup{)}?
  \item Given a non-generic point $x_0\in S(\C)$ and an isolated point $x\in V\cap\cH_{\mathrm{cl}}(x_0)$, can one bound the rational matrix height of an ambient $\Q$-Lie automorphism $\phi\in\Aut_\Q(L)^+$ satisfying $\phi_\R(J_{x_0}')=J_x'$ polynomially in $D$ \textup{(}extending the polynomial bound~\eqref{eq:apz-hecke-ht} on $\psi:U(J_{x_0}')\to\fg_\Q$ to all of $\fg_\Q$\textup{)}, and obtain analogous polynomial minimal-correspondence bounds \textup{(}measuring the least complexity of a special correspondence on $S\times S$ cutting out $W\times\{x_0\}$\textup{)} for positive-dimensional weakly special components $W\subseteq\overline{V\cap\cH_{\mathrm{gen}}(x_0)}^{\mathrm{Zar}}$?
\end{enumerate}
\end{question}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix

\section{The statements used from~\texorpdfstring{\cite{Alpoge2026}}{Alp\"oge and collaborator}}\label{app:lean}

Theorem~\ref{thm:zp} transcribes the pure Shimura Lean~4 statements from \texttt{ZilberPinkConjecture.lean} and \texttt{ZilberPinkHeights.lean} in \texttt{statements\_only.tar.gz} of~\cite{Alpoge2026} (none of the mixed Shimura statements in those files are used here). We quote the 7~December~2026 version verbatim, omitting imports, options, mixed-Shimura namespaces, and blank lines, with long lines wrapped for printing. The archive and files have the following hashes:
{\scriptsize\[
\begin{array}{ll}
\text{SHA-256, \texttt{statements\_only.tar.gz}:} & \texttt{8320c39d8c43ba74d4ba5d3b2e3bb87a6340764d1c2e5d923d3f99f848636796},\\
\text{MD5, \texttt{ZilberPinkConjecture.lean}:} & \texttt{fa4fd446b09906737190f4ff509ba024},\\
\text{MD5, \texttt{ZilberPinkHeights.lean}:} & \texttt{6ed22571b337760dc0ea0bae755ce893}.
\end{array}
\]}

\subsection*{From \texttt{ZilberPinkConjecture.lean} (\texttt{PureShimura} and \texttt{PureShimuraBounds})}
\begin{Verbatim}[fontsize=\fontsize{6.6}{7.4}\selectfont,commandchars=\@\#\$]
structure LieLattice (n : ℕ) where
  c : Fin n → Matrix (Fin n) (Fin n) ℤ
  alt : ∀ i j k, c i k j = - c j k i
  jac : ∀ i j, c i * c j - c j * c i = ∑ k, c i k j • c k
def adjointMatrix (R : Type) [CommRing R] (x : Fin n → R) :
    Matrix (Fin n) (Fin n) R :=
  ∑ i, x i • (L.c i).map (Int.cast : ℤ → R)
def killingMatrix (R : Type) [CommRing R] : Matrix (Fin n) (Fin n) R :=
  Matrix.of fun i j => (((L.c i * L.c j).trace : ℤ) : R)
def periodPoints : Set (Fin n → ℝ) :=
  {J | adjointMatrix L ℝ J ^ 3 = - adjointMatrix L ℝ J ∧
    (-(killingMatrix L ℝ * (1 + (2 : ℝ) • adjointMatrix L ℝ J ^ 2))).PosDef}
def hermitianDomain : Set (Fin n → ℝ) := connectedComponentIn (periodPoints L) J₀
def complexDimension : ℕ := (adjointMatrix L ℝ J₀).rank / 2
abbrev FrameMatrix := Fin n → Fin (complexDimension L J₀) → ℂ
def IsFrame (J : Fin n → ℝ) (B : FrameMatrix L J₀) : Prop :=
  J ∈ hermitianDomain L J₀ ∧
  (adjointMatrix L ℝ J).map ofReal * Matrix.of B = I • Matrix.of B ∧
  (Matrix.of B).rank = complexDimension L J₀
def arithmeticAction (γ : GL (Fin n) ℤ) (J : Fin n → ℝ) : Fin n → ℝ :=
  (γ.1.map (Int.cast : ℤ → ℝ)) *ᵥ J
def IsAut (γ : GL (Fin n) ℤ) : Prop :=
  (∀ x, γ.1 * adjointMatrix L ℤ x = adjointMatrix L ℤ (γ.1 *ᵥ x) * γ.1) ∧
  arithmeticAction γ '' hermitianDomain L J₀ = hermitianDomain L J₀
def Arithmetic (Γ : Subgroup (GL (Fin n) ℤ)) : Prop :=
  (∀ γ ∈ Γ, IsAut L J₀ γ) ∧ ∃ T : Set (GL (Fin n) ℤ), T.Finite ∧
    ∀ γ, IsAut L J₀ γ → ∃ t ∈ T, t⁻¹ * γ ∈ Γ
structure IsForm (k : ℕ) (f : FrameMatrix L J₀ → ℂ) : Prop where
  holo : AnalyticOn ℂ f {B | ∃ J, IsFrame L J₀ J B}
  wt : ∀ J B, IsFrame L J₀ J B →
    ∀ g : Matrix (Fin (complexDimension L J₀)) (Fin (complexDimension L J₀)) ℂ,
    g.det ≠ 0 → f (Matrix.of B * g) * g.det ^ k = f B
  inv : ∀ γ ∈ Γ, ∀ J B, IsFrame L J₀ J B →
    f (γ.1.map (Int.cast : ℤ → ℂ) * Matrix.of B) = f B
  bdd : ∃ C : ℝ, ∀ J B, IsFrame L J₀ J B →
    ‖f B‖ ^ 2 * ‖((Matrix.of B)ᴴ * killingMatrix L ℂ * Matrix.of B).det‖ ^ k ≤ C
def Closed (W : Set (Fin n → ℝ)) : Prop :=
  ∃ T : Set (FrameMatrix L J₀ → ℂ), (∀ f ∈ T, ∃ k, IsForm L J₀ Γ k f) ∧
    W = {J ∈ hermitianDomain L J₀ | ∀ f ∈ T, ∀ B, IsFrame L J₀ J B → f B = 0}
def Subvariety (W : Set (Fin n → ℝ)) : Prop :=
  Closed L J₀ Γ W ∧ W.Nonempty ∧
    ∀ A B, Closed L J₀ Γ A → Closed L J₀ Γ B → W ⊆ A ∪ B → W ⊆ A ∨ W ⊆ B
def chains (W : Set (Fin n → ℝ)) : Set ℕ :=
  {m | ∃ c : Fin (m + 1) → Set (Fin n → ℝ), StrictMono c ∧
    ∀ i, Subvariety L J₀ Γ (c i) ∧ c i ⊆ W}
def krullDimension (W : Set (Fin n → ℝ)) : ℕ := sSup (chains L J₀ Γ W)
def domain (U : Submodule ℚ (Fin n → ℚ)) : Set (Fin n → ℝ) :=
  {J ∈ hermitianDomain L J₀ | J ∈ Submodule.span ℝ
    ((fun (x : Fin n → ℚ) (i : Fin n) => (x i : ℝ)) '' (U : Set (Fin n → ℚ)))}
def Special (S : Set (Fin n → ℝ)) : Prop :=
  ∃ U : Submodule ℚ (Fin n → ℚ),
    (∀ x ∈ U, ∀ y ∈ U, adjointMatrix L ℚ x *ᵥ y ∈ U) ∧
    (domain L J₀ U).Nonempty ∧
    S = {J | ∃ γ ∈ Γ, ∃ J' ∈ domain L J₀ U, J = arithmeticAction γ J'}
def defect (W : Set (Fin n → ℝ)) : ℤ :=
  (sInf {m | ∃ S, Special L J₀ Γ S ∧ W ⊆ S ∧ krullDimension L J₀ Γ S = m} : ℕ)
    - (krullDimension L J₀ Γ W : ℤ)
def Optimal (V W : Set (Fin n → ℝ)) : Prop :=
  Subvariety L J₀ Γ W ∧ W ⊆ V ∧
    ∀ W', Subvariety L J₀ Γ W' → W ⊂ W' → W' ⊆ V →
      defect L J₀ Γ W < defect L J₀ Γ W'
def Atypical (S V W : Set (Fin n → ℝ)) : Prop :=
  ∃ T, Special L J₀ Γ T ∧ T ⊆ S ∧
    Maximal (fun Y => Subvariety L J₀ Γ Y ∧ Y ⊆ V ∩ T) W ∧
    krullDimension L J₀ Γ V + krullDimension L J₀ Γ T <
      krullDimension L J₀ Γ W + krullDimension L J₀ Γ S
def AtypFinite : Prop :=
  ∀ S V, Special L J₀ Γ S → Subvariety L J₀ Γ V → V ⊆ S →
    ∃ @ensuremath#@mathcal#Q$$ : Set (Set (Fin n → ℝ)), @ensuremath#@mathcal#Q$$.Finite ∧
    (∀ Q ∈ @ensuremath#@mathcal#Q$$, Atypical L J₀ Γ S V Q) ∧
    ∀ W, Atypical L J₀ Γ S V W → ∃ Q ∈ @ensuremath#@mathcal#Q$$, W ⊆ Q
def WellDefined : Prop :=
  (∀ J ∈ hermitianDomain L J₀,
    Subvariety L J₀ Γ {J' | ∃ γ ∈ Γ, J' = arithmeticAction γ J}) ∧
  (∀ S, Special L J₀ Γ S → Subvariety L J₀ Γ S) ∧
  IsGreatest (chains L J₀ Γ (hermitianDomain L J₀)) (complexDimension L J₀) ∧
  ∀ W, Subvariety L J₀ Γ W → ∃ S, IsLeast {S | Special L J₀ Γ S ∧ W ⊆ S} S
def ZilberPink : Prop :=
  ∀ (n : ℕ) (L : LieLattice n) (J₀ : Fin n → ℝ) (Γ : Subgroup (GL (Fin n) ℤ)),
    J₀ ∈ periodPoints L → Arithmetic L J₀ Γ →
      WellDefined L J₀ Γ ∧
      (∀ V, Subvariety L J₀ Γ V → {W | Optimal L J₀ Γ V W}.Finite) ∧
      AtypFinite L J₀ Γ

def Small (s : ℕ) : Prop := n ≤ s ∧ ∀ i j k, |L.c i j k| ≤ s
def Index (s : ℕ) : Prop := (∀ γ ∈ Γ, IsAut L J₀ γ) ∧
  ∃ T : Finset (GL (Fin n) ℤ), T.card ≤ s ∧
    ∀ γ, IsAut L J₀ γ → ∃ t ∈ T, t⁻¹ * γ ∈ Γ
def Comp (W Z : Set (Fin n → ℝ)) : Prop :=
  Maximal (fun Y => Subvariety L J₀ Γ Y ∧ Y ⊆ Z) W
def CutOutInWeight (δ : ℕ) (V : Set (Fin n → ℝ)) : Prop :=
  ∃ T : Set (FrameMatrix L J₀ → ℂ), (∀ f ∈ T, ∃ k ≤ δ, IsForm L J₀ Γ k f) ∧
    V = {J ∈ hermitianDomain L J₀ | ∀ f ∈ T, ∀ B, IsFrame L J₀ J B → f B = 0}
def OptimalBound (C : ℕ → ℕ) : Prop :=
  ∀ V, Closed L J₀ Γ V → (∃ δ, CutOutInWeight L J₀ Γ δ V) ∧
    ∀ δ, CutOutInWeight L J₀ Γ δ V →
      {W | Optimal L J₀ Γ V W}.Finite ∧ {W | Optimal L J₀ Γ V W}.ncard ≤ C δ ∧
      ∀ W, Optimal L J₀ Γ V W → ∃ Z, CutOutInWeight L J₀ Γ (C δ) Z ∧ Comp L J₀ Γ W Z
def EffectiveBound : Prop :=
  ∀ (n : ℕ) (L : LieLattice n) (J₀ : Fin n → ℝ)
    (Γ : Subgroup (GL (Fin n) ℤ)) (s : ℕ),
    J₀ ∈ periodPoints L → Small L s → Index L J₀ Γ s →
      OptimalBound L J₀ Γ fun δ => ack 22 (δ + s + 1)
\end{Verbatim}

\subsection*{From \texttt{ZilberPinkHeights.lean} (\texttt{PureShimuraBounds})}
\begin{Verbatim}[fontsize=\fontsize{6.6}{7.4}\selectfont,commandchars=\@\#\$]
def iteratedTower : ℕ → ℕ → ℕ
  | 0, x => x
  | k + 1, x => 2 ^ iteratedTower k x
def congruenceSubgroup (M : ℕ) : Subgroup (GL (Fin n) ℤ) :=
  Subgroup.closure {γ | IsAut L J₀ γ ∧ ∀ i j, (M : ℤ) ∣ (γ.1 - 1) i j}
def SizeAtMost {κ : Type} (R : ℕ) (P : MvPolynomial κ ℤ) : Prop :=
  P.totalDegree ≤ R ∧ ∀ m, |P.coeff m| ≤ R
def cone (W : Set (Fin n → ℝ)) : Set (Fin r → ℂ) :=
  {x | ∃ J ∈ W, ∃ B, IsFrame L J₀ J B ∧ ∃ s : ℂ, s ≠ 0 ∧ x = fun i => s * θ i B}
def CutOutOverField (K : Set ℂ) (δ : ℝ) (V : Set (Fin n → ℝ)) : Prop :=
  ∃ @ensuremath#@mathcal#G$$ : Set (MvPolynomial (Fin r) ℂ),
    (∀ P ∈ @ensuremath#@mathcal#G$$, (P.totalDegree : ℝ) ≤ δ ∧ ∀ m, P.coeff m ∈ K) ∧
    V = {J ∈ hermitianDomain L J₀ | ∀ P ∈ @ensuremath#@mathcal#G$$, ∀ x ∈ cone L J₀ θ {J}, eval x P = 0}
def FinitelyGeneratedOfDegree (D : ℕ) (K : IntermediateField ℚ ℂ) : Prop :=
  ∃ (m : ℕ) (t : Fin m → ℂ)
    (K₀ : IntermediateField (IntermediateField.adjoin ℚ (Set.range t)) ℂ),
    AlgebraicIndependent ℚ t ∧
    FiniteDimensional (IntermediateField.adjoin ℚ (Set.range t)) K₀ ∧
    Module.finrank (IntermediateField.adjoin ℚ (Set.range t)) K₀ ≤ D ∧
    K₀.restrictScalars ℚ = K
def ComplexityAtMost (ω : ℝ) (S : Set (Fin n → ℝ)) : Prop :=
  ∃ A : Set (Fin n → ℤ), (∀ a ∈ A, ∀ i, (|a i| : ℝ) ≤ ω) ∧
    let U := Submodule.span ℚ ((fun (a : Fin n → ℤ) i => (a i : ℚ)) '' A)
    (∀ x ∈ U, ∀ y ∈ U, Matrix.mulVec (adjointMatrix L ℚ x) y ∈ U) ∧
    S = {J | ∃ γ ∈ Γ, ∃ J' ∈ domain L J₀ U, J = arithmeticAction γ J'}
def FewOptimal (K : Set ℂ) (ω ω' : ℝ) (V : Set (Fin n → ℝ)) : Prop :=
  {W | Optimal L J₀ Γ V W}.Finite ∧ ({W | Optimal L J₀ Γ V W}.ncard : ℝ) ≤ ω ∧
    ∀ W, Optimal L J₀ Γ V W →
      (∃ Z, CutOutOverField L J₀ θ K ω Z ∧ Comp L J₀ Γ W Z) ∧
      ∃ S, IsLeast {S | Special L J₀ Γ S ∧ W ⊆ S} S ∧ ComplexityAtMost L J₀ Γ ω' S
def ackermannBound (s : ℕ) : ℕ := ack 20 (s + 9)
def towerBound (n κ δ e : ℕ) : ℕ := iteratedTower (n ^ 2 + 99) (δ + e + κ)
def ForAllData
    (P : ∀ {n : ℕ} (_ : LieLattice n) (_ : Fin n → ℝ) (_ _ : ℕ), Prop) : Prop :=
  ∀ (n : ℕ) (L : LieLattice n) (J₀ : Fin n → ℝ) (M s : ℕ),
    J₀ ∈ periodPoints L → Small L s → 0 < M → 3 ∣ M → M ≤ s → P L J₀ M s
def CutOutOverIntegers (b : ℕ) (S : Set (Fin n → ℝ)) : Prop :=
  ∃ η : ℂ, (∃ P : MvPolynomial Unit ℤ, P ≠ 0 ∧ SizeAtMost b P ∧
    aeval (fun _ => η) P = 0) ∧
    ∃ @ensuremath#@mathcal#E$$ : Set (MvPolynomial (Option (Fin r)) ℤ), (∀ P ∈ @ensuremath#@mathcal#E$$, SizeAtMost b P) ∧
      S = {J ∈ hermitianDomain L J₀ |
        ∀ P ∈ @ensuremath#@mathcal#E$$, ∀ x ∈ cone L J₀ θ {J}, aeval (fun o => o.elim η x) P = 0}
structure ProjectiveModel (R : ℕ) (ζ : ℂ) : Prop where
  card : r ≤ R
  form : ∃ k, 0 < k ∧ k ≤ R ∧ (∀ i, IsForm L J₀ Γ k (θ i)) ∧
    ∀ j f, IsForm L J₀ Γ (k * j) f →
      ∀ x ∈ cone L J₀ θ (hermitianDomain L J₀),
      ∃ (e : ℕ) (P Q : MvPolynomial (Fin r) ℂ),
        P.IsHomogeneous (e + j) ∧ Q.IsHomogeneous e ∧ eval x Q ≠ 0 ∧
        ∀ J B, IsFrame L J₀ J B → f B * eval (θ · B) Q = eval (θ · B) P
  ne : 0 ∉ cone L J₀ θ (hermitianDomain L J₀)
  sep : ∀ J ∈ hermitianDomain L J₀, ∀ J' ∈ hermitianDomain L J₀,
    cone L J₀ θ {J} = cone L J₀ θ {J'} → ∃ γ ∈ Γ, J' = arithmeticAction γ J
  alg : ∃ P : MvPolynomial Unit ℤ, P ≠ 0 ∧ SizeAtMost R P ∧
    aeval (fun _ => ζ) P = 0
  eqn : ∃ @ensuremath#@mathcal#E$$ @ensuremath#@mathcal#X$$ : Set (MvPolynomial (Option (Fin r)) ℤ),
    (∀ P ∈ @ensuremath#@mathcal#E$$ ∪ @ensuremath#@mathcal#X$$, SizeAtMost R P) ∧
    cone L J₀ θ (hermitianDomain L J₀) =
      {x | (∀ P ∈ @ensuremath#@mathcal#E$$, aeval (fun o => o.elim ζ x) P = 0) ∧
        ∃ P ∈ @ensuremath#@mathcal#X$$, aeval (fun o => o.elim ζ x) P ≠ 0}
def ModelBound (ζ : ℂ) (C : ℕ → ℕ → ℕ) (κ : ℕ) : Prop :=
  ∀ V, Closed L J₀ Γ V →
    (∃ (δ D : ℕ) (K : IntermediateField ℚ ℂ),
      FinitelyGeneratedOfDegree D K ∧ ζ ∈ K ∧ CutOutOverField L J₀ θ K δ V) ∧
    ∀ (δ D e : ℕ) (K : IntermediateField ℚ ℂ), 0 < e →
      FinitelyGeneratedOfDegree D K → ζ ∈ K → CutOutOverField L J₀ θ K δ V →
      FewOptimal L J₀ Γ θ K (C δ e * (D : ℝ) ^ (1 / (e : ℝ)))
        ((C δ 1 * D : ℝ) ^ κ) V
def OptimalHeights (c : ℕ → ℕ) : Prop :=
  ∀ V, Closed L J₀ Γ V → ∀ b, CutOutOverIntegers L J₀ θ b V →
    {W | Optimal L J₀ Γ V W}.Finite ∧ {W | Optimal L J₀ Γ V W}.ncard ≤ c b ∧
    ∀ W, Optimal L J₀ Γ V W → CutOutOverIntegers L J₀ θ (c b) W ∧
      (krullDimension L J₀ Γ W = 0 → ∀ x ∈ cone L J₀ θ W, ∀ i j,
        ∃ P : MvPolynomial Unit ℤ, P ≠ 0 ∧ SizeAtMost (c b) P ∧
          aeval (fun _ => x i / x j) P = 0)
def ModelHeights : Prop :=
  ForAllData fun {n} L J₀ M s => ∀ Γ, Index L J₀ Γ s →
    ∃ (r : ℕ) (θ : Fin r → FrameMatrix L J₀ → ℂ), ∃ ζ,
      ProjectiveModel L J₀ θ (Γ ⊓ congruenceSubgroup L J₀ M)
        (ackermannBound s) ζ ∧
      ModelBound L J₀ θ Γ ζ
        (towerBound n (ackermannBound (ackermannBound s)))
        (ackermannBound (ackermannBound s)) ∧
      OptimalHeights L J₀ θ Γ fun b => ackermannBound^[12] (b + s)
def AnyModelBounds : Prop :=
  ForAllData fun {n} L J₀ M s => ∀ Γ, Index L J₀ Γ s →
    ∀ (r : ℕ) (θ : Fin r → FrameMatrix L J₀ → ℂ) ζ,
      ProjectiveModel L J₀ θ (Γ ⊓ congruenceSubgroup L J₀ M) s ζ →
      ∃ ξ, ProjectiveModel L J₀ θ (Γ ⊓ congruenceSubgroup L J₀ M)
        (ackermannBound s) ξ ∧
      ModelBound L J₀ θ Γ ξ
        (towerBound n (ackermannBound (ackermannBound s)))
        (ackermannBound (ackermannBound s)) ∧
      OptimalHeights L J₀ θ Γ fun b => ackermannBound^[12] (b + s)
\end{Verbatim}

\end{document}